\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage{needspace}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\definecolor{ink}{RGB}{23,64,89}
\definecolor{bond}{RGB}{162,62,15}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\usepackage[capitalise,nameinlink]{cleveref}
\crefname{maintheorem}{Theorem}{Theorems}
\crefname{assumption}{Assumption}{Assumptions}
\newcommand{\papertitle}{Counting Belief Propagation Fixed Points on Ising-Weighted Graph Covers}
\hypersetup{pdfauthor={Yusuke Watanabe},pdftitle={\papertitle}}

\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{problem}[theorem]{Problem}
\newtheorem{assumption}[theorem]{Assumption}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\DeclareMathOperator{\artanh}{artanh}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\dist}{dist}

\DeclareMathOperator{\Ent}{Ent}
\newcommand{\R}{{\mathbb R}}

\newcommand{\F}{{\mathbb F}}
\newcommand{\Pb}{{\mathbb P}}               
\newcommand{\E}{{\mathbb E}}                
\newcommand{\ones}{{\mathbf 1}}
\newcommand{\hJ}{{\widehat J}}              
\newcommand{\hh}{{\widehat h}}              
\newcommand{\cA}{{\mathcal A}}

\newcommand{\cX}{{\mathcal X}}
\newcommand{\Nsep}{N^{\rm sep}_{\epsilon}}   
\newcommand{\Npos}{N_{+}}                    
\newcommand{\Natt}{N_{\rm att}}              
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\avg}[1]{\langle#1\rangle}
\newcommand{\Pto}{\xrightarrow{\;\Pb\;}}     

\title{\small Statistical Mechanics on the Space of Graph Covers, VII\\[1ex]
\Large \papertitle}
\author{Yusuke Watanabe}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We choose a labelled $M$-sheet cover $H$ of a fixed graph with
probability proportional to $Z_H^q$, where $Z_H$ is its Ising partition
function, and count belief propagation (BP) fixed points on that
cover. Suppose the base has cycle rank at least three and the
field is zero. Delete a non-bridge edge and choose a common
ferromagnetic coupling just above the BP threshold of the resulting
$2$-core. Restore the edge with a sufficiently weak positive coupling.
Keep these couplings fixed and set $q=\lambda\log(M!)/M$. With high
probability there are three positive solutions for small $\lambda$
and $3^M$ for large $\lambda$, even on connected covers.

For a base made of two cycles, a long path and a weak edge, two
transitions occur as $\lambda$ increases. The exponential rate
of separated positive solutions at the selection couplings detects
the first. The rate of all real solutions of a separate weakly coupled
BP model detects the second. The limiting Lee--Yang zero measure
detects both. Two Fourier coefficients recover the weights of any
mixture of the limiting laws of the tree, the infinite chain of
two-cycle blocks and the base. We determine the last transition
window for any base of cycle rank at least two with a sufficiently
weak non-bridge edge at zero field.

For general bases, under a uniform weak-coupling or strong-field
condition on the BP model, the real count is two to the cycle rank
of the cover. We recover the component density from the cost of the
selected phase at differentiability points, along subsequences
attaining the upper limiting exponent. When finite components dominate,
we obtain full-sequence counting rates for arbitrary fixed measurement
parameters. We also give a deterministic estimate linking pressure,
zero measures and separated counts near the BP threshold, and identify
a concentration hypothesis for its probabilistic application.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

Fix an Ising model on a finite graph and lift it to $M$ sheets.
Every belief propagation (BP) fixed point on the base lifts to every
cover. How many other fixed points does the wiring support?
On any base of cycle rank at least three, we can fix the couplings
so that typical covers support three positive fixed points at small
tilts and $3^M$ at large tilts, even under a connectivity constraint.
The construction uses zero field. Delete a non-bridge edge, set the
common coupling just above the BP threshold of the remaining
$2$-core, then restore the edge with a sufficiently small positive
coupling (\cref{thm:fixed-coupling}).

The random object is a labelled cover $H$. Its weight is $Z_H^q$,
where $Z_H$ sums over the spins and $q$ controls selection of the
wiring. We distinguish the model that selects the cover from the BP
model whose solutions we count on it. They may coincide.
A change in wiring need not change the positive count. On a cycle,
every cover is a union of cycles and has one positive fixed point
\cite{weiss2000localPropagation}. Yet the fraction of sheets in
one-sheet components jumps from zero to one
(\cref{thm:classification,lem:cycle-law}).

\subsection{Two transitions on one family}

Join two disjoint $g$-cycles by a path of length $L$ to form $F$.
Add a weak edge between the endpoints of the path to form $G$.
Take $L$ sufficiently large, in particular $L+1>g$. Use zero field,
fix the couplings as in \cref{thm:D}, and vary
$q=\lambda\log(M!)/M$. On full covers (connectivity unrestricted)
the selection exponent has two breakpoints
$\lambda_*<\lambda_{\rm last}$.

For $\lambda_*<\lambda<\lambda_{\rm last}$, almost every sheet carries
a copy of $F$. A typical neighbourhood looks like a chain of these
copies joined by weak edges. For $\lambda>\lambda_{\rm last}$, almost
every sheet is a separate copy of $G$.
Consider two counts on the same sample:
\begin{itemize}[leftmargin=1.5em]
\item $\Nsep(H)$ is the largest number of positive solutions at
the selection couplings, separated by a fixed small $\epsilon$ in
the maximum norm of the half-log messages.
\item $R(H)$ counts all admissible real solutions of a second BP
model with weak nonzero couplings, allowing negative ratios.
\end{itemize}
\Cref{fig:phases} shows the two rates. Counting separated solutions
detects the freedom to choose a branch on each copy of $F$. Counting
real solutions under the second measurement detects the number of
connected components. Conditioning on connectivity removes the
second transition and leaves the first intact.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  stepcurve/.style={draw=ink,line width=1.3pt},
  openend/.style={draw=ink,fill=white,line width=.8pt}]
  \foreach \pos in {3.3,6.9}{
    \draw[dashed,gray] (\pos,0)--(\pos,4.7);
  }
  \node at (1.65,4.56) {Tree};
  \node at (5.1,4.56) {Chain};
  \node at (8.55,4.56) {Base};
  \node[anchor=east] at (-.96,3.34) {$\frac1M\log\Nsep$};
  \node[anchor=east] at (-.96,1.25) {$\frac1M\log_2 R$};
  \foreach \bottom/\top/\lo/\hi in {2.88/3.79/0/{\log 3},.8/1.71/2/3}{
    \draw[gray] (0,\bottom) -- (10.2,\bottom);
    \draw[gray] (0,\bottom)--(0,\top);
    \node[anchor=east] at (0,\bottom) {$\lo$};
    \node[anchor=east] at (0,\top) {$\hi$};
  }
  \draw[stepcurve] (0,2.88)--(3.3,2.88) (3.3,3.79)--(10.2,3.79);
  \draw[stepcurve] (0,.8)--(6.9,.8) (6.9,1.71)--(10.2,1.71);
  \foreach \x/\y in {3.3/2.88,3.3/3.79,6.9/.8,6.9/1.71}{
     \draw[openend] (\x,\y) circle (1.55pt);
  }
  \fill[bond] (6.9,{.8+.91*exp(-1)}) circle (2pt);
  \node[anchor=west,text=bond,inner sep=1pt] at (7.08,{.8+.91*exp(-1)}) {$2+e^{-1}$};
  \draw[->] (0,0)--(10.6,0) node[right] {$\lambda$};
  \node[below] at (0,0) {$0$};
  \node[below] at (3.3,0) {$\lambda_*$};
  \node[below] at (6.9,0) {$\lambda_{\rm last}$};
\end{tikzpicture}
\caption{Limiting rates on full covers at $q=\lambda\log(M!)/M$.
The upper curve uses the selection couplings, the lower a separate
weak-coupling measurement. Open circles mark one-sided limits.
The upper rate at $\lambda_*$ is unknown. The filled point gives the
lower rate at $\lambda_{\rm last}$ by \eqref{eq:chain-window}.
Headings give the zero laws on the open intervals. Horizontal distances
are schematic.}
\label{fig:phases}
\end{figure}

A third observable distinguishes all three phases. The empirical
Lee--Yang zero measure at any fixed positive base couplings converges
on the three open intervals to the tree, chain and base laws,
respectively (\cref{thm:E}). Two Fourier coefficients suffice. The
tree and chain first differ at order $g$. The chain and base agree
up to order $L$ and first differ at order $L+1$, the length of the
cycle formed by the path and the weak edge. Together these coefficients
recover the weights of any mixture of the three laws. At the last
breakpoint the fraction of one-sheet components tends to $e^{-1}$
under our normalization of $q$. Replacing $\log(M!)/M$ by $\log M$ changes
that limit to one. The last-window law holds whenever the base has
cycle rank at least two and one non-bridge edge is sufficiently weak
at zero field (\cref{cor:last-general}).

\subsection{What holds on a general base}

Let $r$ be the cycle rank of the finite connected simple base.
The selection couplings are positive and the field is common and real.
Write $c(H)$ for the number of components. We count distinct solutions
without multiplicity. Alongside $R$ and $\Nsep$ we use $\Npos$ for
the total positive count and $\Natt$ for the attracting positive
count (\cref{def:counts}).

\paragraph{Real solutions.}
For nonzero measurement couplings the lower bound
$R(H)\ge 2^{M(r-1)+c(H)}$ follows from the sign sectors of
\cite{watanabe2026binaryfixedpoints}. Under the weak-coupling
condition (W) or strong-field condition (S) of \cref{sec:real},
equality holds and $\Npos=1$ on every cover.
For $q_M/\log M\to\lambda>0$, set
\[
 U_M(\lambda)=\frac{\log\E_0 Z_H^{\lambda\log M}}{M\log M},
 \qquad U=\limsup_M U_M,\qquad b=\lambda U'(\lambda)-U(\lambda).
\]
At a differentiability point of $U$, along every subsequence with
$U_M(\lambda)\to U(\lambda)$, \cref{thm:A} gives
\[
 \frac{c(H)}M\Pto (b-r+1)_+,\qquad
 \frac{\log_2 R(H)}M\Pto\max\{r-1,b\}.
\]
Only the second limit requires (W) or (S).

\paragraph{Finite components.}
If $b>r-1$, the limits hold along the full sequence.
All but $o_{\Pb}(M)$ sheets belong to components of exactly
$d=(b-r+1)^{-1}$ sheets. Their limiting proportions are proportional
to the reciprocals of the automorphism counts over the base.
For any fixed BP model pulled back from the base, \cref{thm:B}
then determines the rates of $\Npos$, $R$, and $\Nsep$ for all
sufficiently small fixed $\epsilon$, from a finite list of component
counts. \Cref{prop:kink} treats a breakpoint between such phases.

\paragraph{One real pressure.}
In the coupling range \eqref{eq:sep-range}, which extends just
past the zero-field ferromagnetic threshold on a chosen core,
\cref{prop:sep-pressure} bounds the separated count by the pressure
excess of a possibly different ferromagnet. The same excess controls
the zero measures uniformly over positive measurement couplings.
\Cref{thm:C} combines these estimates when the normalized pressure
is close to the one-sheet fraction. A tilt-uniform probability bound
requires a concentration input (I1). The middle phase of
\cref{thm:E} violates that input and the resulting conclusion.

\paragraph{Reading guide.}
\Cref{sec:setup} gives the all-couplings classification and states
\cref{thm:fixed-coupling}. \Cref{sec:real,sec:positive} prove
\cref{thm:A,thm:B} using the local counting estimates in
Appendix~\ref{app:local-laws} and the uniform sector bounds in Appendix~\ref{app:sectors}.
\Cref{sec:joint} proves \cref{thm:C} independently of \cref{sec:positive}.
\Cref{sec:two-cycles} proves \cref{thm:D,thm:E}, then studies
couplings approaching criticality (\cref{thm:critical}) and proves
\cref{thm:fixed-coupling,cor:last-general} for general bases.
\Cref{sec:open} lists open problems.

\paragraph{Lean formalization.}
The \href{https://github.com/ywatanabex/ising-graph-covers-lean/tree/v1.6.0}{Part~VII code (v1.6.0)}
uses Lean and Mathlib 4.37.0. It proves the log moment and exponential
concentration in \cref{lem:cycle-law} and all of \cref{prop:real-count}
under (W) or (S), including sector uniqueness and nonsingularity for
both forms of the BP equations. For \cref{thm:A}, it derives concentration
and component sizes assuming the variational formula, splitting and entropy
bounds, closed-set upper and finite-type lower bounds, and continuity and
empirical identities for local laws. Their graph-specific proofs remain
outside Lean. The code also verifies the finite polymer algebra in
\cref{lem:pressure-continuous} and recovers the mixture weights in
\cref{thm:E} given the two Fourier coefficient gaps.

\subsection{Relation to previous work}

Parts I and II \cite{watanabe2026partI,coversII} study the selection
of wirings and its dependence on the base. Part III \cite{coversIII}
relates local statistics to large deviations of zero measures.
Part IV \cite{coversIV} analyses structural transitions and gives the
one-pressure test for zeros that we use in \cref{sec:joint}.
Parts V and VI \cite{coversV,coversVI} concern critical zeros and
fluctuations on uniform covers. Here we count BP solutions on a
selected wiring and compare their transitions with those of the zeros.
We give the local counting and pressure arguments needed below.
The coexistence example in \cref{rem:conditioning} uses Part I.

Uniqueness of BP fixed points has been
studied through contraction and convergence conditions
\cite{mooijKappen2007sufficient}, convexity of the Bethe free energy
\cite{heskes2004uniqueness}, the computation tree and Gibbs measures
\cite{tatikondaJordan2002gibbs}, and a graph-theoretic classification for
all strengths of a given sign pattern \cite{watanabe2011signed}. The
correspondence between positive BP fixed points and interior stationary points
of the Bethe free energy is \cite[Theorem~2]{yedidia2005merlrevision}, and stable fixed
points are local minima \cite{heskes2002StableFixedPoints}; we use only this
direction. The phenomenon of a paramagnetic solution destabilizing into two
attracting ferromagnetic solutions at the nonbacktracking threshold is
\cite[\S4.1]{mooijKappen2005properties}. Fixed points of BP on specific finite
graphs have been computed by homotopy continuation \cite{knoll2018bp} and
searched numerically in random-field models \cite{peruginiRicci2018bethe}; the
statistical physics literature uses complexity to count states in
one-step replica-symmetry breaking
\cite{mezardParisi2000bethe,mezardMontanari2009cavity}. Our finite-graph
counts require no identification of BP solutions with pure states.
For the cavity
recursion on locally tree-like graphs, uniqueness of nontrivial symmetric fixed
distributions is studied in \cite{yuPolyanskiy2023cavity}, which concerns laws
of messages rather than numbers of solutions on a finite graph. Covers enter
the Bethe approximation through Vontobel's combinatorial characterization
\cite{vontobel2012countingv2} and Ruozzi's inequalities
\cite{ruozzi2012bethe}; Koehler \cite[Lemma~3.3, Theorem~3.4]{koehler2019fast}
selects a global optimum among BP fixed points for ferromagnets with consistent
fields, without counting fixed points.

For real BP solutions we use the sign and existence theorems of
\cite{watanabe2026binaryfixedpoints} and, for arbitrary fixed
measurement parameters in \cref{thm:B}, the finiteness theorem of
\cite{watanabe2026rigidity}. The additional step in \cref{app:sectors}
is to give sufficient conditions for exactly one root per sector
with thresholds independent of the cover degree.

\section{Samples, solutions, and what is counted}\label{sec:setup}

\subsection{Covers and the wiring laws}\label{sec:setup-covers}

Throughout, $G=(V,E)$ is a finite connected simple graph with $n=\abs{V}$
vertices and cycle rank
\[
 r=\abs{E}-n+1 .
\]
Fix an orientation of each edge. A \emph{labelled $M$-sheet cover} $H$ of $G$
is given by a family of permutations $\pi=(\pi_e)_{e\in E}\in S_M^{E}$; its
vertex set is $V\times[M]$ and an edge $e=ij$ of $G$ lifts to the $M$ edges
$\{(i,k),(j,\pi_e(k))\}$, $k\in[M]$. Labelled covers are counted as distinct
even when they are isomorphic over $G$; we never divide by automorphisms.
We write $c(H)$ for the number of connected components of $H$. Since
$\abs{E(H)}=M\abs{E}$ and $\abs{V(H)}=Mn$, the cycle rank of $H$ is
\begin{equation}\label{eq:cover-rank}
 \nu(H)=\abs{E(H)}-\abs{V(H)}+c(H)=M(r-1)+c(H).
\end{equation}

The \emph{uniform law} $\Pb_0$ makes the $\pi_e$ independent and uniform; it
includes disconnected covers. When we condition on $H$ being connected we say
so and write $\Pb_0^{\rm con}$. Choosing a spanning tree $T\subset G$ and
relabelling the sheets along $T$ makes all tree permutations the identity
without changing the isomorphism type over $G$, the partition function, or
connectivity. Under $\Pb_0$ the remaining $r$ permutations
$\sigma_1,\dots,\sigma_r$ are independent and uniform, and $c(H)$ is the number
of orbits of $\langle\sigma_1,\dots,\sigma_r\rangle$ on $[M]$. We use this
\emph{tree-aligned} description whenever local laws of permutation tuples are
involved (\cref{app:local-laws}).

\paragraph{Selection model.} Wirings are selected by a ferromagnetic Ising
model on $G$ with finite couplings $J_e>0$ and a common finite real field $h$,
pulled back to $H$:
\[
 Z_H=Z_H(J,h)=\sum_{\sigma\in\{\pm1\}^{V(H)}}
 \exp\Bigl(\sum_{\{u,v\}\in E(H)}J_{\pi(uv)}\sigma_u\sigma_v
          +h\sum_{v}\sigma_v\Bigr),
\]
where $\pi(uv)$ denotes the base edge below $uv$. Pressures are per sheet:
\[
 p_H=\tfrac1M\log Z_H,\qquad p_G=\log Z_G,\qquad p_B=\log Z_B^{*},
\]
where $Z_B^{*}$ is the \emph{global} Bethe partition function of $G$, i.e.\ the
exponential of minus the minimum of the Bethe free energy over the local
polytope. It is not the Bethe value of an individual BP fixed point. For a real
exponent $q$ the \emph{tilted law} is
\[
 \Pb_q(H)\propto\Pb_0(H)\,Z_H^{q}.
\]
We use both $q=\lambda\log M$ and $q=\lambda\log(M!)/M$.
The difference $-\lambda+o(1)$ can affect the law at a transition
(\cref{rem:two-scales}). For trees, $Z_H=Z_G^M$ for every cover. For
ferromagnets the inequalities
\begin{equation}\label{eq:bethe-sandwich}
 Z_B^{*M}\le Z_H\le Z_G^M
\end{equation}
hold for every cover: the upper bound is Ruozzi's cover inequality for
log-supermodular binary models \cite[Theorem~4.1]{ruozzi2012bethe}, and the
lower bound follows by applying \cite[Corollary~4.2]{ruozzi2012bethe} to $H$
and lifting optimal base pseudomarginals to $H$. Their Bethe functional
is multiplied by $M$, so $Z_H\ge Z_B^*(H)\ge Z_B^*(G)^M$.

\paragraph{The cover average.}
Vontobel's characterization \cite[Definition~32, Theorem~33]{vontobel2012countingv2}
gives
\[
 \limsup_{M\to\infty}(\E_0 Z_H)^{1/M}=Z_B^* .
\]
To identify the average in that theorem with ours, represent each
interaction by a pair factor and each field by a unary factor.
In a uniform labelled factor-graph cover, let $\alpha_e,\beta_e$
map copies of the factor for $e=ij$ to copies of $i,j$, respectively.
These permutations are independent and uniform. The factor
incident to copy $k$ of $i$ has label $\alpha_e^{-1}(k)$, so its
other endpoint is copy $\pi_e(k)=\beta_e\alpha_e^{-1}(k)$ of $j$.
For each prescribed $\pi_e$ there are exactly $M!$ choices of
$(\alpha_e,\beta_e)$, one for each $\alpha_e$. The induced matchings
are therefore independent and uniform across edges. Unary factors
contribute the same field at every copy of a vertex. Thus at every
$M$ the two cover models give the same law of the partition function
and hence the same average. We use this identity in \cref{thm:E}.

\subsection{Belief propagation and admissible solutions}\label{sec:setup-bp}

The BP equations are solved on a \emph{measurement model}, which may differ from
the selection model. On a cover $H$ we are given real couplings $\hJ_e$ on the
edges of $H$ and real fields $\hh_v$ on its vertices; in most statements they
are pulled back from $G$, but we always say which. Let $A(H)$ be the set of
arcs (oriented edges); for an arc $\alpha$ write $t(\alpha)$, $h(\alpha)$ for
its tail and head, $\bar\alpha$ for its reverse and $e(\alpha)$ for its edge.
Following the update rule of the sum-product algorithm
\cite[\S II.C]{kschischangFreyLoeliger2001sumproduct}, written in ratio
coordinates, a message is the ratio $y_\alpha=m_\alpha(+1)/m_\alpha(-1)$ and
\begin{equation}\label{eq:bp-ratio}
 y_\alpha=\frac{a_{e(\alpha)}X_\alpha+1}{X_\alpha+a_{e(\alpha)}},\qquad
 X_\alpha=b_{t(\alpha)}\prod_{\substack{\gamma:\,h(\gamma)=t(\alpha)\\ \gamma\ne\bar\alpha}}
 y_\gamma,\qquad a_e=e^{2\hJ_e},\ b_v=e^{2\hh_v}.
\end{equation}
Only the reverse arc of the same edge is excluded from the product. The full
vertex ratio is $F_v=b_v\prod_{h(\gamma)=v}y_\gamma$.

\Needspace{5\baselineskip}
\begin{definition}[Admissible solutions and the counts]\label[definition]{def:counts}
A complex solution of \eqref{eq:bp-ratio} is \emph{admissible} if every $y_\alpha$
is finite and nonzero, every update denominator $X_\alpha+a_{e(\alpha)}$ is
nonzero, and every vertex normalizer $1+F_v$ is nonzero. For real parameters
we count distinct admissible solutions, without multiplicity:
\begin{itemize}[leftmargin=2em]
\item $R(H)=R_H(\hJ,\hh)$: real admissible solutions, negative ratios allowed;
\item $\Npos(H)$: solutions with every $y_\alpha>0$ (these are automatically
 admissible);
\item $\Nsep(H)$: the largest number of positive solutions whose half-log
 messages $x_\alpha=\tfrac12\log y_\alpha$ are pairwise at distance at least
 $\epsilon$ in the maximum norm over \emph{all} arcs of $H$;
\item $\Natt(H)$: positive solutions at which the synchronous update has
 derivative of spectral radius $<1$.
\end{itemize}
\end{definition}

Thus $\Nsep\le\Npos\le R$, and $\Npos$ counts solutions of a polynomial system
only after the extraneous solutions created by clearing denominators, zero
coordinates, and points where a normalizer vanishes have been removed. We never
replace a count by a degree, a count of isolated points, or a count with
multiplicities. In half-log coordinates a positive solution satisfies
\begin{equation}\label{eq:bp-halflog}
 x_\alpha=g_{\tanh\hJ_{e(\alpha)}}\Bigl(\hh_{t(\alpha)}+
 \sum_{\substack{h(\gamma)=t(\alpha)\\ \gamma\ne\bar\alpha}}x_\gamma\Bigr),\qquad
 g_s(w)=\artanh(s\tanh w).
\end{equation}
The subscript of $g_s$ is always a hyperbolic tangent, $-1<s<1$.
In particular $\abs{g_{\tanh J}}\le\abs J$ and $\abs{g'_s}\le\abs s$.
The right side maps the box
$\prod_\alpha[-\abs{\hJ_{e(\alpha)}},\abs{\hJ_{e(\alpha)}}]$ continuously into itself, so
by Brouwer's theorem $\Npos(H)\ge1$ for all real parameters. A zero coupling
gives $x_\alpha=0$ on its arcs. Every solution of the base pulls back to a
solution on every cover, so $\Npos(H)\ge\Npos(G)$ when the measurement
parameters are pulled back.

\begin{remark}[Finiteness]\label[remark]{rem:finiteness}
For every finite loopless multigraph and every fixed finite real couplings and
fields, including zero couplings and degenerate parameters, the set of complex
admissible solutions is finite; this is Theorem~A of the preprint
\cite{watanabe2026rigidity}. In \cref{sec:positive} it permits an exponential bound on
the contribution of the remaining components, even at degenerate parameters.
\end{remark}

\subsection{Uniqueness: what is known and what changes on covers}\label{sec:setup-uniqueness}

We separate three kinds of statements: uniqueness for \emph{all} strengths and
fields of a given sign pattern (a property of the graph), uniqueness at
\emph{fixed} couplings (a property of the parameters), and counts on a
\emph{selected} cover.

In the nonbacktracking matrix $B$, rows index output arcs and columns
index input arcs, as in \eqref{eq:bp-halflog}. Thus $B_{\alpha\gamma}=1$
if $h(\gamma)=t(\alpha)$ and $\gamma\ne\bar\alpha$, and is zero otherwise.
Write $B_{\rm w}=\diag_\alpha(\tanh\abs{\hJ_{e(\alpha)}})\,B$.

\begin{proposition}[Known uniqueness results]\label[proposition]{prop:known-uniqueness}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item On a single cycle, with arbitrary positive pairwise and single-site
 factors, the positive BP fixed point is unique; it is the normalized Perron
 eigenvector of the transfer-matrix product around the cycle
 \cite[\S4.1, eqs.~(4.4)--(4.7)]{weiss2000localPropagation}. Graphs with at
 most one cycle have a unique positive fixed point for all positive
 compatibility functions \cite[\S3.3, Example~1]{watanabe2011signed}.
\item For a signed graph, uniqueness of the positive fixed point for all
 interaction strengths of the given signs and all fields is characterized in
 \cite[Theorem~3]{watanabe2011signed} by a reduction to U-type graphs and a
 forbidden signed minor (a bouquet of two positive loops).
\item If $\rho(B_{\rm w})<1$, the sum-product algorithm converges from positive
 initial messages to the unique positive fixed point. For binary pairwise
 models this is \cite[Corollary~3, \S III-D]{mooijKappen2007sufficient}
 (the general statement is Theorem~4 there, \S IV-C). This is a sufficient
 condition.
\item For strictly positive couplings and zero field, the positive solution
 is unique if $\rho(B_{\rm w})\le1$. If $\rho(B_{\rm w})>1$, the paramagnetic solution
 is unstable and there are at least two other positive solutions.
 See \cite[\S4.1]{mooijKappen2005properties} for the bifurcation picture.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof of (d)]
Part (c) covers $\rho(B_{\rm w})<1$. Work component by component.
Branches outside the $2$-core send zero half-log messages towards it,
and the outward messages are fixed by recursion. Pruning leaves
preserves the nonzero spectrum of $B_{\rm w}$, since the two arcs of a leaf
give a zero row and a zero column, respectively, and can be deleted
successively. A tree thus has radius zero, and a cycle has weighted
radius less than one.

Consider a connected core of cycle rank at least two. To see that $B$
on this core is irreducible, traverse an arc $i\to j$ and delete its
edge. If the edge is not a bridge, the remaining graph is connected
with cycle rank at least one. If it is a bridge, the component of $j$
has minimum degree at least two except possibly at $j$, which still
has degree at least one. It cannot be a tree, since a nontrivial
finite tree has at least two leaves. In either case follow a shortest
path from $j$ to a cycle, go around the cycle and retrace the path.
This allows the next traversal $j\to i$ without an immediate reversal.
Inserting such detours at reversals in an ordinary walk connects any
two arcs by a nonbacktracking walk.

Restrict $B_{\rm w}$ to this core and let $T$ be the half-log update.
A nonzero fixed point satisfies $\abs{x}\le B_{\rm w}\abs{x}$, strictly
in any coordinate with $x_\alpha\ne0$, since $\abs{g_s(w)}<s\abs w$
for $0<s<1$ and $w\ne0$. Pairing with a positive left Perron vector gives
$\rho(B_{\rm w})>1$, proving uniqueness also at equality.
Conversely, if $\rho(B_{\rm w})>1$ and $v>0$ is a right Perron vector,
$T(\eta v)>\eta v$ for small $\eta>0$. Monotone iteration in the bounded
message box gives a nonzero fixed point, and oddness gives its negative.
At zero the derivative is $B_{\rm w}$.
\end{proof}

For the all-positive sign pattern the forbidden minor in (b) occurs exactly
when $r\ge2$, so (a) and (b) yield the equivalence
\emph{BP has a unique positive solution for every choice of positive
couplings and real fields on $G$ if and only if $r\le1$.} Heskes
\cite{heskes2004uniqueness} gives other sufficient conditions for uniqueness
via convexity of the Bethe free energy, and Tatikonda and Jordan
\cite{tatikondaJordan2002gibbs} relate convergence to uniqueness of the Gibbs
measure on the computation tree; we do not use either.

The weighted nonbacktracking radius is unchanged on covers. Indeed, if
$\widetilde B_{\rm w}$ is the lift of $B_{\rm w}$ to $A(H)$ and $\pi^{*}$ the
pull-back of arc functions, then $\widetilde B_{\rm w}^k\pi^{*}\ones=\pi^{*}B_{\rm w}^k\ones$ and
both matrices are nonnegative, so their maximum row sums agree for every $k$
and Gelfand's formula gives equal spectral radii. Hence the dichotomy (c)--(d)
at zero field holds simultaneously on all finite covers: with pulled-back
ferromagnetic couplings and zero field, either every cover has a unique
positive solution or every cover has at least three (pull back the base
solutions). \emph{For this zero-field ferromagnet, uniqueness is independent
of the wiring.} The question of this paper is how the number of solutions on a
\emph{typical selected} cover behaves once uniqueness fails.

\subsection{A classification by all couplings, and the first example}\label{sec:setup-classification}

The selection exponent in \cref{thm:classification} is
\[
 \Phi_M(\lambda)=\frac{\log\E_0 Z_H(J,h)^{\lambda\log(M!)/M}}{\log M!},
 \qquad \lambda\ge0 .
\]

\Needspace{11\baselineskip}
\begin{theorem}\label{thm:classification}
For a finite connected simple graph $G$ the following are equivalent.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item For all positive couplings and all finite vertex fields, $G$ has exactly
 one positive BP solution.
\item $r\le1$.
\item For all positive couplings and every common real field, $\Phi_M$
 converges for every $\lambda\ge0$ and the limit is piecewise linear with at
 most one breakpoint.
\end{enumerate}
\end{theorem}

The equivalence (1)$\Leftrightarrow$(2) is the specialization of
\cite[Example~1, Theorem~3]{watanabe2011signed} described above; it is not new.
What is new is the equivalence with the wiring statement (3).

\begin{proof}[Proof of (2)$\Rightarrow$(3)]
If $G$ is a tree, every cover is a disjoint union of $M$ copies of $G$ and
$\Phi_M(\lambda)=\lambda p_G$ for every $M\ge2$. Let $G$ be unicyclic with cycle $C$ of length $g$. After tree
alignment one permutation $\sigma$ remains and $H$ is a disjoint union of
trees hanging off cycles of lengths $gj$, one for each $j$-cycle of $\sigma$.
Summing out the hanging trees changes the single-site factors on $C$ but not
the structure, and the transfer matrix $T$ of $C$ (one period) has positive
eigenvalues $\ell_1>\ell_2$: $T$ is a product of positive diagonal matrices and
of matrices $\bigl(\begin{smallmatrix}e^{J}&e^{-J}\\e^{-J}&e^{J}\end{smallmatrix}\bigr)$
with $J>0$, so $\det T>0$, and $\ell_1>\abs{\ell_2}$ by Perron--Frobenius since
all entries are positive. A $j$-cycle of $\sigma$ contributes
$\kappa^{j}\tr T^{j}=\kappa^j\ell_1^{j}(1+\theta^{j})$ with $\theta=\ell_2/\ell_1\in(0,1)$
and a constant $\kappa>0$ from the trees, so
$Z_H=(\kappa\ell_1)^M\prod_j(1+\theta^j)^{m_j}$, where $m_j$ is the number of
$j$-cycles. With $a=\lambda\log(M!)/M$ and the cycle index of $S_M$,
\[
 \E_0\prod_j(1+\theta^j)^{a m_j}=[u^M]\exp\Bigl(\sum_{j\ge1}\frac{u^j}{j}(1+\theta^j)^{a}\Bigr).
\]
Put $A=\log(1+\theta)$ and $b=(1+\theta)^a$. The identity permutation
contributes $b^M/M!$, and the whole expectation is at least one. For the
upper bound, $(1+\theta^j)^a\le b$ for every $j\ge1$. Coefficientwise comparison gives
\[
 \max\{1,b^M/M!\}\le \E_0\prod_j(1+\theta^j)^{a m_j}
 \le [u^M](1-u)^{-b}
 =\frac{b(b+1)\cdots(b+M-1)}{M!}\le\frac{(b+M)^M}{M!}.
\]
Since $\log b=\lambda A\log M+O(1)$, the logarithms of both bounds are
$(\lambda A-1)_+M\log M+O(M)$. This bound holds even when the weights of the
longer cycles grow with $M$. Thus
\[
 \lim_M\Phi_M(\lambda)=\lambda\log(\kappa\ell_1)+(\lambda A-1)_+,
\]
a piecewise linear function with the single breakpoint $1/A$.
\end{proof}

For the converse we use zero field and non-tree couplings on separated scales.
Fix a spanning tree $T$ of $G$ with arbitrary couplings $J_f>0$ ($f\in T$), and
let $e_1,\dots,e_r$ be the non-tree edges, with $\tanh J_{e_i}=t_i\in(0,\varepsilon]$.
Let $P_i$ be the path in $T$ joining the ends of $e_i$, and put
\[
 c_i=\prod_{f\in P_i}\tanh J_f\in(0,1),\qquad
 \ell_i=\log(1+t_ic_i),\qquad
 \kappa=n\log2+\sum_{e\in E}\log\cosh J_e .
\]
In the tree-aligned description the remaining permutations are
$\pi_1,\dots,\pi_r$ (one for each $e_i$), and $\mathrm{fix}(\pi)$ denotes the
number of fixed points.

\begin{lemma}\label[lemma]{lem:separated-weak}
At zero field, for every $M$ and every $M$-sheet cover $H$,
\[
 \Bigl|\log Z_H-M\kappa-\sum_{i=1}^r\ell_i\,\mathrm{fix}(\pi_i)\Bigr|\le C_r\varepsilon^2M
 \qquad(\varepsilon\le1/(4r)),
\]
with $C_r$ depending only on $r$.
\end{lemma}

\begin{proof}
Put $f(s)=\log Z_H$ with the couplings of all lifts of non-tree edges multiplied
by $s\in[0,1]$, the tree couplings being unchanged. Then $f$ is convex, being a
logarithmic moment generating function in $s$, and
$f'(s)=\sum_{\epsilon}J_{\epsilon}\avg{\sigma_x\sigma_y}_{s}$, the sum over lifts $\epsilon=xy$ of
non-tree edges, with $J_\epsilon$ the coupling of the base edge. Hence
$f(0)+f'(0)\le f(1)\le f(0)+f'(1)$.

At $s=0$ the cover is $M$ disjoint copies of $T$ joined by nothing, so
$f(0)=M\log Z_T$ with $\log Z_T=n\log 2+\sum_{f\in T}\log\cosh J_f$, and for a lift
$\epsilon$ of $e_i$ at sheet $k$ the correlation $\avg{\sigma_x\sigma_y}_0$ equals $c_i$ if
$\pi_i(k)=k$ (both ends in the same tree copy, zero field) and $0$ otherwise.
Thus $f'(0)=\sum_iJ_{e_i}c_i\,\mathrm{fix}(\pi_i)$.

At $s=1$ we use the elementary bound
$\avg{\sigma_x\sigma_y}\le\sum_{P}\prod_{e\in P}\tanh J_e$, the sum over self-avoiding
paths $P$ from $x$ to $y$, valid for ferromagnetic zero-field models on any
finite graph: by the high-temperature expansion $\avg{\sigma_x\sigma_y}$ is the ratio of
the weighted sums of edge sets $F$ with odd-degree set $\{x,y\}$ and of even
edge sets; choosing in each such $F$ a self-avoiding path $P\subseteq F$ from $x$
to $y$ by a fixed rule, $F\setminus P$ is even and $F$ is recovered from $(P,F\setminus P)$,
so the numerator is at most $\sum_P w(P)$ times the denominator. For a lift $\epsilon$
of $e_i$ at sheet $k$, the only path without lifts of non-tree edges exists when
$\pi_i(k)=k$ and has weight $c_i$; a path with $m\ge1$ such lifts is determined by
the sequence of the lifts it crosses (inside a tree copy the path between two
given vertices is unique), and from each tree copy at most $2r$ lifts leave.
Hence
\[
 \avg{\sigma_x\sigma_y}_1\le c_i\ones_{\{\pi_i(k)=k\}}+\sum_{m\ge1}(2r\varepsilon)^m
 \le c_i\ones_{\{\pi_i(k)=k\}}+4r\varepsilon ,
\]
and $f'(1)\le\sum_iJ_{e_i}c_i\,\mathrm{fix}(\pi_i)+4r\varepsilon\sum_iJ_{e_i}M$.

Finally $M\kappa-f(0)=M\sum_i\log\cosh J_{e_i}\in[0,2r\varepsilon^2M]$, and
$0\le J_{e_i}c_i-\ell_i\le(\artanh t_i-t_i)+t_i^2\le2\varepsilon^2$ for $\varepsilon\le1/4$,
while $J_{e_i}\le2\varepsilon$. Combining the two bounds on $f(1)$ with
$\mathrm{fix}(\pi_i)\le M$ gives the lemma with $C_r=2r+2r+8r^2$.
\end{proof}

\begin{lemma}\label[lemma]{lem:fixed-point-moment}
For a uniform permutation $\pi\in S_M$ and $\beta\ge0$,
\[
 \lim_{M\to\infty}\frac{1}{\log M!}\log\E\exp\Bigl(\beta\frac{\log M!}{M}\,\mathrm{fix}(\pi)\Bigr)=(\beta-1)_+ .
\]
\end{lemma}

\begin{proof}
The case $\beta=0$ is immediate. Let $\beta>0$.
Since $\E\binom{\mathrm{fix}(\pi)}{j}=1/j!$ for $j\le M$, expanding
$e^{\theta\,\mathrm{fix}}=(1+(e^\theta-1))^{\mathrm{fix}}$ gives
$\E e^{\theta\,\mathrm{fix}(\pi)}=\sum_{j=0}^M(e^\theta-1)^j/j!$. With
$\theta=\beta\log(M!)/M=\beta\log M+O(1)$, the term $j=0$ gives the lower bound $0$
and the term $j=M$, with $\log(e^\theta-1)\ge\theta-1$ for $\theta\ge1$, gives
$\log\E e^{\theta\,\mathrm{fix}}\ge M\theta-M-\log M!=(\beta-1)\log M!-M$. For the
upper bound, $\log((e^\theta-1)^j/j!)\le g(j)=j(\theta-\log j+1)$. The function $g$
is concave with maximum value $e^\theta$ at $j=e^\theta$. Hence on $0\le j\le M$ it is at
most $\min(e^\theta,M)\le\min(M^\beta,M)$ if $e^\theta\le M$, and at most
$g(M)=M(\theta-\log M+1)$ otherwise; there are $M+1$ terms. After division by
$\log M!$ the first bound is $o(1)$, and the second is $\beta-1+o(1)$.
\end{proof}

\begin{proof}[Proof of (3)$\Rightarrow$(2)]
Suppose $r\ge2$. Take the tree couplings fixed, let
$K\ge8\max_{i,j}c_i/c_j$ and $t_i=\varepsilon K^{1-i}$. Since
$t(1-t)\le\log(1+t)\le t$, for $\varepsilon\le1/2$ we have $\ell_i\ge4\ell_{i+1}$, so the
points $\kappa_i=1/\ell_i$ satisfy $\kappa_{i+1}\ge4\kappa_i$ and the intervals
$I_i=[\kappa_i/2,3\kappa_i/2]$ are pairwise disjoint, with $\kappa_j\in I_i$ only for $j=i$.

By \cref{lem:separated-weak}, with $q=\lambda\log(M!)/M$ and the independence of
$\pi_1,\dots,\pi_r$ under $\Pb_0$,
\[
 \Bigl|\Phi_M(\lambda)-\lambda\kappa-\sum_{i=1}^r\frac{\log\E e^{q\ell_i\mathrm{fix}(\pi_i)}}{\log M!}\Bigr|
 \le C_r\varepsilon^2\lambda .
\]
By \cref{lem:fixed-point-moment}, every limit point $\Phi_*$ of $\Phi_M$ (pointwise
along a subsequence) satisfies $\abs{\Phi_*(\lambda)-\Psi(\lambda)}\le C_r\varepsilon^2\lambda$ with
$\Psi(\lambda)=\lambda\kappa+\sum_i(\lambda\ell_i-1)_+$. On $I_i$ all terms of $\Psi$ except the
$i$-th are affine, so
$\Psi(\kappa_i/2)+\Psi(3\kappa_i/2)-2\Psi(\kappa_i)=\ell_i\kappa_i/2=1/2$, and
\[
 \Phi_*(\kappa_i/2)+\Phi_*(3\kappa_i/2)-2\Phi_*(\kappa_i)\ge\tfrac12-4C_r\varepsilon^2\kappa_i
 \ge\tfrac12-\frac{8C_rK^{r-1}\varepsilon}{\min_jc_j}>0
\]
for $\varepsilon$ small, since $\kappa_i\le\kappa_r\le2K^{r-1}/(\varepsilon\min_jc_j)$. Hence no
limit point is affine on any of the $r$ disjoint intervals $I_i$. If $\Phi_M$
converged to a piecewise linear function, it would have a breakpoint in the
interior of each $I_i$, hence at least $r\ge2$ breakpoints. So (3) fails at zero
field.
\end{proof}

The argument gives more than needed: for separated non-tree couplings every limit
point of $\Phi_M$ is within $C_r\varepsilon^2\lambda$ of the function $\Psi$ with $r$
breakpoints $1/\ell_i$. For the bases of
\cref{sec:two-cycles} the two breakpoints are also proved in \cref{thm:D}.

For the fixed tree couplings, the weighted nonbacktracking matrix
at $\varepsilon=0$ is nilpotent. By continuity its radius stays below one
for small $\varepsilon$. Thus by \cref{prop:known-uniqueness}(c) all covers
then have a unique positive BP solution.
\emph{A wiring transition says nothing by itself about the number of BP
solutions at the selection couplings.} The first example of this paper is the
unicyclic case of the proof above: on every cover of a single cycle the
positive solution is unique (Weiss), while the selected wiring jumps from
cycles of diverging length to fixed points at $\lambda=1/A$,
in the sense of the fraction of sheets on either side of the transition
(\cref{lem:cycle-law} below).

\subsection{How the tilt changes the count at fixed couplings}\label{sec:setup-fixed}

The next theorem fixes the couplings above the uniqueness threshold
and varies only the tilt. Write $\rho_K=\rho(B_K)$ for the spectral
radius of the unweighted nonbacktracking matrix on the $2$-core $K$.

\begin{theorem}\label{thm:fixed-coupling}
Let $r\ge3$ and let $e=ab$ be a non-bridge edge. Put $F=G-e$ and let
$K$ be its $2$-core, so that $\rho_K>1$. At
zero field take $\tanh J_f=t$ on $E(F)$ with $0<t-\rho_K^{-1}$ sufficiently small
(depending on $G,e$), and then $J_e=u>0$ sufficiently small (depending on
$G,e,t$). Tilt $\Pb_0$, or $\Pb_0^{\rm con}$, by $Z_H^{\lambda\log(M!)/M}$, using
the same couplings for selection and for BP. There are
$0<\lambda_0<\lambda_1<\infty$ such that, for each fixed $\lambda$, with
probability tending to one under both laws:
\begin{center}
\begin{tabular}{lccc}
\toprule
range & $\Npos(H)$ & $\Natt(H)$ & first Lee--Yang angle $\varphi_1(H)$\\
\midrule
$0\le\lambda\le\lambda_0$ & $3$ & $2$ & $\varphi_1(H)\le C M^{-\alpha}$\\
$\lambda\ge\lambda_1$ & $3^M$ & $2^M$ & $\varphi_1(H)\ge\epsilon_*$ for a fixed $\epsilon_*>0$\\
\bottomrule
\end{tabular}
\end{center}
For the full law the last breakpoint of the selection exponent is
$\lambda_{\rm last}=1/\log(1+\tanh u\,\avg{\sigma_a\sigma_b}_{F,0})>\lambda_1$, and the
solution counts are the same on both sides of it; under connectivity this
breakpoint is absent. Here $\varphi_1$ is the smallest absolute argument of
a zero in the activity $z=e^{2h}$. The constants $C,\alpha,\epsilon_*>0$
are independent of $M$.
\end{theorem}

Here the last breakpoint refers to the limiting exponent on
$[\lambda_1,\infty)$, where its existence is part of the assertion.
The positions and the number of changes between $\lambda_0$ and $\lambda_1$ are
not determined. The proof is given in \cref{sec:fixed-coupling-proof}; its
three ingredients are an expansion estimate for two permutations that survives
a small tilt, a variance argument showing that all solutions descend to the
base on expanding covers, and a perturbation argument for $M$ weakly coupled
copies of $F$. The base has exactly three positive solutions, as described by
\cite[\S4.1]{mooijKappen2005properties}; for completeness we give the short
proof for our parameter range in \cref{lem:three-roots}.

\begin{remark}[Two scales]\label[remark]{rem:two-scales}
\Cref{thm:fixed-coupling,thm:D} use $q=\lambda\log(M!)/M$, \cref{thm:A,thm:B}
use $q_M$ with $q_M/\log M\to\lambda$. Replacing $\lambda\log M$ by $\lambda\log(M!)/M$ shifts $q$ by
$-\lambda+o(1)$. Since $p_H$ is bounded, the density ratio lies between
$e^{-CM}$ and $e^{CM}$. This preserves the leading exponent and exponential
bounds at speed $M\log M$, but the shift matters in bounded windows in $q$.
For general $q_M/\log M\to\lambda$ the log density ratio is only $o(M\log M)$.
\end{remark}

\subsection{One tilted permutation}

The same permutation occurs on a single cycle, at the last transition
of \cref{thm:D}, and in the proof of \cref{thm:critical}. We give the
estimate at both scales since the shift in \cref{rem:two-scales}
affects the fraction of fixed points.

\begin{lemma}\label[lemma]{lem:cycle-law}
Let $0<p<1$, $a_M\ge0$, $a_M/\log M\to\lambda<\infty$, and write
$A_j=\log(1+p^j)$, $b_j=e^{a_M A_j}$. Weight a uniform permutation by
$W=\prod_j b_j^{m_j}$, with $m_j$ its number of $j$-cycles. Then
\[
 \frac{\log\E_{\rm unif} W}{\log M!}\longrightarrow(\lambda A_1-1)_+.
\]
For every fixed $\eta>0$, outside a set of tilted probability at most
$e^{-c_\eta M}$ for large $M$,
\[
 \left|\frac{m_1}{M}-\min(1,b_1/M)\right|\le\eta,\qquad
 \frac1M\sum_{j\ge2}m_j\le\eta .
\]
\end{lemma}

\begin{proof}
For any cycle type, uniformly in $M$, its log probability before weighting is
\[
 -\sum_j\log(j^{m_j}m_j!)=-(\log M)\sum_jm_j+O(M).
\]
Indeed, with $x_j=jm_j/M$, Stirling's error together with the linear
terms is $O(M)$. Using $x\log(1/x)\le jx+e^{-j-1}$, we have
\[
 \sum_j(x_j/j)\log(1/x_j)\le\sum_j(x_j+e^{-j-1}/j)\le2 .
\]
There are at most $2^M$ types by comparison with ordered compositions.
In units of $M\log M$ their weighted log contributions are therefore
\[
 \sum_j\frac{jm_j}{M}\frac{\lambda A_j-1}{j}+o(1)
 \le (\lambda A_1-1)_++o(1).
\]
The bounds $W\ge1$ and $\E_{\rm unif}W\ge b_1^M/M!$ give the matching
lower estimate. If $\lambda A_1<1$, a positive density of cycles costs
a fixed amount on this scale. If $\lambda A_1>1$, then
$\sup_{j\ge2}(\lambda A_j-1)/j<\lambda A_1-1$, so the same holds for
a positive fraction of moved points. In either case violations of the
two bounds have probability at most $e^{-\Omega_\eta(M\log M)}$.

Suppose $\lambda A_1=1$. The bound on nontrivial cycles still follows
since $\lambda A_j-1\le\lambda A_2-1<0$ for $j\ge2$. For $m_1=k$ the
weighted contribution is
\[
 \frac{b_1^k}{k!}\,[z^{M-k}]
 \exp\Bigl(\sum_{j\ge2}b_jz^j/j\Bigr).
\]
The coefficient vanishes for $M-k=1$. Otherwise it lies between
$1/M$ and $\exp(b_2(1+\log M))=e^{o(M)}$, by retaining a single cycle
(or the empty set) and by evaluating the series truncated at $j=M$
at $z=1$. Thus for $x=k/M$ the log contribution divided by $M$ is
$F_M(x)+o(1)$ uniformly over feasible $k$, where
$F_M(x)=x(1+\log(b_1/M)-\log x)$ and $F_M(0)=0$.
Its maximum on $[0,1]$ is at $x_*=\min(1,b_1/M)$, and
$F_M(x_*)-F_M(x)\ge (x-x_*)^2/2$ since $F_M''(x)=-1/x$.
Rounding $Mx_*$ to a feasible integer within two units changes $F_M$
by $o(1)$, since $\log(b_1/M)=o(\log M)$ and $x\log x$ is uniformly
continuous. Summing over at most $M+1$ terms proves the claim.
\end{proof}

\section{The phase cost and the number of real solutions}\label{sec:real}

We treat bases of cycle rank $r\ge1$ in the proofs below. We give
the tree case separately just after the statement of \cref{thm:A}.

\subsection{Real solutions on a single cover}

Negative messages are allowed throughout this section. The lower bound in the
next theorem is known; we state it for covers because it fixes what an exponential
count of real solutions does and does not say.

\begin{theorem}[Watanabe {\cite[Theorem~1.2(ii)]{watanabe2026binaryfixedpoints}}]\label{thm:real-lower}
Let $K$ be a finite loopless multigraph and fix finite real couplings $\hJ_e\ne0$.
For every real field $\hh\in\R^{V(K)}$, every Eulerian edge subset of $K$ is
the set of edges carrying negative messages of at least one admissible real
solution. Hence $R_K(\hJ,\hh)\ge2^{\nu(K)}$, where $\nu(K)=\abs{E(K)}-\abs{V(K)}+c(K)$.
\end{theorem}

The cited paper is a preprint. A cover of a simple graph is simple, so with
\eqref{eq:cover-rank} the theorem gives, for every cover $H$ and all real fields
on $H$,
\begin{equation}\label{eq:real-lower-cover}
 \frac1M\log_2 R(H)\ \ge\ r-1+\frac{c(H)}{M}\ \ge\ r-1 .
\end{equation}
Thus the number of real solutions on any cover of a base with $r\ge2$ grows
exponentially in $M$, whatever the wiring and the measurement parameters, as
long as all couplings are nonzero. This growth is a consequence of the cycle
space, not of the wiring. The subject of this paper is the count of
\emph{positive} solutions, separated or not, and how it depends on the selected
wiring. Real solutions enter only through the following observation: under a
measurement condition uniform in the cover, \eqref{eq:real-lower-cover} is an
equality and therefore reads off the number of components of the cover.

\paragraph{Measurement conditions.} Let $\hJ_e\ne0$ be pulled back from $G$,
let $D$ be the maximum degree of $G$ and $d_v$ the degree of a vertex. The
fields $\hh_v$ on $H$ are arbitrary reals, not necessarily pulled back. We
impose one of the following.
\begin{enumerate}[label=\textup{(\Alph*)},leftmargin=2.2em]
\item[\textup{(W)}] \emph{Weak coupling.} With $t_e=\abs{\tanh\hJ_e}$, the
 nonnegative symmetric $n\times n$ matrix
 \[
  \cA_{vv}=\sum_{e\ni v}\frac{t_e^2}{1-t_e^2},\qquad
  \cA_{vw}=\sum_{e:\,v\sim w}\frac{t_e}{1-t_e^2}\ (v\ne w)
 \]
 has spectral radius $\rho(\cA)<1$. For example $\max_e t_e<1/(D+1)$ suffices.
\item[\textup{(S)}] \emph{Strong field.} For some $L>\max_e\abs{\hJ_e}$,
 \[
  \delta=\max_e\frac{\sinh(2\abs{\hJ_e})}{\cosh(2\abs{\hJ_e})+\cosh(2(L-\abs{\hJ_e}))},
  \qquad \frac{D\delta}{1-\delta}<1,
 \]
 and every vertex $v$ of $H$ satisfies
 $\abs{\hh_v}>\sum_{e\ni v}\abs{\hJ_e}+\max(1,d_v-1)L$.
\end{enumerate}
Both conditions are uniform over covers. Condition (W) is tested on $G$, and the thresholds in
(S) are checked vertex by vertex on $H$ with constants that depend only on $G$
and $\hJ$.

\Needspace{5\baselineskip}
\begin{proposition}\label[proposition]{prop:real-count}
Under \textup{(W)} or \textup{(S)}, for every finite cover $H$ of $G$ (connected
or not, of any number of sheets) and all admissible fields, every Eulerian
subset of $E(H)$ carries exactly one admissible real solution; all real
solutions are nondegenerate, and
\begin{equation}\label{eq:real-count}
 \Npos(H)=1,\qquad \frac1M\log_2R(H)=r-1+\frac{c(H)}M .
\end{equation}
\end{proposition}

\begin{proof}
\Cref{app:sectors} (\cref{prop:sector-unique-weak,prop:sector-unique-strong})
shows that each Eulerian sector of $H$ contains exactly one admissible real
solution, which is nondegenerate. The positive solutions form the sector of the
empty set. Indeed by the sign result in \cref{app:sectors} all real
solutions occur in these sectors. Over $\F_2$ the incidence matrix has
rank $\abs{V(H)}-c(H)$ by restriction to a spanning forest, and its
kernel consists of the Eulerian edge sets. Thus there are $2^{\nu(H)}$
such sets, and \eqref{eq:cover-rank}
gives the formula.
\end{proof}

\paragraph{Local laws.} In the tree-aligned description of
\cref{sec:setup-covers} a cover is an $r$-tuple of permutations of $[M]$. Its
\emph{empirical local law} $\mathcal L_H$ is the law of the rooted Schreier graph seen
from a uniformly chosen point of $[M]$; $\cX_r$ is the closure of all such laws
(\cref{app:local-laws}). For $\nu\in\cX_r$ let $O$ be the orbit of the root and
\[
 a(\nu)=\E_\nu\bigl[\abs{O}^{-1}\bigr],\qquad \abs{O}^{-1}=0 \text{ on infinite orbits}.
\]
For a finite cover $a(\mathcal L_H)=M^{-1}\sum_{k}\abs{O_k}^{-1}=c(H)/M$. The function
$a$ is continuous on $\cX_r$: the event $\{\abs O\le K\}$ and the value of
$\abs{O}$ on it are determined by the ball of radius $K$, and the remaining
contribution is at most $1/K$. Hence, under (W) or (S), if $\mathcal L_H\to\nu$ then
$M^{-1}\log_2R(H)\to r-1+a(\nu)$.

\begin{remark}\label[remark]{rem:betti}
For $\nu\in\cX_r$ let $\mathcal R_\nu$ be the orbit equivalence relation of the
action of the free group on rooted graphs with independent uniform
$[0,1]$ vertex marks. Write $\tilde\nu$ for the marked law. Almost surely
the marks distinguish the vertices even when the unmarked graph has
automorphisms. The zeroth $\ell^2$-Betti number in the sense of Gaboriau
\cite{gaboriau2002invariants} is $\int\abs{[x]}^{-1}d\tilde\nu(x)=a(\nu)$: the
reduced zeroth $\ell^2$-homology is the space of $\ell^2$-functions constant on
classes, and the diagonal of its projection at the root is $1/\abs O$ on finite
classes and $0$ on infinite ones. Thus the limit is
$r-1+\beta_0^{(2)}(\mathcal R_\nu)$. We do not use this identification.
\end{remark}

\subsection{Which exponent the selected wiring shows}

The selection model is the ferromagnetic one of \cref{sec:setup-covers} on
full covers (no connectivity condition). Put
\[
 U_M(\lambda)=\frac{\log\E_0Z_H^{\lambda\log M}}{M\log M}\quad(M\ge2),\qquad
 U=\limsup_{M\to\infty}U_M,\qquad
 b_\pm(\lambda)=\lambda U'_\pm(\lambda)-U(\lambda)\quad(\lambda>0).
\]
Each $U_M$ is convex and $p_H$ is uniformly bounded. Thus $U$ is
finite and convex by taking the upper limit in the convexity inequality, and
$b_\pm$ is minus the intercept of a supporting line: the \emph{cost} of the
phase. We tilt by $Z_H^{q_M}$ with real $q_M$, $q_M/\log M\to\lambda$.

\begin{maintheorem}\label{thm:A}
Let $\lambda>0$ be a point of differentiability of $U$, put $b=\lambda U'(\lambda)-U(\lambda)$,
and let $M\to\infty$ along any subsequence on which $U_M(\lambda)\to U(\lambda)$.
For $q_M/\log M\to\lambda$, under the tilted laws $\Pb_{q_M}$,
\begin{equation}\label{eq:thmA}
 \frac{c(H)}M\ \Pto\ (b-r+1)_+ ,
\end{equation}
and the probability of a deviation of fixed size is $e^{-\Omega(M\log M)}$.
Consequently, for a measurement satisfying \textup{(W)} or \textup{(S)},
\[
 \frac1M\log_2R(H)\ \Pto\ \max\{r-1,b\},\qquad \Npos(H)=1 .
\]
If $b>r-1$, then $d=(b-r+1)^{-1}$ is a positive integer, $U_M(\lambda)\to U(\lambda)$
along the full sequence, and connected components with exactly $d$ sheets
contain all but $o_{\Pb}(M)$ sheets. If $b\le r-1$, then for every fixed $K$ the
fraction of sheets in components with at most $K$ sheets tends to zero in
probability.
\end{maintheorem}

\paragraph{Tree bases.}
If $r=0$, every cover is a disjoint union of $M$ copies of $G$.
Thus $c(H)=M$ and $U_M(\lambda)=\lambda p_G$, giving $b=0>r-1$
and $d=1$. Recursion from the leaves determines each message uniquely
and gives positive ratios, even when we allow all admissible real
solutions. Hence $R=\Npos=\Nsep=1$ for every $\epsilon>0$.
This proves \cref{thm:A,thm:B} for trees.

\paragraph{Connected covers.}
For a measurement satisfying (W) or (S) on a connected cover,
$c(H)=1$, so \eqref{eq:real-count} gives
$M^{-1}\log_2R(H)=r-1+1/M$ for every connected cover: the real count cannot
distinguish connected wirings.

\paragraph{Breakpoints.}
At a breakpoint $b_-<b_+$ of $U$, let $f(s)=(s-r+1)_+$ and let $\ell$ be the affine
function agreeing with $f$ at $b_\pm$. Along a subsequence as above,
\begin{equation}\label{eq:band}
 \dist\Bigl(\bigl(\lambda p_H-U(\lambda),\,c(H)/M\bigr),\
 \{(s,z):b_-\le s\le b_+,\ f(s)\le z\le\ell(s)\}\Bigr)\ \Pto\ 0 .
\end{equation}
If $b_+\le r-1$ or $b_-\ge r-1$, the band is a segment. This inclusion alone gives no mixing probabilities.
When $b_->r-1$, \cref{prop:kink} identifies the component fractions
by an exact conditional count.

\begin{proof}[Proof of \cref{thm:A} and \eqref{eq:band}]
We use the facts collected in \cref{app:local-laws}: the pressure extends to a
continuous affine function $p$ on $\cX_r$ (\cref{lem:pressure-continuous}); the
upper exponent $h^{+}$ is upper semicontinuous with values in $[0,r]$; and
\begin{equation}\label{eq:variational}
 U(\lambda)=\max_{\nu\in\cX_r}\{\lambda p(\nu)+h^{+}(\nu)-r\},
\end{equation}
together with the closed-set upper bound of \cref{prop:variational}.

\emph{Step 1: maximizers have cost $b$.} Let $\nu$ be a maximizer in
\eqref{eq:variational}. For every $\lambda'>0$,
$U(\lambda')\ge\lambda'p(\nu)+h^{+}(\nu)-r=U(\lambda)+(\lambda'-\lambda)p(\nu)$, so
$p(\nu)$ is a subgradient of $U$ at $\lambda$ and
$r-h^{+}(\nu)=\lambda p(\nu)-U(\lambda)\in[b_-,b_+]$.

\emph{Step 2: pieces of a maximizer are maximizers.} For each isomorphism type
$i$ (over $G$) of finite connected cover, the event ``the component of the root
has type $i$'' is invariant under moving the root, and so is ``the orbit of the
root is infinite''. By \cref{lem:splitting}, conditioning a maximizer $\nu$ on
an invariant event of probability $w\in(0,1)$ gives two laws $\nu',\nu''\in\cX_r$
with $\nu=w\nu'+(1-w)\nu''$ and $h^{+}(\nu)\le wh^{+}(\nu')+(1-w)h^{+}(\nu'')$. Since
$p$ is affine,
\[
 U(\lambda)=\lambda p(\nu)+h^{+}(\nu)-r
 \le w\bigl(\lambda p(\nu')+h^{+}(\nu')-r\bigr)+(1-w)\bigl(\lambda p(\nu'')+h^{+}(\nu'')-r\bigr)\le U(\lambda),
\]
so $\nu'$ and $\nu''$ are maximizers. Applying this to the events above, every
finite type $i$ charged by $\nu$, with weight $x_i$, gives a maximizer $\nu_i$,
the uniformly rooted law of type $i$ (invariance under moving the
root forces the uniform law on the vertices of a finite transitive
permutation action). If the infinite part has weight
$x_\infty>0$ it gives a maximizer $\nu_{\rm inf}$ concentrated on infinite orbits.

\emph{Step 3: costs of pure pieces.} By \cref{lem:entropy-values}, a type with
$d_i$ sheets has $h^{+}(\nu_i)=1-1/d_i$, i.e.\ cost $r-1+1/d_i>r-1$, whereas
$h^{+}(\nu_{\rm inf})\ge1$, i.e.\ cost $\le r-1$. At a differentiability point all
costs equal $b$ by Step~1. If $b>r-1$ there is no infinite part and every
charged type has $1/d_i=b-r+1$; so $d=(b-r+1)^{-1}$ is an integer and
$a(\nu)=\sum_ix_i/d=b-r+1$. If $b\le r-1$, no finite type is charged and
$a(\nu)=0$. In both cases $a\equiv(b-r+1)_+$ on the compact set $\mathcal M$ of
maximizers.

\emph{Step 4: concentration.} Let $O$ be an open neighbourhood of $\mathcal M$.
The function $\lambda p+h^{+}-r$ is upper semicontinuous and is $<U(\lambda)$ on
the compact set $\cX_r\setminus O$, hence $\le U(\lambda)-\eta$ there for some
$\eta>0$. Since $\abs{q_M-\lambda\log M}=o(\log M)$ and $p_H$ is bounded, replacing
$q_M$ by $\lambda\log M$ changes logarithms of expectations by $o(M\log M)$.
By \cref{prop:variational} and $U_M(\lambda)\to U(\lambda)$ along the subsequence,
\[
 \Pb_{q_M}(\mathcal L_H\notin O)
 =\frac{\E_0[\ones_{\{\mathcal L_H\notin O\}}Z_H^{q_M}]}{\E_0Z_H^{q_M}}
 \le\exp\bigl(-(\eta-o(1))M\log M\bigr).
\]
Continuity of $a$ and $a(\mathcal L_H)=c(H)/M$ give \eqref{eq:thmA} with the stated
deviation bound. With \cref{prop:real-count}, $M^{-1}\log_2R=r-1+c/M\to\max\{r-1,b\}$.
The statement about components with at most $K$ sheets follows in the same
way, since their fraction is a continuous function of the local law and vanishes
on $\mathcal M$ when $b\le r-1$.

\emph{Step 5: the full sequence when $b>r-1$.} Let $i$ be a charged type. By
\cref{lem:finite-type-lower}, $\liminf_MU_M(\lambda)\ge\lambda p(\nu_i)-(r-1+1/d)$,
which equals $U(\lambda)$ because $\nu_i$ is a maximizer. Hence $U_M(\lambda)\to U(\lambda)$
along the full sequence, and the previous steps apply to it; the
concentration of $\mathcal L_H$ near $\mathcal M$, on which all mass sits in
$d$-sheet components, gives the last assertion.

\emph{Breakpoints.} Steps 1--2 still give, for each maximizer $\nu$, the
quantity $s(\nu)=\lambda p(\nu)-U(\lambda)=r-h^{+}(\nu)$ in $[b_-,b_+]$, and each pure
piece $\nu_j$ satisfies $a(\nu_j)=f(s(\nu_j))$ with $s(\nu_j)\in[b_-,b_+]$, by Step~3.
Both $s$ and $a$ are affine on $\cX_r$, so $(s(\nu),a(\nu))$ lies in the convex hull of
the graph of $f$ over $[b_-,b_+]$, which is the band in \eqref{eq:band}. (Countable
mixtures are handled by splitting off finitely many pieces and bounding the rest
by the uniform bounds on $p$ and $a$.) Step 4 and continuity of $p$ and $a$
give \eqref{eq:band}.
\end{proof}

\begin{remark}\label[remark]{rem:A-scope}
The general statement is along a subsequence realizing the upper
limit at the chosen $\lambda$. Differentiability alone has not been
used to infer convergence of $U_M$. An active finite type suffices
for that step. At a breakpoint the band \eqref{eq:band} need not collapse
to a point. For instance, in \cref{rem:conditioning} the limiting
one-sheet fractions at coexistence are $x_c$ and $1$. On the first
phase $c(H)/M\le (1+D_M)/2$ and on the second $c(H)/M\ge D_M$,
so the component density cannot concentrate at a single value.
Conditions (W) and (S) apply to the measurement. The count at
the selection couplings need not obey \eqref{eq:real-count}.
\end{remark}

\section{When positive solutions can be counted}\label{sec:positive}

If $b>r-1$ in \cref{thm:A}, components of finitely many types
contain all but $o_{\Pb}(M)$ sheets. The BP system splits over
components, so the main task is to control the solutions on the
remaining sheets, including solutions arbitrarily close to each other.

\subsection{Statement}

Let $\lambda$ be a differentiability point with $b>r-1$ and $d=(b-r+1)^{-1}$, as
in \cref{thm:A}. Call a finite connected cover type $i$ \emph{active} if its
uniformly rooted law is a maximizer of \eqref{eq:variational}; by Step~3 of the
proof of \cref{thm:A} every active type has $d$ sheets and pressure
\begin{equation}\label{eq:active}
 \lambda p_i-(r-1+1/d)=U(\lambda),\qquad p_i=d^{-1}\log Z_i ,
\end{equation}
and there are finitely many of them (\cref{lem:finitely-many-active}). Let
$a_i$ be the order of the automorphism group of type $i$ over $G$ (deck
transformations preserving the projection). The measurement model is now
\emph{any} pull-back of fixed finite real couplings and fields from $G$;
negative couplings, zero couplings and degenerate parameters are allowed. For
an active type $i$ let $k_i$ be its number of positive solutions and $R_i$ its
number of admissible real solutions (both finite by \cref{rem:finiteness}).

\Needspace{10\baselineskip}
\begin{maintheorem}\label{thm:B}
In this situation, along the full sequence:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item the fraction of sheets in components of active type $i$ converges in
 probability to
 \begin{equation}\label{eq:type-fractions}
  x_i=\frac{1/a_i}{\sum_{j\ \rm active}1/a_j};
 \end{equation}
\item there is $\epsilon_0>0$ such that for every fixed $0<\epsilon\le\epsilon_0$,
 \begin{equation}\label{eq:thmB}
  \frac1M\bigl(\log\Npos(H),\ \log\Nsep(H),\ \log R(H)\bigr)\ \Pto\
  \sum_{i\ \rm active}\frac{x_i}{d}\,(\log k_i,\ \log k_i,\ \log R_i);
 \end{equation}
\item for every fixed $\epsilon>0$, $M^{-1}\log\Nsep(H)$ converges in probability
 to a constant (possibly smaller than the value in \eqref{eq:thmB}).
\end{enumerate}
Logarithms are natural; to compare with \cref{thm:A}, divide the last
coordinate by $\log2$.
\end{maintheorem}

The fractions are determined by the automorphism counts alone, because all
active types have the same pressure. In particular \emph{the cost determines
only the size $d$ of the selected components}; active types with the same $d$
may carry different $k_i$ and $R_i$, and we make no assumption that they agree.

\paragraph{Breakpoints.} At a breakpoint $b_-<b_+$ the limits depend on the
window of width $O(1)$ in $q$, and three cases must be kept apart: the two sides
$\lambda'\to\lambda^\pm$ (covered by \cref{thm:B} at the nearby differentiability points),
and the breakpoint itself with $q_M=\lambda\log M+y+o(1)$, which is the following
statement. Call a finite connected type $i$ \emph{active at $\lambda$} if its
uniformly rooted law is a maximizer of \eqref{eq:variational}, i.e.\
$\lambda p_i-(r-1+1/d_i)=U(\lambda)$, where now the sizes $d_i$ may differ.

\begin{proposition}\label[proposition]{prop:kink}
Let $\lambda>0$ be a breakpoint with $b_->r-1$, and let $q_M=\lambda\log M+y+o(1)$
for a fixed real $y$. Then there are finitely many active types, $U_M(\lambda)\to U(\lambda)$
along the full sequence, and the fraction of sheets in components of active type
$i$ converges in probability to
\begin{equation}\label{eq:kink-fractions}
 x_i(y)=\frac{d_i}{a_i}\exp\{d_i(yp_i-\rho(y))\},\qquad \sum_ix_i(y)=1,
\end{equation}
where $\rho(y)\in\R$ is determined by the normalization. Every $x_i(y)$ is positive.
Consequently \eqref{eq:thmB} holds with $x_i/d$ replaced by $x_i(y)/d_i$.
\end{proposition}

At a breakpoint the active types have at least two different pressures (their
pressures are subgradients, and both $U'_\pm(\lambda)$ occur by Step~1 of the proof
of \cref{thm:A} applied to the one-sided limits of maximizers), hence at least
two different sizes, since $\lambda p_i=U(\lambda)+r-1+1/d_i$. As $y\to+\infty$ (resp.\
$-\infty$) the fractions \eqref{eq:kink-fractions} concentrate on the active types of
largest (resp.\ smallest) pressure. We make no statement when $q_M-\lambda\log M$ is
unbounded, nor at breakpoints with $b_-\le r-1$.

\subsection{Proof}

\begin{lemma}\label[lemma]{lem:finitely-many-active}
There are finitely many active types. For each fixed $\eta>0$ the
probability that more than $\eta M$ sheets lie outside active components
is at most $e^{-\Omega_\eta(M\log M)}$.
\end{lemma}

\begin{proof}
Active types have exactly $d$ sheets, and there are finitely many connected
$d$-sheet covers of $G$. By the proof of \cref{thm:A} (Step 4, applied to the
full sequence by Step 5), it suffices to apply the closed-set bound
to the laws assigning mass at least $\eta$ to the complement of the active
types. The union of the active types is a cylinder event and has mass one under every
maximizer, so this closed set contains no maximizer.
\end{proof}

\begin{proof}[Proof of \cref{thm:B}\textup{(i)}]
Condition on the set $S\subset[M]$ of sheets lying in active components, on the
number $l$ of those components, and on the wiring outside $S$. Each way of
splitting $S$ into $l$ blocks of $d$ sheets and putting a type $i$ on a block
is realized by $d!/a_i$ labelled wirings of that block, all with the same weight
$Z_i^{q_M}=e^{q_Mdp_i}$, independent of $i$ by \eqref{eq:active}. Hence, given the
partition into blocks, the types are independent with
$\Pb(\text{type } i)\propto1/a_i$, and the number of components of each type is
multinomial with $l$ trials. Since $dl/M\to1$ in probability by
\cref{lem:finitely-many-active}, the law of large numbers gives (i). The
argument does not need $q_M-\lambda\log M$ to be bounded.
\end{proof}

\begin{proof}[Proof of \cref{thm:B}\textup{(ii)}]
The BP system on a disjoint union is the product of the systems on the
components, and admissibility is checked componentwise. Hence
\[
 \Npos(H)=\prod_{C}\Npos(C),\qquad R(H)=\prod_CR(C)
\]
over components $C$. Write $H=H_{\rm act}\sqcup H_{\rm rem}$ with $m$ sheets in the
remainder, $m=o_{\Pb}(M)$. Every component has at least one positive solution
(\cref{sec:setup-bp}), so $1\le\Npos(H_{\rm rem})\le R(H_{\rm rem})$.

We bound $R(H_{\rm rem})$. By \cref{rem:finiteness} every admissible complex
solution on $H_{\rm rem}$ is an isolated point of the open subset
$\{D\ne0\}$ of the affine variety defined by the cleared equations
$f_\alpha=y_\alpha(X_\alpha+a_{e(\alpha)})-(a_{e(\alpha)}X_\alpha+1)$, $\alpha\in A(H_{\rm rem})$,
where $D$ is the product of all coordinates, update denominators and vertex
normalizers. Hence it is an isolated point of the variety itself. There are
$2m\abs{E}$ equations and as many unknowns, and $\deg f_\alpha\le d_{t(\alpha)}\le D_G$, the
maximum degree of $G$. Homogenize each equation separately. An isolated
affine solution remains an isolated component of the projective
intersection in its affine chart. By B\'ezout's inequality
\cite[Example~8.4.6]{fulton1998intersection}, the number of such
components is bounded by the product of the degrees even if other
components have positive dimension. For reducible hypersurfaces apply
the bound to each choice of an irreducible factor per equation and
sum. Hence
\[
 R(H_{\rm rem})\le D_G^{\,2m\abs{E}}=e^{o_{\Pb}(M)} .
\]
(Zero couplings are allowed: then $f_\alpha=(y_\alpha-1)(X_\alpha+1)$.)

For the active part, the types are finitely many and each has a finite set of
positive solutions, so there is $\epsilon_0>0$ such that any two distinct
positive solutions of the same active type are at max-distance at least $\epsilon_0$.
Fix one positive solution on $H_{\rm rem}$ and combine it with arbitrary positive
solutions on the active components; two different combinations differ on some
active component and are therefore $\epsilon$-separated for $\epsilon\le\epsilon_0$. With $l_i$
the number of components of type $i$,
\[
 \prod_ik_i^{l_i}\le\Nsep(H)\le\Npos(H)\le\prod_ik_i^{l_i}\cdot e^{o_{\Pb}(M)},
\]
and similarly $R(H)=\prod_iR_i^{l_i}\,e^{o_{\Pb}(M)}$. Since $l_i/M\to x_i/d$ by (i),
\eqref{eq:thmB} follows.
\end{proof}

\begin{proof}[Proof of \cref{thm:B}\textup{(iii)}]
Fix $\epsilon>0$. For a vector $n=(n_i)$ of numbers of active components, let
$F_\epsilon(n)$ be the logarithm of the maximal size of an $\epsilon$-separated set of
positive solutions on the disjoint union with $n_i$ components of type $i$
($F_\epsilon(0)=0$). Taking products of separated sets gives
$F_\epsilon(n)+F_\epsilon(n')\le F_\epsilon(n+n')$; fixing the solution on the added components
and separating the rest gives $F_\epsilon(n+n')\le F_\epsilon(n)+\sum_in'_i\log k_i$. Thus
$F_\epsilon$ is monotone in each coordinate, and with $z_i=x_i/d$ the sequence
$M\mapsto F_\epsilon(\lfloor Mz\rfloor)$ is superadditive, since
$\lfloor (M+L)z\rfloor\ge\lfloor Mz\rfloor+\lfloor Lz\rfloor$ componentwise.
It is bounded above by a linear function, so Fekete's lemma gives that
$F_\epsilon(\lfloor Mz\rfloor)/M$ converges to its supremum. The counting error
$\sum_i\abs{l_i-\lfloor Mz_i\rfloor}\log k_i$ is $o_{\Pb}(M)$ by (i), and the remainder
contributes $o_{\Pb}(M)$ as above. This argument does not require separated sets of optimal size
to factor across components.
\end{proof}

\begin{proof}[Proof of \cref{prop:kink}]
\emph{Maximizers.} By Steps~1--3 of the proof of \cref{thm:A}, which do not use
differentiability, every maximizer $\nu$ of \eqref{eq:variational} has
$r-h^{+}(\nu)\in[b_-,b_+]$, its pure pieces are maximizers, and a piece on infinite
orbits would have cost at most $r-1<b_-$. So every maximizer is a mixture of
active finite types, and active types have cost
$r-1+1/d_i\ge b_->r-1$, i.e.\ $d_i\le(b_--r+1)^{-1}$; there are finitely many. Since
the set of maximizers is nonempty, an active type exists, and
\cref{lem:finite-type-lower} gives $\liminf_MU_M(\lambda)\ge U(\lambda)$, so
$U_M(\lambda)\to U(\lambda)$. Step~4 of the same proof (which allows
$q_M-\lambda\log M=o(\log M)$) then gives a bound $e^{-\Omega_\eta(M\log M)}$
on the probability that more than $\eta M$ sheets lie outside active
components for each fixed $\eta>0$. Indeed, the
fraction of sheets in active components is a continuous function of the local
law (each active type is recognized in the ball of radius $d_i$) and equals $1$
on the set of maximizers.

The active types have at least two pressures. Let $\lambda_n\downarrow\lambda$ be
differentiability points and $\nu_n$ maximizers at $\lambda_n$; by Step~1,
$p(\nu_n)=U'(\lambda_n)\to U'_+(\lambda)$. A limit point $\nu$ is a maximizer at $\lambda$, by
continuity of $p$ and $U$ and upper semicontinuity of $h^+$, with
$p(\nu)=U'_+(\lambda)$. It is a finite mixture of active types, whose pressures are
subgradients of $U$ at $\lambda$ (Step~1) and hence at most $U'_+(\lambda)$; so some active
type has $p_i=U'_+(\lambda)$, and likewise some has $p_i=U'_-(\lambda)<U'_+(\lambda)$.

\emph{Conditional law of the active part.} Condition on the set $S$ of sheets in
active components, on the wiring outside $S$ (a union of components with no
active component), and on $s=\abs S$. The conditional law of the tree-aligned
tuple on $S$ is proportional to $\prod_CZ_C^{q_M}$ over its components, restricted to
tuples all of whose components are active. A tuple with $l_i$ components of type
$i$, $\sum_id_il_i=s$, is realized by $s!/\prod_i(a_i^{l_i}l_i!)$ labelled tuples
(choose the blocks and then one of $d_i!/a_i$ labelled copies on each block).
By the definition of active types, $\lambda d_ip_i=d_i(U(\lambda)+r-1)+1$, so
\[
 Z_i^{q_M}=e^{q_Md_ip_i}=M^{d_i(U(\lambda)+r-1)}\cdot M\,e^{(y+o(1))d_ip_i},
\]
and the first factor contributes $M^{(U(\lambda)+r-1)s}$, the same for all $(l_i)$.
Hence, given $s$,
\[
 \Pb\bigl((l_i)_i\bigr)\ \propto\ \prod_i\frac{(Mc_{i,M})^{l_i}}{l_i!},\qquad
 \sum_id_il_i=s,\qquad c_{i,M}=\frac{e^{(y+o(1))d_ip_i}}{a_i}\to c_i=\frac{e^{yd_ip_i}}{a_i}.
\]

\emph{Concentration.} Let $k$ be the number of active types. Restrict
to feasible $s\ge M/2$, meaning that $\sum_i d_i l_i=s$ has a
nonnegative integer solution, as it must under the conditioning.
Write $l_i=Mz_i$ and $\sigma=s/M\in[1/2,1]$. By Stirling's formula,
uniformly in $(l_i)$,
$\log\prod_i(Mc_{i,M})^{l_i}/l_i!=M\psi_M(z)+O(\log M)$ with
$\psi_M(z)=\sum_iz_i(1+\log(c_{i,M}/z_i))$ ($0\log0=0$). The limit
$\psi(z)=\sum_iz_i(1+\log(c_i/z_i))$ is continuous and strictly concave on
$\{z\ge0\}$, and on the simplex $\{\sum_id_iz_i=\sigma\}$ it has the unique maximizer
$z_i^*(\sigma)=c_ie^{-\mu d_i}$, where $\mu=\mu(\sigma)$ solves $\sum_id_ic_ie^{-\mu d_i}=\sigma$
(the left side decreases strictly from $+\infty$ to $0$); $z^*$ is continuous in $\sigma$
and its coordinates are bounded below by a positive constant for
$\sigma\in[1/2,1]$.

To round $Mz^*(\sigma)$, put $m_i=\lfloor Mz_i^*(\sigma)\rfloor$.
The deficit $s-\sum_i d_i m_i$ is an integer in $[0,\sum_i d_i)$
divisible by $\gcd(d_1,\ldots,d_k)$ by feasibility. For each of
these finitely many deficits choose an integer vector $v$ whose
weighted sum $\sum_i d_i v_i$ equals the deficit. Then $l=m+v$ is
within bounded distance of $Mz^*(\sigma)$ and is nonnegative for
large $M$, uniformly in $s$. Since the derivatives of $\psi_M$ are
bounded near these interior maximizers of $\psi$, this term has log
weight $M\psi_M(z^*(\sigma))+O(\log M)$.

There are at most $(M+1)^k$
admissible $l$, and for fixed $\eta>0$ those with $\abs{z-z^*(\sigma)}\ge\eta$ have
$\psi\le\psi(z^*(\sigma))-c_\eta$ with $c_\eta>0$ uniform in $\sigma\in[1/2,1]$, by compactness and
strict concavity. Hence the conditional probability that
$\abs{l/M-z^*(s/M)}\ge\eta$ is at most $(M+1)^ke^{-c_\eta M/2}$ for large $M$, uniformly
over feasible $s\ge M/2$. Since $s/M\to1$ in probability and $z^*$ is
continuous, $d_il_i/M\to d_iz_i^*(1)$, which is \eqref{eq:kink-fractions} with
$\rho(y)=\mu(1)$; all coordinates are positive.

\emph{Counts.} The proof of \cref{thm:B}\,(ii) uses only the product structure
over components, the finiteness of the set of active types, the bound
$e^{o(M)}$ for the remainder, and the limits of $l_i/M$; here $l_i/M\to x_i(y)/d_i$.
\end{proof}

This calculation uses only the leading exponent $U$ and the exact
count of labelled tuples. No second-order expansion of the wiring
count is needed.

\begin{remark}\label[remark]{rem:B-scope}
\Cref{thm:B} holds for every fixed measurement model; in particular it holds for
the \emph{selection} couplings themselves, which is how it is used in
\cref{sec:two-cycles}. At a differentiability point with $b\le r-1$, every fixed finite
collection of types accounts for a vanishing fraction of sheets along
the subsequences of \cref{thm:A}. Factorization still holds, but there
is then no finite list of component counts that yields the preceding
proof. \Cref{sec:joint} controls separated solutions in a specified
range of couplings.
\end{remark}

\section{One sample: pressure, zeros, and separated positive solutions}\label{sec:joint}

Keep three sets of parameters distinct. The selection ferromagnet
$(J,h)$ supplies a single real pressure. We measure the Lee--Yang zeros
at arbitrary positive couplings $J'$ pulled back from the base, and
count separated solutions of a BP model $(\hJ,\hh)$ in the range
\eqref{eq:sep-range}. These measurements use the same wiring. We first
give deterministic bounds valid on each cover and then identify the
concentration assumption needed to combine them.

\subsection{A real pressure detects short cycles}

For the deterministic estimates we allow real vertex fields
$h=(h_v)_{v\in V}$ on $G$. Pull them and the fixed finite positive
couplings $J_e$ back to the cover $H$ and put
\[
 \Delta_H=\frac1M\log Z_H(J,h)-\log Z_B^{*}(G;J,h)\ \ge0 .
\]
The proof of \eqref{eq:bethe-sandwich} applies unchanged to these fields.

We recall the two-sheet argument of
\cite[Lemma~2.4]{watanabe2026partI} and
\cite[Lemma~3.7]{coversIII}, in the form for real vertex fields
of \cite[Proposition~4.7]{coversIV}.

\begin{lemma}\label[lemma]{lem:two-cover}
Suppose $G$ has a cycle. There is $0<\theta<1$, depending only on $G,J,h$, such
that for every cover $H$ and every family $\mathcal C$ of vertex-disjoint simple
cycles of $H$,
\[
 2M\Delta_H\ \ge\ \sum_{C\in\mathcal C}\theta^{\abs C}.
\]
\end{lemma}

\begin{proof}
Choose one edge on each $C\in\mathcal C$ and let $\widehat H$ be the double cover of $H$
that crosses the two sheets exactly on the chosen edges; it is a $2M$-sheet
cover of $G$, so $Z_{\widehat H}\ge Z_B^{*2M}$ by \eqref{eq:bethe-sandwich}. It remains
to compare $Z_{\widehat H}$ with $Z_H^2$. Write a configuration of $\widehat H$ as a pair of
configurations of $H$, and let $D$ be the set of vertices where they differ.
Given $D$, the two spins are opposite on $D$ and equal elsewhere.
The two interaction terms on any edge across its boundary cancel, as
do the fields on $D$. Thus $Z_{\widehat H}/Z_H^2$ is the average, over two
independent Gibbs samples of $H$, of a ratio of zero-field partition functions
of the induced graph $H[D]$ with couplings $2J_e$, where in the numerator the
crossed edges have coupling $-2J_e$. With $u_e=\tanh2J_e$, both are sums over even
subgraphs; the numerator carries the sign $(-1)^{\#\text{crossed edges}}$. Grouping
even subgraphs by symmetric difference with the cycles $C\subseteq H[D]$ (which are
edge-disjoint), each cycle contributes a factor $\abs{a-b}/(a+b)$ with
$a,b\le1$, $ab=u_C=\prod_{e\in C}u_e$, hence at most $(1-u_C)/(1+u_C)$. Each vertex of a
Gibbs sample takes each sign with conditional probability at least
$(1+e^{2K})^{-1}$, $K=\max_v(\abs{h_v}+\sum_{e\ni v}J_e)$, so two independent samples
disagree at a vertex with conditional probability at least $p=2(1+e^{2K})^{-2}$,
even given both samples off that vertex. Successive conditioning therefore
gives probability at least $p^{\abs C}$ of disagreement throughout $C$ given
both samples outside $C$. Condition on this exterior in the product of the
cycle bounds. All other factors are measurable there by vertex disjointness,
so the factor for $C$ can be replaced by its conditional upper bound. Iterating gives
\[
 \frac{Z_{\widehat H}}{Z_H^2}\le\prod_{C}\Bigl(1-p^{\abs C}\frac{2u_C}{1+u_C}\Bigr)
 \le\exp\Bigl(-\sum_C(p\min_eu_e)^{\abs C}\Bigr),
\]
and $\theta=p\min_eu_e$ works.
\end{proof}

\begin{corollary}\label[corollary]{cor:nontree-balls}
There are constants $C,A$ depending on $G,J,h$ such that for every cover $H$ and
every $k\ge1$, the fraction of vertices of $H$ whose ball of radius $k$ is not a
tree is at most $Ce^{Ak}\min(1,\Delta_H)$.
\end{corollary}

\begin{proof}
A non-tree ball of radius $k$ contains a simple cycle of length at most
$2k+1$. Take a maximal vertex-disjoint family of such cycles; every non-tree
ball meets one of them, so the fraction is at most $Ce^{Ck}\abs{\mathcal C}/M$, and
\cref{lem:two-cover} bounds $\abs{\mathcal C}\le2M\Delta_H\theta^{-(2k+1)}$.
\end{proof}

\subsection{Separated positive solutions from one real pressure}

Fix a connected spanning subgraph $F\subseteq G$ with cycle rank at least $2$
($F=G$ is allowed), its $2$-core $K$, the nonbacktracking matrix $B_K$ on arcs of
$K$ in the convention of \cref{sec:setup-uniqueness}, and $\rho_K=\rho(B_K)>1$. The BP model on
$H$ has arbitrary real couplings $\hJ_e$ and arbitrary real vertex fields; it
need not be pulled back. Let $H_F$ be the preimage of $F$.

\begin{proposition}\label[proposition]{prop:sep-pressure}
There are $1/\rho_K<t_0<1$ and $0<u_0<1$, depending only on $G$ and $F$, with the
following property. Suppose
\begin{equation}\label{eq:sep-range}
 \abs{\tanh\hJ_e}\le t_0\ \ (e\in E(H_F)),\qquad
 \abs{\tanh\hJ_e}\le u_0\ \ (e\in E(H)\setminus E(H_F)).
\end{equation}
Then there are $\alpha>0$ and, for every $\epsilon>0$, $C_\epsilon<\infty$, depending on
$G,F,J,h$, such that for every $M$, every cover $H$ and every such BP model,
\begin{equation}\label{eq:sep-pressure}
 \frac1M\log\Nsep(H)\le C_\epsilon\,\delta^{\alpha}\log(2/\delta),\qquad \delta=\min(1,\Delta_H).
\end{equation}
\end{proposition}

The critical value $1/\rho_K$ is the uniqueness threshold of the uniform
ferromagnet on $F$ at zero field; it is not claimed to be a threshold for other
signs or fields. The proof occupies the rest of this subsection.

\paragraph{The comparison operator.} Let $B_Kv=\rho_K v$ with $v>0$ ($B_K$ is
irreducible because $K$ is a $2$-core that is not a cycle) and $V=\diag(v)$.
The matrix $P=\rho_K^{-1}V^{-1}B_KV$ is stochastic; let $\mu$ be its stationary
distribution on arcs of $K$. On a cover, lift $P$ and $V$ and give each lift of
an arc $\alpha$ weight $\mu_\alpha/M$; this is stationary because every transition is a
bijection between fibres. Write $\avg{\cdot,\cdot}_\mu$ for the weighted inner
product, $P^{*}$ for the adjoint, $S=(P+P^*)/2$ and $T=(I+S)/2$. Jensen's
inequality gives $\norm P\le1$, so $0\le T\le I$.

\Needspace{5\baselineskip}
\begin{lemma}\label[lemma]{lem:return}
Let $\tau_k$ be the $k$-step return probability of the chain $T$ on the universal
cover of $K$, averaged uniformly over the $D_K=2\abs{E(K)}$ arc types. There is
$0<\kappa<1/2$ with $\tau_k\le(1-\kappa)^k$ for all $k\ge0$.
\end{lemma}

\begin{proof}
It suffices to find covers $H_M$ of $K$ which are locally tree-like (for every
fixed radius the fraction of non-tree balls tends to $0$) and on which
$\avg{y,Py}_\mu\le(1-2\kappa)\norm y_\mu^2$ for $\mu$-mean-zero $y$. Indeed, then
$(D_KM)^{-1}\tr T^k\le 1/(D_KM)+(1-\kappa)^k$, while the left side converges to
$\tau_k$, because $T^k(\alpha,\alpha)$ depends only on the ball of radius $k+2$ around the
tail of $\alpha$ and equals the tree value when that ball is a tree.

Uniform random covers of $K$ have both properties with probability tending to
one. Fix a spanning tree of $K$, two non-tree edges (they exist since $K$ has
cycle rank $\ge2$) and $\delta=1/100$. By \cref{lem:expansion} the permutations of the two
edges satisfy the expansion hypothesis of \cref{lem:poincare} with probability
$1-O(M^{-1/4})$, and then \cref{lem:poincare} gives the Poincar\'e inequality with
$2\kappa=c_K\delta^2$ (decrease $c_K$ if necessary so that $\kappa<1/2$). For a fixed radius $l$,
\cref{lem:short-cycles}(a) with $R=2l+1$ gives
$\Pb_0(k_R\ge M^{2/3})\le\sum_{k\ge M^{2/3}}(e^2m^2D^RM^{-1/3})^k\to0$, and on the complement
\cref{lem:short-cycles}(b) bounds the fraction of non-tree balls of radius $l$ by
$2D^{l+1}M^{-1/3}$. For each fixed $k$ take $l=k+2$ and let $M$ tend to infinity
through covers satisfying both bounds. This suffices for the trace
estimate at that $k$.
\end{proof}

\begin{proof}[Proof of \cref{prop:sep-pressure}]
\emph{Few high eigenvalues.} For an arbitrary cover $H$, the return
probability $T^k(\alpha,\alpha)$ equals the tree value whenever the ball of radius
$k+2$ around the tail of $\alpha$ is a tree. Each arc type has exactly $M$ lifts, so
by \cref{cor:nontree-balls}
\begin{equation}\label{eq:trace-bound}
 \frac1{D_KM}\tr T^k\le(1-\kappa)^k+Ce^{Ak}\delta .
\end{equation}
Let $D_s$ be the diagonal matrix of coupling signs on lifted arcs of $K$ (with
$+1$ for zero couplings), $S_s=(D_sP+P^*D_s)/2$ and $T_s=(I+S_s)/2$. Since $D_s$ is
an isometry, $0\le T_s\le I$; entrywise $\abs{T_s}\le T$, so
$\tr T_s^k\le\tr T^k$. If $d$ is the dimension of the spectral subspace of $S_s$ for
eigenvalues $>1-\kappa$, then $d(1-\kappa/2)^k\le\tr T_s^k$. With
$\beta=-\log(1-\kappa)$, $\gamma=-\log(1-\kappa/2)$ and
$k=\lfloor\log(1/\delta)/(A+\beta)\rfloor$,
\begin{equation}\label{eq:dim-bound}
 d/M\le C\delta^{\alpha},\qquad \alpha=\frac{\beta-\gamma}{A+\beta}>0 .
\end{equation}

\paragraph{From differences to the projection.} The update of
\eqref{eq:bp-halflog} applies $g_{\tanh\hJ}$, which is monotone with
$\abs{g'_{\tanh\hJ}}\le\abs{\tanh\hJ}$, to the sum of the field and the incoming messages.
For two positive solutions let $z_\alpha$ be the difference of messages and $w_\alpha$
the difference of the corresponding input sums; the fields cancel, and
\begin{equation}\label{eq:diff-ineq}
 \abs{z_\alpha}\le\abs{\tanh\hJ_{e(\alpha)}}\,\abs{w_\alpha},\qquad
 z_\alpha^2\le t_0\,s_\alpha z_\alpha w_\alpha\quad(\alpha\in A(H_K)),
\end{equation}
where $s_\alpha$ is the sign in $D_s$. Here $H_K$ denotes the
preimage of $K$. Split arcs into those of $H_K$, of
$H_F\setminus H_K$ (lifts of trees attached to $K$, where nonbacktracking dependence is
nilpotent with depth bounded in terms of $G$), and of $H\setminus H_F$; let $X,Y,W$ be the
Euclidean norms of $z$ on these sets. Iterating \eqref{eq:diff-ineq} gives
$Y\le C(X+W)$ and $W\le Cu_0(X+Y+W)$, hence $W\le Cu_0X$ and $Y\le CX$ for small $u_0$.
Arcs of the attached trees that feed into $K$ receive input only from those
trees and from edges outside $H_F$, so the input differences on $H_K$ equal
$B_{H_K}z_{H_K}$ plus an error of norm at most $Cu_0X$. Put $y=V^{-1}z_{H_K}$; then
$\norm y_\mu$ is comparable to $X/\sqrt M$, and $(B_{H_K}z)_\alpha=\rho_K v_\alpha(Py)_\alpha$.
Summing the second inequality in \eqref{eq:diff-ineq} with weights
$\mu_{\pi(\alpha)}/(Mv_{\pi(\alpha)}^2)$, with $\pi(\alpha)$ the
projected arc, and letting $\Pi$ be the orthogonal projection onto the spectral
subspace above,
\[
 \norm y_\mu^2\le t_0\rho_K\avg{y,S_sy}_\mu+Cu_0\norm y_\mu^2
 \le\bigl[t_0\rho_K(1-\kappa)+Cu_0\bigr]\norm y_\mu^2+t_0\rho_K\kappa\norm{\Pi y}_\mu^2 .
\]
Choose $t_0>1/\rho_K$ close enough and then $u_0$ small enough that the bracket is
$<1$. Then $M^{-1}\norm z_2^2\le C\norm{\Pi y}_\mu^2$.

\paragraph{Counting.} All messages are bounded, so the projections $\Pi V^{-1}x_{H_K}$
of all solutions lie in a ball of fixed radius in a space of dimension $d$.
Cover it by at most $(1+C/\eta)^d$ balls of radius $\eta\le1$ and choose one
representative solution in each nonempty ball. Any other solution in the same
ball differs from the representative by at least $\epsilon/3$ in at most
$C'\eta^2M/\epsilon^2$ coordinates. Recording these positions and the bins of width
$\epsilon/3$ of the values there, two solutions with the same ball and the same
record are at distance $<\epsilon$. With $D_0M$ coordinates and $L_\epsilon$ bins,
\[
 \Nsep(H)\le(1+C/\eta)^d\sum_{j\le C'\eta^2M/\epsilon^2}\binom{D_0M}{j}L_\epsilon^j .
\]
Take $\eta=c_\epsilon\delta^{\alpha/2}$ choosing $c_\epsilon$ so
$p=C'\eta^2/(D_0\epsilon^2)\le1/2$; the sum is at most
$\exp(D_0M(h_2(p)+p\log L_\epsilon))$ with the binary entropy $h_2$. With
\eqref{eq:dim-bound} this gives \eqref{eq:sep-pressure}.
\end{proof}

\subsection{The joint law of pressure, zeros and separated counts}

For positive couplings $J'$ (on the edges of $G$, pulled back), let $\nu_H(J')$ be
the probability measure on the unit circle given by the Lee--Yang zeros of $H$ in
the common activity (counted with multiplicity, normalized by the number of
vertices), and $\nu_G(J')$ the same for $G$. We use $W_1$ for the Wasserstein distance with geodesic
arc-length cost on the circle. The following argument is included to
make explicit the uniformity in $J'$ in the joint estimate.
It uses the local moments and approximation argument of
\cite[Lemma~4.6 and Theorem~4.8]{coversIV}.

\paragraph{Zeros from one real pressure.} Write
$P_H(z)=\sum_{A\subseteq V(H)}z^{\abs A}\prod_{f\in\partial A}e^{-2J'_f}$ as in the proof of
\cref{lem:pressure-continuous}; its zeros $\zeta_1,\dots,\zeta_N$, $N=nM$, lie on the
unit circle \cite{leeYang1952lattice}, and
$\log P_H(z)=-\sum_{k\ge1}\frac{z^k}{k}\sum_j\zeta_j^{-k}$ near $0$. The same proof
gives $[z^k]\log P_H=\sum_{v\in V(H)}\phi_k(B_k(v))$, where $B_k(v)$ is the rooted
ball of radius $k$ with edges labelled by the base edges below them and
$\phi_k$ does not depend on $H$. Let $\hat\nu(k)=\int\bar\zeta^{\,k}d\nu(\zeta)$ denote
Fourier coefficients. Then
\begin{equation}\label{eq:zero-moments}
 \hat\nu_H(k)=\frac1N\sum_j\zeta_j^{-k}=-\frac kN\sum_{v\in V(H)}\phi_k(B_k(v))\qquad(k\ge1).
\end{equation}
For a tree ball the summand has a value prescribed by its base
vertex. Denote the resulting average on the universal cover by
$m_k(J')$. On uniform covers the fraction of non-tree balls of radius
$k$ tends to zero by \cref{lem:short-cycles}. Choosing a sequence with
this property for all fixed $k$, compactness and uniqueness of Fourier
coefficients give a probability measure $\nu_\infty(J')$ with those
moments. It is the same for every such sequence.

\begin{lemma}\label[lemma]{lem:zeros-pressure}
There is $C<\infty$, depending only on $G,J,h$, such that for every cover $H$
\[
 \sup_{J'>0}W_1\bigl(\nu_H(J'),\nu_\infty(J')\bigr)
 \le \frac{C}{\log(2+1/\Delta_H)} .
\]
We interpret the right side as zero at $\Delta_H=0$.
\end{lemma}

\begin{proof}
Give each vertex its own activity $z_x$. For completeness, the
multivariate circle theorem in the open unit polydisc follows here
by contraction \cite{leeYang1952lattice,asano1970leeYang}.
For an edge put $a=e^{-2J'_e}$ and start with the factor
$1+a(z+w)+zw$ in separate endpoint variables. It does not vanish
there, since $|1+az|>|a+z|$ for $|z|<1$.
At a vertex merge two variables by sending
$A+Bz+Cw+Dzw$ to $A+Dv$. Indeed, fixing the other variables in
the disc, the diagonal polynomial $A+(B+C)z+Dz^2$ has no zero
in the disc, so $|D|\le|A|$ and $A\ne0$.
Successive mergers retain exactly the consistent choices at each
vertex and give the stated polynomial (an isolated vertex contributes
$1+z_x$).

Set all activities other than $z_x$ equal to $z$, and write the result
as $A+z_x B$. For $|z|<1$ we have $A\ne0$ and $|B/A|\le1$. The local
logarithmic derivative $p_x=zB/(A+zB)$ satisfies
$\Re(1-2p_x)>0$ and $p_x(0)=0$. The real part has mean one
on $|z|=s<1$. Its $k$-th Fourier coefficient for $k\ge1$ is
$-s^k[z^k]p_x$, so $|[z^k]p_x|\le1$ on letting $s\uparrow1$.
By the connected-support argument of \cref{lem:pressure-continuous}
with vertex variables, this coefficient depends only on $B_k(x)$.
Since $\sum_x p_x=zP'_H/P_H$, this supplies a local representation
of \eqref{eq:zero-moments} with summands bounded by one after
including the factor $-k$. Thus for $1\le k\le K$,
\[
 |\hat\nu_H(k)-\hat\nu_\infty(k)|\le 2b_K(H)
 \le C e^{AK}\min(1,\Delta_H),
\]
where $b_K(H)$ is the fraction of non-tree balls of radius $K$.
The last inequality is \cref{cor:nontree-balls}.

For any $1$-Lipschitz function subtract its value at $1$ and convolve
with the probability kernel proportional to
$(\sin(m\theta/2)/\sin(\theta/2))^4$,
$m=\lfloor K/2\rfloor+1$. Its degree is at most $K$ and its first
absolute angular moment is $O(1/K)$. Indeed the unnormalized kernel
is $O(\min(m^4,|\theta|^{-4}))$ on $[-\pi,\pi]$ and is bounded
below by $c m^4$ for $|\theta|\le1/m$. The resulting polynomial
approximates the function within $C/K$ and its coefficients are
bounded by $\pi$. Wasserstein duality therefore gives
$W_1\le C/K+CK b_K(H)$. For small $\Delta_H>0$ take
$K=\lfloor c\log(1/\Delta_H)\rfloor$ with $cA<1$.
For $\Delta_H=0$ let $K\to\infty$, and otherwise use $W_1\le\pi$.
\end{proof}

\paragraph{The selection input.}
We return to the common real field $h$ of \cref{sec:setup-covers}.
The following assumption concerns only the law used to select the wiring.

\begin{assumption}\label[assumption]{ass:inputs}
\leavevmode
\begin{enumerate}[label=\textup{(I\arabic*)},leftmargin=2.5em]
\item \emph{(Pressure and one-sheet components.)} Let
 $X=(p_H-p_B)/(p_G-p_B)$ and let $D_M$ be the fraction of sheets in one-sheet
 components (components mapped bijectively onto $G$). For every $\eta>0$ there is
 $c_\eta>0$ with $\sup_{q\in\R}\Pb_q(X-D_M>\eta)\le e^{-c_\eta M\log M}$ for all large $M$,
 where $\Pb_q\propto\Pb_0Z_H(J,h)^q$ on full covers.
\end{enumerate}
\end{assumption}

Here $p_G>p_B$, by \cref{lem:two-cover} applied to $H=G$ and one cycle, and always $0\le D_M\le X\le1$, by the lower
bound in \eqref{eq:bethe-sandwich} applied to the components that are not one-sheet
and the upper bound applied to all of them. For $r\ge2$ the following residual bound (R) suffices for (I1).
With $U_H=\log Z_H-Mp_B$ and $\E^{(m)}_0$ the
uniform law of $m$-sheet covers, there are $\varepsilon',\delta'>0$ and $C$ with
\[
 \log\E^{(m)}_0\bigl[\ones_{\{\text{no one-sheet component}\}}e^{qU_H}\bigr]\le Cm^{1-\delta'},
 \qquad q=\Bigl(\frac{r}{p_G-p_B}+\varepsilon'\Bigr)\log m,
\]
for all large $m$.

\begin{proof}[Proof that \textup{(R)} implies \textup{(I1)}]
Write $a=p_G-p_B$, $q_*=(r/a)\log M$ and $B=\{X-D_M>\eta\}$, with
$0<\eta<1$. Work with weights $e^{qU_H}$. On $B$, after removing the
$\ell$ one-sheet components, the remaining $m=M-\ell$ sheets have excess
$U'=U_H-a\ell>\eta Ma$, hence $m>\eta M$. In tree coordinates the $r$
permutations fix a prescribed set of $\ell$ labels with probability
$(m!/M!)^r$, leaving independent uniform permutations on the rest.
Summing over the possible sets and including their weights at $q_*$ costs
\[
 \binom M\ell(m!/M!)^r e^{q_* a\ell}\le e^{O(M)}
\]
uniformly by Stirling's formula. The remaining permutations must have no
common fixed point. Since $(r/a+\varepsilon')\log m-q_*\ge
(\varepsilon'/2)\log M$ for large $M$, (R) bounds their contribution on
$B$ by $\exp(Cm^{1-\delta'}-\frac12\varepsilon'\eta Ma\log M)$.
Summation gives $\E_0[\ones_B e^{q_*U_H}]\le e^{-\Omega(M\log M)}$.
For $q\le q_*$ the numerator can only decrease. The denominator is at
least one for $q\ge0$. For $q<0$ use $U_H>\eta Ma$ on $B$ and
$\Pb_0(U_H\le\eta Ma/2)\ge1/2$ for large $M$. Indeed (I1) at $q=0$,
already proved for every tolerance, controls $X-D_M$, and
$\E_0 D_M=M^{-r}$. Thus $\Pb_q(B)\le2\Pb_0(B)$ in this case.
For $q\ge q_*$ the numerator increases by at most $e^{(q-q_*)Ma}$, while
the identity tuple alone contributes $(M!)^{-r}e^{qMa}\ge e^{(q-q_*)Ma}$
to the denominator.
\end{proof}

\begin{maintheorem}\label{thm:C}
Let $r\ge2$, let the BP model be pulled back from fixed base parameters in the
range \eqref{eq:sep-range}, and suppose that $G$ has exactly $k\ge2$ positive BP
solutions, pairwise at distance $\ge\epsilon$ in the maximum norm of half-log
messages. Put
\[
 \nu_x(J')=x\nu_G(J')+(1-x)\nu_\infty(J'),\qquad S=\frac1M\log\Nsep(H),
\]
\[
 E_H=\sup_{J'>0}W_1\bigl(\nu_H(J'),\nu_X(J')\bigr)+\abs{S-X\log k}.
\]
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item There is a constant $C$ depending only on $G,J,h$, the BP
 model and $\epsilon$ such that on every finite cover, with $u=X-D_M$,
 \[
   E_H\le\omega(u),\qquad
   \omega(u)=\frac{C}{\log(2+1/u)}\quad(u>0),\qquad\omega(0)=0.
 \]
\item If \textup{(I1)} holds for the selection model on full covers, then for
 every fixed $\eta>0$ there is $c'_\eta>0$ with
 \begin{equation}\label{eq:thmC}
  \sup_{q\in\R}\Pb_q\bigl(E_H>\eta\bigr)\le e^{-c'_\eta M\log M}
 \end{equation}
 for all large $M$.
\end{enumerate}
The statements about zeros need no assumption on the BP model.
\end{maintheorem}

For example, with $F=G$ and zero field, a common $\tanh\hJ$ slightly above
$1/\rho_K$ gives $k=3$ (\cref{lem:three-roots}); the selection couplings need not
have three solutions. The bound \eqref{eq:thmC} is uniform in $q$; it is a
probability bound for each tilted law, not an exponential equivalence of laws.

\begin{proof}
Write $D=D_M$ and let $H'$ be the union of the components that are not
one-sheet, with $M(1-D)$ sheets. If $D=1$ there is nothing to prove. Otherwise
\[
 \Delta_{H'}=\frac{(p_G-p_B)(X-D)}{1-D},\qquad
 \nu_H=D\nu_G+(1-D)\nu_{H'},\qquad
 S=D\log k+\frac1M\log\Nsep(H') .
\]
The first identity is the additivity of $\log Z$ over components, the second the
multiplicativity of partition functions. For the third: two solutions that
differ on a one-sheet component are $\epsilon$-apart because the base solutions are;
solutions agreeing on all one-sheet components must be separated on $H'$. Partitioning by the choices on the one-sheet components gives
the upper bound $k^{DM}\Nsep(H')$. Taking a product with a largest
separated set on $H'$ attains it.

Put $u=X-D\ge0$. If $1-D\le\sqrt u$, the contributions of $H'$ to $\nu_H$ and $S$ are at
most a constant times $\sqrt u$, because $W_1$ is bounded and
$\log\Nsep(H')\le C M(1-D)$: all half-log messages lie in the box
$\prod_\alpha[-\abs{\hJ_{e(\alpha)}},\abs{\hJ_{e(\alpha)}}]$, and an $\epsilon$-separated set in the
maximum norm has at most $(1+2\max_e\abs{\hJ_e}/\epsilon)^{2\abs EM(1-D)}$ elements. Otherwise
$\Delta_{H'}\le(p_G-p_B)\sqrt u$, and \cref{prop:sep-pressure} and \cref{lem:zeros-pressure} applied to $H'$
bound the two errors by
$O(u^{\alpha/2}\log(2/u))$ and $O(1/\log(2+1/u))$, respectively,
as $u\downarrow0$. If $D<1$, \cref{lem:two-cover} gives
$\Delta_{H'}>0$ since a finite cover of a graph with $r\ge2$ contains
a cycle. Thus $u=0$ was covered by the case $D=1$.
Replacing the mixing proportion $D$ by $X$ costs $O(u)$, since
$W_1(\nu_D,\nu_X)\le\pi\abs{X-D}$. This proves (i). For (ii), choose $\eta'>0$ with
$\omega(u)\le\eta$ for $u\le\eta'$; the event $E_H>\eta$ implies $X-D>\eta'$, and (I1)
concludes.
\end{proof}

\begin{corollary}\label[corollary]{cor:before-transition}
For any law of wirings $\Pb_0$ and the selection model $(J,h)$ put
\[
 f_M(\lambda)=\frac{\log\E_0e^{\lambda M\log M\,\Delta_H}}{M\log M},\qquad
 \Pb_\lambda\propto\Pb_0Z_H^{\lambda\log M}.
\] If $\lambda\ge0$ and $f_M(\lambda+\eta)\to0$ for some $\eta>0$, then for
every BP model in the range \eqref{eq:sep-range} and all fixed $\epsilon,c>0$,
$\Pb_\lambda(M^{-1}\log\Nsep\ge c)\le\exp(-\Omega(M\log M))$.
\end{corollary}

\begin{proof}
By \eqref{eq:sep-pressure} the event forces $\Delta_H\ge c_1>0$, whose probability
is at most $\exp(M\log M(f_M(\lambda+\eta)-\eta c_1))$ since $f_M(\lambda)\ge0$.
\end{proof}

Thus before the selected wiring leaves the Bethe line, separated solutions are
subexponential for every BP model in the range \eqref{eq:sep-range}. The
corollary gives no bound on the total count $\Npos$, which may include
solutions at vanishing mutual distances.

\begin{remark}[Conditioning and coexistence]\label[remark]{rem:conditioning}
Under \textup{(I1)}, any limit in law of $X$ under tilts $q_M$ transfers
by (I1) and \eqref{eq:thmC} to the joint limit of $(D_M,\nu_H(J'),S)$ via
$x\mapsto(x,\nu_x(J'),x\log k)$. For example, under the hypotheses of
\cite[Theorem~A(d)]{watanabe2026partI}, at the coexistence centre $X$ has
limiting masses $1/2$ at $x_c$ and $1$, where $0<x_c<1/r$ solves
$\log x_c=r(x_c-1)$. The limiting values of $S$ are thus $x_c\log k$ and
$\log k$ with those same masses.

For fixed $x\in[0,1]$, put $A=\{\abs{X-x}\le(\log M)^{-2}\}$, and
recall $a=p_G-p_B$ and $q_*=(r/a)\log M$.
The same conclusion with deterministic limit $x$ holds under $\Pb_0(\cdot\mid A)$
when (R) holds. Indeed, prescribing $\ell=\lfloor Mx\rfloor$ common fixed
points costs $(m!/M!)^r$ with $m=M-\ell$. If $x<1$, the remainder has
no common fixed point with probability $1-o(1)$, and on that event (R)
and Markov's inequality give $U'\le Ma/(2\log^2 M)$ with probability
$1-o(1)$. For $x=1$ take the identity tuple. Thus
$\E_0[\ones_A e^{q_*U_H}]\ge e^{-O(M)}$.
On $A$ the weights vary by a factor $e^{O(M/\log M)}$, so the numerator
bound at $q_*$ in the proof of (R) $\Rightarrow$ (I1) yields $X-D_M\to0$ conditionally.
Apply \cref{thm:C}(i).
\end{remark}

\subsection{The first Fourier coefficient that changes under a cover}\label{sec:first-return}

The next lemma identifies the shortest cycle detected by the zero
measure. We use it to tell apart three limiting measures in
\cref{thm:E}. Here $G$ is any finite connected simple base and $J'>0$
is arbitrary.
For a base vertex $x$ put $d_x=\prod_{f\ni x}e^{-2J'_f}$, for an
edge put $c_f=e^{4J'_f}-1$, and lift both to covers. For a simple
cycle $C$ write
\[
  w(C)=\prod_{z\in V(C)}d_z\prod_{f\in E(C)}c_f>0 .
\]
\begin{lemma}\label[lemma]{lem:first-return}
Let $k\ge1$ be an integer. Suppose that in an $M$-sheet cover $H$
every simple base cycle shorter
than $k$ closes from every sheet. Write $\ell_H(C)$ for the fraction
of starting sheets on which $C$ closes. Then the Fourier
coefficients of $\nu_H$ and $\nu_G$ agree for $0\le j<k$, and
\begin{equation}\label{eq:first-return}
 \widehat\nu_H(k)-\widehat\nu_G(k)
   =\frac{k}{n}\sum_{|C|=k}\bigl(1-\ell_H(C)\bigr)w(C),
\end{equation}
summing over unoriented simple base cycles once each.
\end{lemma}

\begin{proof}
Expand the activity polynomial $P_H$ using
edge factors $1+c_f$ when both endpoints are occupied. This gives
\[
 \frac{P_H(z)}{\prod_{x\in V(H)}(1+d_x z)}
   =\sum_{D\subseteq E(H)}\prod_{f\in D}c_f
                    \prod_{x\in V(D)}\frac{d_x z}{1+d_x z},
\]
where $V(D)$ consists of the endpoints of $D$. Regard the edge
variables $c_f$ as independent before substitution. In the logarithm
only monomials with connected edge support occur, since the sum
factors over disjoint vertex sets. Their order in $z$ is at least
the number of vertices of the support.

Every connected support on at most $k$ vertices projects injectively
to the base. Otherwise a simple path of length $<k$ between two
vertices over the same point would project to a closed walk moving
a sheet. Such a walk decomposes into shorter simple cycles and
backtracks, all acting trivially. Conversely, lift a spanning tree
of a base support from any one of the $M$ sheets. Each remaining edge
closes if its fundamental cycle is shorter than $k$. A fundamental
cycle of length $k$ uses all the vertices. If it has a chord in the
support it splits into two shorter cycles and hence closes too.
Thus only a bare $k$-cycle can have fewer than $M$ lifts. At order
$k$ its contribution to the logarithm is exactly $w(C)$ per lift:
any product of two or more nonempty edge sets with this connected
union counts some vertex at least twice. Each term on a lifted support has the same coefficient as on
its projection, since the coefficient uses only those edges and their
vertex weights. The one-vertex factors cancel per sheet, so \eqref{eq:zero-moments} gives
\eqref{eq:first-return}.
\end{proof}

\section{Two transitions seen by different counts}\label{sec:two-cycles}

\subsection{The family and the main statement}

Fix $g\ge3$ and $L\ge2$. Let $F$ consist of two vertex-disjoint cycles of length
$g$, with a vertex $a$ on the first and $b$ on the second, joined by a path of
length $L$; let $G=F+e$ with $e=ab$. Then $r=3$. All models in this section have
zero field. On $F$ put $\tanh J=t$, on $e$ put $\tanh u=w>0$, and write
\[
 p=t^g,\quad v=t^L,\quad A=\log(1+p),\quad A_j=\log(1+p^j).
\]
The nonbacktracking radius of the $2$-core of $F$ is $1/t_c$, where $t_c$ is the
root of $2t_c^{g+L}=1-t_c^g$: linearizing at the zero solution, an input $y$ from
the connector produces equal circulating messages $x=p(x+y)$, and the far end
returns $y=2vx$; a positive eigenvector exists, so the condition is exact. For
$0<\tau<1$ and $m,n\in[-1,1]$ let
\[
 E_\tau(m,n)=\max_{q:\,\E X=m,\ \E Y=n}\bigl\{\E_q\log(1+\tau XY)-I_q(X;Y)\bigr\},
\]
the maximum over laws $q$ of $(X,Y)\in\{\pm1\}^2$, with $I_q$ the mutual
information; let $I(m)$ be the relative entropy of the $\pm1$ law with mean $m$
with respect to the fair law, $V(m)=\frac12(E_v(m,m)+E_w(m,m))$, and
\[
 f=\max_{-1\le m\le1}\{-I(m)+E_p(m,m)+V(m)\}.
\]
Normalize $W_H=Z_H/(2^{\abs{V(H)}}\prod_{f\in E(H)}\cosh J_f)$; the ratio to $Z_H$ is a
per-sheet constant independent of the wiring. Let
$\Phi=\lim(\log M!)^{-1}\log\E_0W_H^{a_M}$ and $\Phi^{\rm con}$ the same for
$\Pb_0^{\rm con}$, with $a_M=\lambda\log(M!)/M$.

\begin{maintheorem}\label{thm:D}
For fixed $g\ge3$ choose $L$ large enough, then $t>t_c$ close enough to $t_c$,
then $w>0$ small enough. Take fixed $\lambda\ge0$.
Use the selection couplings for BP except in (iv).
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item For all $\lambda\ge0$,
 \[
  \Phi^{\rm con}(\lambda)=\max\{2\lambda f,\ 2\lambda A-2\},\qquad
  \Phi(\lambda)=\Phi^{\rm con}(\lambda)+(\lambda\log(1+vw)-1)_+ ,
 \]
 with breakpoints $\lambda_*=(A-f)^{-1}<\lambda_{\rm last}=1/\log(1+vw)$ (the latter for the
 full law only).
\item For fixed $\lambda<\lambda_*$ the selected covers are locally tree-like; for fixed
 $\lambda>\lambda_*$ all but $o_{\Pb}(M)$ sheets are common fixed points of the two
 internal permutations, for both laws.
\item For both laws, if $\epsilon>0$ is sufficiently small and $\lambda\ne\lambda_*$ is fixed, $S=M^{-1}\log\Nsep(H)\to0$ for $\lambda<\lambda_*$ and $\to\log3$ for $\lambda>\lambda_*$, in
 probability; for $\lambda>\lambda_*$ also $\Npos(H)\ge e^{M(\log3-\delta)}$ with high
 probability for every $\delta>0$.
\item For a separate measurement satisfying \textup{(W)} or \textup{(S)},
 $M^{-1}\log_2R(H)\to2$ in probability for $0\le\lambda<\lambda_{\rm last}$ (including $\lambda=\lambda_*$)
 and $\to3$ for $\lambda>\lambda_{\rm last}$ under the full law, and $M^{-1}\log_2R(H)=2+1/M$
 for all $\lambda$ under the connected law.
\item For $\lambda>\lambda_{\rm last}$, under the full law, $M^{-1}\log\Npos(H)\to\log3$.
\end{enumerate}
\end{maintheorem}

\begin{center}
\begin{tabular}{lcccc}
\toprule
interval & cost & $S$ & $M^{-1}\log_2R$ & $M^{-1}\log\Npos$\\
(full covers) & $b(\lambda)$ & (selection) & (measurement) & (selection)\\
\midrule
$0<\lambda<\lambda_*$ & $0$ & $0$ & $2$ & open\\
$\lambda_*<\lambda<\lambda_{\rm last}$ & $2$ & $\log3$ & $2$ & $\ge\log3$ (upper open)\\
$\lambda_{\rm last}<\lambda$ & $3$ & $\log3$ & $3$ & $\log3$\\
\bottomrule
\end{tabular}
\end{center}

The separated count of positive solutions at the selection couplings detects
the \emph{first} transition; the total real count for an unrelated weak or
strongly polarized measurement detects the \emph{second}. Under connectivity the
second transition disappears and the real exponent stays at $r-1=2$. In the
first interval nothing excludes exponentially many positive solutions at
vanishing mutual distance; in the middle interval it is open whether
$M^{-1}\log\Npos$ exceeds $\log3$.

\begin{proof}[Proof of \textup{(iv)} and \textup{(v)} from \textup{(i)}]
The scale $a_M$ differs from $\lambda\log M$ by $O(1)$, and $W_H$ differs from $Z_H$
by a per-sheet constant, which adds a linear term to the exponent; neither
changes the phase cost $b(\lambda)=\lambda U'-U$ (\cref{rem:two-scales}). The limit exists for all $\lambda$, so
from (i) the costs are $0$, $2$, $3$ on the three intervals, and the
connected-law cost is at most $2$. \Cref{thm:A} gives (iv) for the full law at
every $\lambda\in(0,\lambda_{\rm last})\setminus\{\lambda_*\}$ and every $\lambda>\lambda_{\rm last}$. At $\lambda=\lambda_*$ the one-sided
costs are $b_-=0$ and $b_+=2=r-1$, so the band \eqref{eq:band} is the segment
$\{z=0\}$ and $c(H)/M\to0$ (along the full sequence, since the limit in (i)
exists). At $\lambda=0$, $c(H)$ is at most the number of cycles of one uniform
permutation, whose mean is $\sum_{j\le M}1/j$, so again $c(H)/M\to0$. The connected
case is \eqref{eq:real-count} with $c(H)=1$. The case $\lambda=\lambda_{\rm last}$ is treated separately in
\cref{thm:E}. For
$\lambda>\lambda_{\rm last}$, $b(\lambda)=3>r-1$ and $d=1$: the active components are one-sheet copies
of $G$, whose positive solutions at the selection couplings are the three of
\cref{lem:three-roots}. \Cref{thm:B} gives (v).
\end{proof}

\subsection{Three positive solutions on the base}

\begin{lemma}\label[lemma]{lem:three-roots}
Let $F$ be a connected graph whose $2$-core $K$ has cycle rank at least $2$, and
$\rho_K$ the nonbacktracking radius of $K$. At zero field with common
$\tanh J=t$, $0<t-\rho_K^{-1}$ small, $F$ has exactly three positive BP solutions,
all nondegenerate: the zero solution, which is unstable, and two nonzero
solutions $\pm x^{+}$ of constant sign on $K$, which are attracting. If an edge
with $0<u$ small is added, the same holds.
\end{lemma}

\begin{proof}
At $t=\rho_K^{-1}$ the zero solution is the only one: the half-log update
$T(x)_\alpha=g_t((Bx)_\alpha)$ satisfies $\abs{g_t(y)}<t\abs y$ for $y\ne0$, so a nonzero
solution would give $\abs x\le tB\abs x$ with strict inequality at some arc, which
contradicts $\rho(tB)=1$ by Perron--Frobenius on the irreducible core (the tree
parts are determined by the core). Since solutions are bounded, for $t$ close to
$\rho_K^{-1}$ all solutions are close to $0$. Let $\ell,v>0$ be left and right Perron
vectors of $B_K$ with $\ell^\top v=1$. Write $x=sv+z$, $\ell^\top z=0$.
The restriction of $I-tB_K$ to $\ker\ell^\top$ is invertible near
$t=\rho_K^{-1}$ by simplicity of the Perron eigenvalue. Projecting $x-T(x)$
onto that space gives a unique analytic odd $z=z(s,t)=O(s^3)$, since
$(I-tB_K)v$ has zero projection. Using
$g_t(y)=ty-\tfrac13t(1-t^2)y^3+O(y^5)$ in the remaining equation gives
\[
 0=-(t\rho_K-1)s+\frac{\rho_K^2-1}{3}\Bigl(\sum_\alpha\ell_\alpha v_\alpha^3\Bigr)s^3
 +O(\abs{t\rho_K-1}\abs s^3+\abs s^5).
\]
Denote the cubic coefficient by $a_3>0$. After dividing by $s$, the
equation is analytic in $s^2$ with derivative $a_3$ at the critical
point. Thus for small $t\rho_K-1>0$ there are exactly three solutions, all
simple, with coordinates $0$ and $\pm s^+$ where
$s^+\sim\sqrt{(t\rho_K-1)/a_3}$. The two nonzero solutions have constant sign on $K$.
At $\pm x^+$ the derivative $DT$ is nonnegative and $DT(x^+)x^+<x^+$ on $K$ by strict
concavity of $g_t$ on $[0,\infty)$ (and nilpotent off $K$), so its spectral radius is
$<1$; at $0$ it is $t\rho_K>1$. Adding an edge with small $u>0$: at $u=0$ its
messages are $0$ and the other equations are those of $F$, so the three simple
solutions persist and no others appear for small $u$ by the implicit function
theorem and compactness.
\end{proof}

This is the mechanism described by Mooij and Kappen
\cite[\S4.1]{mooijKappen2005properties}; the lemma records the exact count in our
parameter range.

\subsection{Proof of \texorpdfstring{\cref{thm:D}}{Theorem D} (i)--(iii)}

\paragraph{Decimation.} Summing over the degree-two vertices multiplies the
edge parameters $\tau$ along each lifted path, since averaging over a
fair intermediate spin $z$ gives
$\E_z(1+s xz)(1+t zy)=1+stxy$. Before identifying the labels over
$a$ and $b$, the four paths give permutations $\alpha,\beta$ (the cycles), $\gamma$ (the path)
and $\pi$ (the edge $e$), which are independent and uniform under $\Pb_0$ (they are
products of the permutations of disjoint sets of edges), and
\begin{equation}\label{eq:decimation}
 W_H=\E_{x,y}\prod_{i=1}^M(1+px_ix_{\alpha i})(1+py_iy_{\beta i})(1+vx_iy_{\gamma i})(1+wx_iy_{\pi i}),
\end{equation}
with independent fair $\pm1$ spins $x,y$ (a factor $1+p$ when $\alpha i=i$). This is an
identity for the original simple graph; no self-loop convention is used.
Relabelling the second family of sheets makes $\gamma=\mathrm{id}$, and replaces $\beta,\pi$ by
$\gamma^{-1}\beta\gamma,\gamma^{-1}\pi$. The three remaining permutations
are again independent uniform permutations under $\Pb_0$. In these
aligned coordinates $H$ is connected iff $\langle\alpha,\beta,\pi\rangle$
is transitive. Let $\Gamma=\Gamma(\alpha,\beta,\gamma,\pi)$ be the loopless
multigraph on the $2M$ spins with \emph{internal} edges $x_ix_{\alpha i}$ ($\alpha i\ne i$,
weight $p$), $y_iy_{\beta i}$ ($\beta i\ne i$, weight $p$) and \emph{external} edges $x_iy_{\gamma i}$
(weight $v$) and $x_iy_{\pi i}$ (weight $w$); a $2$-cycle of $\alpha$ gives two parallel
edges. Then $W_H=(1+p)^{n_1}W_\Gamma$, where $n_j$ is the total number of $j$-cycles of
$\alpha$ and $\beta$ and $W_\Gamma=\E\prod_{f\in E(\Gamma)}(1+\tau_fz_fz'_f)$. The internal edges form
vertex-disjoint cycles, one for each cycle of length $\ge2$ of $\alpha$ and of $\beta$;
we call these cycles and the fixed points the \emph{blocks}.

\paragraph{The two-spin term.} For $0<\tau<1$ write $Q(m,n)$ for the set of laws of
$(X,Y)\in\{\pm1\}^2$ with $\E X=m$, $\E Y=n$, so that
$E_\tau(m,n)=\max_{q\in Q(m,n)}\{\E_q\log(1+\tau XY)-I_q(X;Y)\}$; it is continuous on
$[-1,1]^2$ (the maximum of a continuous function over an interval of correlations
with continuous end points).

\Needspace{5\baselineskip}
\begin{lemma}\label[lemma]{lem:edge-term}
For $0<\tau<1$ and $m,n\in[-1,1]$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item $E_\tau(0,0)=0$ and $E_\tau(m,n)\le\log(1+\tau mn)$;
\item $2E_\tau(m,n)\le E_\tau(m,m)+E_\tau(n,n)$;
\item $-I(m)+E_\tau(m,m)\le0$.
\end{enumerate}
Consequently $V(m)\le\frac12(v+w)m^2$, $0\le f\le(v+w)/2$, and, if $v+w\le1$,
\begin{equation}\label{eq:cycle-free}
 \max_m\{-I(m)+V(m)\}=0 .
\end{equation}
\end{lemma}

\begin{proof}
Define
\[
 \psi(h_1,h_2)=\log\cosh h_1+\log\cosh h_2+\log(1+\tau\tanh h_1\tanh h_2),
\]
the logarithm of $\E_{\rm fair}[e^{h_1X+h_2Y}(1+\tau XY)]$. By the Gibbs variational
inequality, for every law $q$ on $\{\pm1\}^2$ and $h\in\R^2$,
$\E_q[h_1X+h_2Y+\log(1+\tau XY)]+H(q)-2\log2\le\psi(h)$, with equality for the Gibbs law
$q_h\propto e^{h_1x+h_2y}(1+\tau xy)$. Since $H(q)-2\log2=-I_q(X;Y)-I(m)-I(n)$ for
$q\in Q(m,n)$, we get for all $h$
\begin{equation}\label{eq:edge-dual}
 E_\tau(m,n)\le\psi(h)-h_1m-h_2n+I(m)+I(n).
\end{equation}
(a) For $\abs m,\abs n<1$ take $\tanh h_1=m$, $\tanh h_2=n$; since $I(m)=h_1m-\log\cosh h_1$,
\eqref{eq:edge-dual} becomes $E_\tau(m,n)\le\log(1+\tau mn)$, and the boundary follows by
continuity. The law $q(x,y)=(1+\tau xy)/4\in Q(0,0)$ gives the value $0$.
(b) We may assume $\abs m,\abs n<1$. Under $q_{(s,s)}$ both means equal
$u(1+\tau)/(1+\tau u^2)$ with $u=\tanh s$, a continuous increasing bijection of $\R$ onto
$(-1,1)$; choose $s,s'$ with means $m$ and $n$. The equality case gives
$E_\tau(m,m)\ge\psi(s,s)-2sm+2I(m)$ and $E_\tau(n,n)\ge\psi(s',s')-2s'n+2I(n)$, while
\eqref{eq:edge-dual} with $h=(s,s')$ bounds $2E_\tau(m,n)$. Hence, with $u'=\tanh s'$,
\[
 2E_\tau(m,n)-E_\tau(m,m)-E_\tau(n,n)\le2\log(1+\tau uu')-\log(1+\tau u^2)-\log(1+\tau u'^2)\le0,
\]
because $(1+\tau uu')^2\le(1+\tau u^2)(1+\tau u'^2)$ is equivalent to $2uu'\le u^2+u'^2$.
(c) For $q\in Q(m,m)$ and $K(x\mid y)=(1+\tau xy)/2$,
$\E_q\log(1+\tau XY)-I_q(X;Y)-I(m)=\E_q\log K(X\mid Y)+H_q(X\mid Y)=-\sum_yq(y)\,
D(q(\cdot\mid y)\,\|\,K(\cdot\mid y))\le0$.

By (a), $E_\tau(m,m)\le\tau m^2$, so $V(m)\le(v+w)m^2/2$; with Pinsker's inequality
$I(m)\ge m^2/2$ this gives $-I(m)+V(m)\le0$ when $v+w\le1$, with equality at $m=0$.
By (c), $f\le\max_mV(m)\le(v+w)/2$, and $m=0$ gives $f\ge0$.
\end{proof}

\paragraph{One block at a time.} For a law $\mu$ on the spins of a block of length $j$
with means $m_i$, let
$R_j(\mu)=\Ent(\mu)-j\log2+\sum_i\E_\mu\log(1+pX_iX_{i+1})+\sum_iV(m_i)$ (indices mod $j$;
for $j=1$ the middle sum is $\log(1+p)$). Then
\begin{equation}\label{eq:block-bound}
 R_1(\mu)\le A,\qquad R_j(\mu)\le jf+A_j\quad(j\ge2).
\end{equation}
The first is \eqref{eq:cycle-free}. For the second let $T_{xy}=(1+pxy)/2$,
$D(h)=\diag(e^{h},e^{-h})$ and $l(h)$ the Perron root of $D(h)T$.

\emph{Perron root.} We claim $\log l(h)=\max_m\{hm+\psi_p(m)\}$ with
$\psi_p(m)=-I(m)+E_p(m,m)$. Let $\varphi>0$ be a right Perron vector. For $q\in Q(m,m)$
with kernel $Q(y\mid x)$, Jensen's inequality gives
$\sum_yQ(y\mid x)\log\frac{e^{hx}T_{xy}\varphi(y)}{l(h)Q(y\mid x)\varphi(x)}\le0$; averaging over $x$
and using that $X$ and $Y$ have the same law (so the $\log\varphi$ terms cancel),
$hm+\E_q\log T_{XY}+H_q(Y\mid X)\le\log l(h)$, and the left side equals
$hm+\E_q\log(1+pXY)-I_q(X;Y)-I(m)$. Equality holds for the stochastic kernel
$e^{hx}T_{xy}\varphi(y)/(l(h)\varphi(x))$ started from its stationary law. Moreover
$\psi_p(m)=\max_{q\in Q(m,m)}\{\E_q\log(1+pXY)+H_q(X\mid Y)\}-\log2$ is concave and
continuous on $[-1,1]$ (conditional entropy is concave in $q$ and mixtures of feasible laws
are feasible for the corresponding mixture of means), so by the Fenchel--Moreau theorem
\begin{equation}\label{eq:perron-dual}
 \inf_h\{\log l(h)-hm\}=-I(m)+E_p(m,m)\qquad(m\in[-1,1]).
\end{equation}

\emph{The cycle.} For $h\in\R^j$ the Gibbs variational inequality gives
$R_j(\mu)-\sum_iV(m_i)+\sum_ih_im_i\le\log\tr\prod_i(D(h_i)T)=\log\tr\prod_i(T^{1/2}D(h_i)T^{1/2})$,
and H\"older's inequality for Schatten norms bounds the trace by
$\prod_i\bigl(\tr[(T^{1/2}D(h_i)T^{1/2})^j]\bigr)^{1/j}$. Each factor is positive definite with
determinant $p$ and trace $(1+p)\cosh h_i\ge1+p$, so its larger eigenvalue is $l(h_i)\ge1$
and the smaller is $p/l(h_i)\le p\,l(h_i)$; hence $\tr[(T^{1/2}D(h_i)T^{1/2})^j]\le l(h_i)^j(1+p^j)$, and
$R_j(\mu)\le\sum_i\{\log l(h_i)-h_im_i+V(m_i)\}+A_j$. Minimizing over each $h_i$ with
\eqref{eq:perron-dual} gives $R_j(\mu)\le\sum_i\{-I(m_i)+E_p(m_i,m_i)+V(m_i)\}+A_j\le jf+A_j$.

\paragraph{Lower bound by the Bethe value.}

\begin{lemma}\label[lemma]{lem:bethe-lower}
For every cover $H$ of the two-cycle graph $G$, $\log W_H\ge2Mf$.
\end{lemma}

\begin{proof}
By \eqref{eq:bethe-sandwich} it suffices to show that the global Bethe value of
$G$ in the normalization of $W$ is at least $2f$. In this normalization the Bethe
functional of pseudomarginals $\eta$ is
\[
 \mathcal B(\eta)=\sum_z(H(\eta_z)-\log2)
 +\sum_{zz'}\bigl(\E_{\eta_{zz'}}\log(1+\tau_{zz'}XY)-I_{\eta_{zz'}}(X;Y)\bigr).
\]
Fix $m$
and, for $\tau\in\{p,v,w\}$, a law $q_\tau\in Q(m,m)$ attaining $E_\tau(m,m)$. Give $a$ and $b$
the marginal of mean $m$ and $e$ the pair law $q_w$. Treat the path from $a$ to $b$
($k=L$ edges) and each cycle, cut open at its vertex on the path ($k=g$ edges, the
two ends being two copies of the same vertex), as a path $z_0,\dots,z_k$ with $\tanh J=t$,
and take the law $\mu(x_0,\dots,x_k)=q(x_0,x_k)\prod_{i}(1+tx_{i-1}x_i)/(2^{k-1}(1+t^kx_0x_k))$
with $q=q_{t^k}$; its one- and two-point marginals are pseudo-marginals consistent
with the marginal of mean $m$ at the ends. On a path the entropy satisfies
$H(\mu)\le\sum_iH(\mu_{z_i})-\sum_iI(\mu_{z_{i-1}z_i})$ (chain rule, conditioning reduces
entropy), and given $(x_0,x_k)$ the bridge is a Gibbs law, so its entropy plus energy
is $\log(2^{k-1}(1+t^kx_0x_k))$. Hence the terms of $\mathcal B$ belonging to the interior
vertices and the edges of this path are at least
$H(q)-2H(\mu_{z_0})+\E_q\log(1+t^kX_0X_k)=E_{t^k}(m,m)$. Adding the two end vertices,
$\mathcal B(\eta)\ge-2I(m)+2E_p(m,m)+E_v(m,m)+E_w(m,m)$, and maximizing over $m$ gives $2f$.
\end{proof}

\paragraph{Local comparison.} For a finite loopless multigraph $\Gamma$ with $N$
vertices and weights $\tau_f=\tanh J_f\in(0,1)$ put $W_\Gamma=\E\prod_f(1+\tau_fz_fz'_f)$, the zero-field
partition function divided by $2^N\prod_f\cosh J_f$.

\begin{lemma}\label[lemma]{lem:local-comparison}
Let $\Gamma_1,\Gamma_2$ be such multigraphs and $\psi:V(\Gamma_1)\to V(\Gamma_2)$ a bijection such that
for every $z$ the balls of radius $R\ge4$ around $z$ and $\psi(z)$, with edges labelled
by their weights, are isomorphic as rooted labelled multigraphs. Then
$\abs{\log W_{\Gamma_1}-\log W_{\Gamma_2}}\le4NR^{-1/2}$.
\end{lemma}

\begin{proof}
Both graphs have the same number of edges of each weight (count edge-ends at each
vertex). For a field $h>0$ write $Z_\Gamma(h)=e^{Nh+\sum_fJ_f}P_\Gamma(e^{-2h})$ as in the proof
of \cref{lem:pressure-continuous}; that proof applies verbatim to multigraphs and
gives $\log P_\Gamma(z)=\sum_jc_j(\Gamma)z^j$ with $\abs{c_j(\Gamma)}\le N/j$ (Lee--Yang) and
$c_j(\Gamma)=\sum_z\phi_j(B_j(z))$. Hence $c_j(\Gamma_1)=c_j(\Gamma_2)$ for $j\le R$, and
$\abs{\log Z_{\Gamma_1}(h)-\log Z_{\Gamma_2}(h)}\le2N\sum_{j>R}e^{-2hj}/j\le2Ne^{-2hR}/(R(1-e^{-2h}))$. Since
$\abs{\partial_h\log Z_\Gamma}\le N$, taking $h=R^{-1/2}\le1/2$ and $1-e^{-2h}\ge h$ gives
$\abs{\log Z_{\Gamma_1}(0)-\log Z_{\Gamma_2}(0)}\le2NR^{-1/2}+2NR^{-1/2}e^{-2\sqrt R}\le4NR^{-1/2}$.
\end{proof}

\paragraph{Upper bound.} Let $k_R$ be the least number of external edges of $\Gamma$
meeting every simple cycle of $\Gamma$ of length at most $R$ that contains an external
edge (two parallel edges form a cycle of length $2$).

\begin{lemma}\label[lemma]{lem:two-cycle-upper}
If $w\le v$ and $v+w\le1$, then for every $(\alpha,\beta,\gamma,\pi)$ and every $R\ge9$, with
$R'=\lfloor(R-1)/2\rfloor$,
\begin{equation}\label{eq:two-cycle-upper}
 \log W_H\le2Mf+(A-f)n_1+\sum_{j\ge2}A_jn_j+2\artanh(v)\,k_R+M\epsilon_R,\qquad \epsilon_R=8R'^{-1/2}.
\end{equation}
\end{lemma}

\begin{proof}
Let $S$ be a set of $k=k_R$ external edges as above and $\Gamma'=\Gamma-S$. For
$T\ge1$ and permutations $\sigma=(\sigma_f)_f\in S_T$, one for each external edge $f=x_iy_j$ of
$\Gamma$, let $\Gamma_T(\sigma)$ be the multigraph on $V(\Gamma)\times[T]$ with the internal edges
$\{(z,\ell),(z',\ell)\}$ and the external edges $\{(x_i,\ell),(y_j,\sigma_f(\ell))\}$, and $\Gamma'_T(\sigma)$
the same without the lifts of $S$. A factor $1+\tau zz'$ lies in $[1-\tau,1+\tau]$, and removing
or adding one edge multiplies $W$ by $\avg{1+\tau zz'}^{\mp1}$, so with $\tau_{\max}=v$
\[
 W_\Gamma\le(1+v)^kW_{\Gamma'},\qquad W_{\Gamma_T(\sigma)}\ge(1-v)^{kT}W_{\Gamma'_T(\sigma)} .
\]

\emph{Balls.} Let $z\in V(\Gamma')$, $B$ its ball of radius $R'$ in $\Gamma'$, and $Y$ a
breadth-first spanning tree of $B$. For an edge $f$ of $B$ not in $Y$, the two
$Y$-paths from $z$ to its ends and $f$ contain a simple cycle $C_f\ni f$ of length at most
$2R'+1\le R$. It contains no external edge (they meet $S$), so it is a whole
internal cycle. The projection $\Gamma'_T(\sigma)\to\Gamma'$ is a covering map; lift $Y$ from
$(z,\ell)$ to a tree $\widetilde Y$. Internal cycles lift to closed cycles in each copy, so the
lift of $C_f$ through the lifted ends is closed, and the lift of $f$ at one $\widetilde Y$-end
of $f$ ends at the other. Hence $\widetilde Y$ together with these lifts is a copy of $B$, and
by unique path lifting it is the ball of radius $R'$ around $(z,\ell)$. Thus
$\Gamma'_T(\sigma)$ and $T$ disjoint copies of $\Gamma'$ satisfy the hypothesis of
\cref{lem:local-comparison} with radius $R'\ge4$ and $N=2MT$, and
$\log W_{\Gamma'}\le T^{-1}\log W_{\Gamma'_T(\sigma)}+8MR'^{-1/2}$ for every $\sigma$.

\emph{Types.} Combining, for every $\sigma$,
$\log W_\Gamma\le2k\artanh v+M\epsilon_R+T^{-1}\log W_{\Gamma_T(\sigma)}$, hence also with
$T^{-1}\log\E_\sigma W_{\Gamma_T(\sigma)}$, $\sigma$ uniform. Fix the spins of $\Gamma_T$, let $m_z$ be the
empirical mean of the $T$ copies of the spin $z$, and let $f=x_iy_j$ be external with
weight $\tau$. If $a$ copies of $x_i$ and $b$ copies of $y_j$ are $+$, the number $c$ of $(+,+)$
pairs under $\sigma_f$ has probability
$\binom ac\binom{T-a}{b-c}/\binom Tb\le(T+1)^2e^{-TI(q_c)}$, where $q_c$ is the empirical law of the
pairs (use $\binom Tb\ge e^{TH(b/T)}/(T+1)$ and the multinomial bound $e^{TH(q_c)}$), and the
product of the factors of $f$ is $e^{T\E_{q_c}\log(1+\tau XY)}$. Hence
$\E_{\sigma_f}\prod_\ell(\cdots)\le(T+1)^3e^{TE_\tau(m_{x_i},m_{y_j})}$, and by \cref{lem:edge-term}(b) and the fact
that each spin has exactly one external edge of each weight,
\[
 \E_\sigma W_{\Gamma_T(\sigma)}\le(T+1)^{6M}\,\E\Bigl[\prod_{\ell,\text{blocks}}w_{\rm block}\cdot\exp\Bigl(T\sum_zV(m_z)\Bigr)\Bigr],
\]
where $w_{\rm block}$ is the internal weight of one copy of a block and the expectation is
over fair spins. This factorizes over blocks. For a block of length $j$, the $T$
copies are independent fair configurations; grouping them by their empirical law $\nu$
on $\{\pm1\}^j$ (at most $(T+1)^{2^j}$ types, each of probability at most
$e^{-TD(\nu\|{\rm fair})}=e^{T(\Ent(\nu)-j\log2)}$) gives at most $(T+1)^{2^j}e^{T\sup_\nu R_j(\nu)}$. Letting
$T\to\infty$, $\log W_\Gamma\le2k\artanh v+M\epsilon_R+\sum_{\rm blocks}\sup R^\Gamma$, where $R^\Gamma=R_j$ for a
block of length $j\ge2$ and $R^\Gamma=R_1-A$ for a fixed point (which has no internal
edge in $\Gamma$). By \eqref{eq:block-bound} and $\sum_{j\ge2}jn_j=2M-n_1$,
$\sum_{\rm blocks}\sup R^\Gamma\le(2M-n_1)f+\sum_{j\ge2}A_jn_j$. Adding $\log(1+p)^{n_1}=An_1$ gives
\eqref{eq:two-cycle-upper}.
\end{proof}

\paragraph{Counting the wirings.} Given $\alpha,\beta$, with $\gamma,\pi$ uniform and $D_\Gamma=4$ the
maximum degree of $\Gamma$, the argument of \cref{lem:short-cycles}(a) (with the two
external permutations as the hidden ones, before aligning $\gamma$) gives
\begin{equation}\label{eq:two-cycle-hidden}
 \Pb_0(k_R=k\mid\alpha,\beta)\le\binom{2M}{k}\frac{(2D_\Gamma^R)^k}{k!}\le\Bigl(\frac{4e^2D_\Gamma^RM}{k^2}\Bigr)^k\le e^{C_RM}M^{-k}.
\end{equation}
By the cycle-type estimate in the proof of \cref{lem:cycle-law},
a pair of types for $\alpha,\beta$ has log probability
$-(\sum_j n_j)\log M+O(M)$ uniformly, and there are at most $4^M$
pairs of types.

\begin{proof}[Proof of \textup{(i)}--\textup{(iii)}]
\emph{Choice of constants.} Put $c_0=(\log2)/4$ and $\Lambda=4/c_0$. At $t=t_c$, $v=(1-p)/(2p)$, and as
$L\to\infty$, $t_c\to1$, $p\to1$, $v\to0$, $A-A_2/2\to(\log2)/2=2c_0$ and $(A-A_2)/v\to1$. Choose $L$
so large that, for $t$ close to $t_c$, $A-A_2/2-2\artanh v>3c_0/2$, $2\Lambda\artanh v<1$, $v\le1/4$
and $\lambda_*<\Lambda$ (note $\lambda_*\le1/(A-v)$); then $t$ close to $t_c$ and $w\le v$ so small that
$(v+w)/2<A-A_2$ (so $f<A-A_2$ and $A_j\le A_2<A-f$), $10\artanh w<c_0/2$, and
$\Lambda\log(1+vw)<1$.

\emph{Upper bound for $\lambda\le\Lambda$.} By \cref{lem:two-cycle-upper}, \eqref{eq:two-cycle-hidden} and the
cycle-type estimate, for fixed $R$ the contribution to $\E_0W_H^{a_M}$ of the wirings
with given $(n_j)$ and $k_R=k$ is, in units of $\log M!$, at most $2\lambda f$ plus
\begin{equation}\label{eq:two-cycle-excess}
 \frac1M\Bigl[(\lambda(A-f)-1)n_1+\sum_{j\ge2}(\lambda A_j-1)n_j+(2\lambda\artanh v-1)k\Bigr]+\lambda\epsilon_R+o(1),
\end{equation}
uniformly in $(n_j),k$; the number of pairs of cycle types and of values of $k$ is
$e^{o(M\log M)}$. For $\lambda<\lambda_*$ all coefficients are at most $-c_\lambda<0$. For
$\lambda_*<\lambda\le\Lambda$ the coefficient of $k$ is negative, and with $D=2M-n_1=\sum_{j\ge2}jn_j$,
\[
 (\lambda(A-f)-1)n_1+\sum_{j\ge2}(\lambda A_j-1)n_j\le2M(\lambda(A-f)-1)-c_\lambda D,
\]
where $c_\lambda=\lambda(A-f)-1-\max(0,(\lambda A_2-1)/2)>0$, because $(\lambda A_j-1)/j\le\max(0,(\lambda A_2-1)/2)$.
At $\lambda=\lambda_*$ the coefficient of $n_1$ is zero and
all other coefficients are negative.
Letting $R\to\infty$, $\limsup_M(\log M!)^{-1}\log\E_0 W_H^{a_M}\le\max\{2\lambda f,2\lambda A-2\}$ for $\lambda\le\Lambda$, and the same for
$\Phi^{\rm con}$ since after aligning $\gamma$,
$\Pb_0(\text{connected})\ge\Pb_0(\langle\alpha,\pi\rangle\text{ transitive})\ge1-\sum_{1\le k\le M/2}\binom Mk^{-1}=1-o(1)$.

\emph{Lower bounds.} By \cref{lem:bethe-lower}, $\E_0[\ones_{\rm con}W_H^{a_M}]\ge\Pb_0(\text{con})e^{2a_MMf}$,
which gives the line $2\lambda f$ for both laws. In aligned coordinates, taking $\alpha=\beta=\mathrm{id}$ and $\pi$ an
$M$-cycle has probability $(M!)^{-2}/M$, the cover is connected, and
$W_H=(1+p)^{2M}(1+(vw)^M)$, which gives the line $2\lambda A-2$ for both laws.

\emph{Large $\lambda$.} Let $D=2M-n_1$ be the number of moved points of $\alpha$ and $\beta$, and
$H^0$ the cover with $\alpha,\beta$ replaced by the identity. Remove from both the at most
$D$ external edges of each weight at moved points. The rest of $\Gamma$ splits off the
moved spins, whose blocks have weight $\prod(1+p^j)\le(1+p^2)^{D/2}$ in $H$ and $(1+p)^D$ in
$H^0$; restoring the edges costs at most $2\artanh\tau$ each in the comparison. So
$\log W_{H^0}-\log W_H\ge(A-A_2/2-2\artanh v-2\artanh w)D$. Under the connected law, the
components of $H^0$ are the cycles of $\rho=\pi^{-1}\gamma$ (with $\gamma=\mathrm{id}$, of $\pi^{-1}$); if $D>0$ each
meets a moved point, since otherwise it would be a component of $H$, so there are at
most $D$ of them, and replacing $\pi$ by $\pi\tau$ for a transposition $\tau$ of points in
different cycles merges two of them while changing four external edges of weight
$w$. After at most $D-1$ merges we reach a connected cover $H^{00}$ with $\alpha=\beta=\mathrm{id}$,
whose weight $W_\circ=(1+p)^{2M}(1+(vw)^M)$ does not depend on $\gamma,\pi$, and
$\log W_{H^{00}}-\log W_H\ge c_0D$ by the choice of constants. There are at most $(D+1)M^D$
pairs $(\alpha,\beta)$ with $D$ moved points, and, in the original four permutation coordinates,
$M!\,(M-1)!$ choices of $(\gamma,\pi)$ yielding connectivity when
$\alpha=\beta=\mathrm{id}$. Hence the weight of connected covers with $D>0$ relative to those with
$D=0$ is at most
\[
 \frac{(M!)^2}{M!\,(M-1)!}\sum_{D\ge1}(D+1)M^De^{-a_Mc_0D}\le M\sum_{D\ge1}(D+1)\bigl(e^{4}M^{-3}\bigr)^D=o(1)
\]
for $\lambda\ge\Lambda$, since $a_M\ge\lambda(\log M-1)$. For the full law compare with $H^0$ directly
(no merging). Thus $D=0$ with probability $1-o(1)$, only $\pi$ remains, and its
$j$-cycles (cycles of $\rho$) carry weight $1+(vw)^j$; \cref{lem:cycle-law} gives the last term of $\Phi$, and
under connectivity $\rho$ is a single cycle and the term is absent. For $\lambda\le\Lambda$ that
term vanishes since $\Lambda\log(1+vw)<1$. This proves (i).

\emph{(ii).} Let $\Pb_\lambda$ be either tilted law. Its normalizer is at least the lower
bounds above. For $\lambda<\lambda_*$ and fixed $l,\eta$, let $E$ be the event that $\sum_{j\le2l+1}n_j\ge\eta M$ or
$k_{2l+1}\ge\eta M$; by \eqref{eq:two-cycle-excess} with $R\ge2l+1$ so large that $\lambda\epsilon_R<c_\lambda\eta/2$
(note $k_R\ge k_{2l+1}$), $\Pb_\lambda(E)\le e^{-(c_\lambda\eta/2)\log M!+O_R(M)}\to0$. A cycle of $H$ of length
$\le2l+1$ maps to an internal cycle of $\Gamma$ of length $\le2l+1$ (a fixed point counting as
length one) or to a cycle of $\Gamma$ of length $\le2l+1$ through an external edge, which meets
a hitting edge. Outside $E$ the fraction of non-tree balls of radius $l$ in $H$ is
therefore $O_l(\eta)$: the covers are locally tree-like. (The two scales $q=\lambda\log M$ and
$a_M$ change the laws by densities $e^{O(M)}$, which does not affect bounds of the form
$e^{-\Omega(M\log M)}$; \cref{rem:two-scales}.) For $\lambda_*<\lambda\le\Lambda$ the event
$D\ge\eta M$ has probability $e^{-(c_\lambda\eta-\lambda\epsilon_R)\log M!+O(M)}\to0$ relative to the line $2\lambda A-2$, and
for $\lambda>\Lambda$, $D=0$ with high probability. With $\gamma=\mathrm{id}$ at least $M-D$ sheets are fixed by
both $\alpha$ and $\beta$.

\emph{Separated counts, (iii).} For $\lambda<\lambda_*$, let $\lambda<\lambda'<\lambda_*$. Then the normalized moment
$f_M(\lambda')$ of \cref{cor:before-transition} tends to $0$: it is nonnegative, and by
the upper bound above (which holds for any $a_M$ with $a_M/\log M\to\lambda'$,
\cref{rem:two-scales}) and \cref{lem:bethe-lower} it is at most
$\lambda'(2f-\log W^*_B)+o(1)\le o(1)$, where $W^*_B\ge e^{2f}$ is the global Bethe value in the
normalization of $W$. The selection couplings lie in the range \eqref{eq:sep-range}
(with $F$ the graph above) once $t$ is close to $t_c$ and $u$ is small. So $S\to0$.

For $\lambda>\lambda_*$, let $m$ be the number of sheets fixed by both $\alpha$ and $\beta$ (with
$\gamma=\mathrm{id}$). Each such sheet carries a copy of $F$ that is joined to the rest
only through lifts of $e$. Fix all messages on lifts of $e$ as inputs in
$[-u,u]$. On a fixed copy, by \cref{lem:three-roots} and the implicit function
theorem, the three simple solutions of $F$ persist as the unique solutions in
three fixed disjoint neighbourhoods, depending Lipschitz-continuously on the
inputs, and there are no others. Prescribe a branch on each fixed copy. The
remaining equations define a continuous self-map of a product of intervals, so
Brouwer's theorem gives a solution; different prescriptions differ by at least
$\epsilon_0$ on some copy. Hence $\Nsep\ge3^m$. Conversely, two solutions with the same
prescription that differ by $d$ on the rest and $d_w$ on lifts of $e$ satisfy
$d_w\le u\Delta(d+(1+C)d_w)$, so all differences are $O(d)$, and covering the
remaining $O(M-m)$ coordinates by a mesh of size $c\epsilon$ gives
$\Nsep\le3^mC_\epsilon^{M-m}$. By (ii), $m=M-o_{\Pb}(M)$.
\end{proof}

\subsection{The zero law between the two transitions}\label{sec:chain}

A copy of $F$ contains both cycles and the long path. For $j\ge1$ let
$C_j$ be the cover obtained from $j$ copies of $F$ by joining $a$ in
copy $i$ to $b$ in copy $i+1$ by a lift of $e$, cyclically. Thus $C_1=G$.
For any fixed positive base couplings $J'$ put
\[
 \nu_{\rm ch}(J')=\lim_{j\to\infty}\nu_{C_j}(J'),\qquad
 B=\log(1+vw),\qquad \xi=\frac{2(A-f)}{2(A-f)+B}.
\]
The local limit of the rings $C_j$ is a doubly infinite chain of
copies of $F$ (\cref{fig:chain}). The zero law of this chain separates the two transitions.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  core/.style={draw=ink,thick},
  weak/.style={draw=bond,densely dashed,very thick}]
  \foreach \s in {0,3.55,6.85,10.15}{
    \begin{scope}[xshift=\s cm]
      \draw[core] (0,0) -- (2,0);
      \foreach \j in {0,2}{
        \draw[core] (\j,.46) circle (.46);
        \node[text=ink] at (\j,.46) {$g$};
        \fill[ink] (\j,0) circle (1.6pt);
      }
      \node[above,text=ink] at (1,.10) {$L$};
      \node[fill=white,inner sep=1pt,text=ink] at (1,.035) {$\cdots$};
    \end{scope}
  }
  \draw[weak] (0,0) to[bend right=42] node[below] {$e$} (2,0);
  \node[above] at (1,1) {$C_1=G$};
  \node[below left] at (0,0) {$b$};
  \node[below right] at (2,0) {$a$};
  \draw[gray!60] (2.77,-.78) -- (2.77,1.38);
  \foreach \s/\k in {4.55/{i-1},7.85/i,11.15/{i+1}}{
    \node[above] at (\s,1) {$F_{\k}$};
  }
  \draw[weak] (3,0)--(3.55,0) (5.55,0)--(6.85,0)
              (8.85,0)--(10.15,0) (12.15,0)--(12.7,0);
  \node[below] at (6.85,0) {$b_i$};
  \node[below] at (8.85,0) {$a_i$};
  \node[below] at (10.15,0) {$b_{i+1}$};
\end{tikzpicture}
\caption{Each solid block is a copy of $F$ with two $g$-cycles
and a path of length $L$. The dashed lift of $e$ closes the path
on one sheet (left) or connects consecutive blocks (right).
Closing a chain of $j$ blocks into a ring gives $C_j$.}
\label{fig:chain}
\end{figure}

\Needspace{24\baselineskip}
\begin{maintheorem}[Three zero laws]\label{thm:E}
In the setting of \cref{thm:D}, with $L+1>g$, the limit defining
$\nu_{\rm ch}$ exists. For every $J'>0$ the first positive Fourier
index distinguishing $\nu_\infty$ from $\nu_{\rm ch}$ is $g$, and
the first distinguishing $\nu_{\rm ch}$ from $\nu_G$ is $L+1$.
The three measures are affinely independent.

On full covers, the limits in
probability of the one-sheet fraction $D_M$, the normalized pressure $X$
of \cref{ass:inputs}, and the zero measure $\nu_H(J')$ are as follows.
Convergence of measures is in $W_1$, uniformly over $J'>0$.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Tilt $q_M=\lambda\log(M!)/M$ & $D_M$ & $X$ & Zero measure\\
\midrule
$0\le\lambda<\lambda_*$ & $0$ & $0$ & $\nu_\infty$\\
$\lambda_*<\lambda<\lambda_{\rm last}$ & $0$ & $\xi$ & $\nu_{\rm ch}$\\
$\lambda>\lambda_{\rm last}$ & $1$ & $1$ & $\nu_G$\\
\bottomrule
\end{tabular}
\end{center}
At $q_M=B^{-1}\log M+y+o(1)$, put $x=\min(1,e^{By})$. Then
\begin{equation}\label{eq:chain-window}
 \bigl(D_M,X,\nu_H(J'),M^{-1}\log_2 R(H)\bigr)
 \ \Pto\
 \bigl(x,\xi+(1-\xi)x,(1-x)\nu_{\rm ch}(J')+x\nu_G(J'),2+x\bigr),
\end{equation}
where $R$ uses the separate measurement of \cref{thm:D}(iv).
In particular the tilt in the table gives $x=e^{-1}$ at
$\lambda=\lambda_{\rm last}$. Under connectivity the first two
rows apply, the second for \emph{every} $\lambda>\lambda_*$,
including the entire last window with $x$ replaced by zero.
We make no assertion here at $\lambda_*$.
\end{maintheorem}

\begin{proof}
\emph{Local limits and pressures.}
For fixed radius, a ball in $C_j$ agrees with the chain ball above
the same base vertex for all sufficiently large $j$. By
\eqref{eq:zero-moments}, every Fourier coefficient stabilizes, which
proves existence by compactness and uniqueness of Fourier coefficients.
More generally, convergence of rooted ball frequencies implies
convergence of the zero measures and of the pressure per sheet by
\eqref{eq:zero-moments} and \cref{lem:pressure-continuous}. Both limits
are affine in the limiting local law. In fact the convergence in
$W_1$ is uniform in $J'>0$. For each fixed $K$ the first $K$ Fourier
errors are bounded by twice the total variation distance between
the laws of the labelled $K$-balls, using the bounded local
coefficients in the proof of \cref{lem:zeros-pressure}. The same
polynomial approximation as there costs $O(1/K)$, so let $K$ grow
after taking the local limit.

At any fixed $J'>0$ the pressure of the universal tree at zero field
in this sense equals $p_B(J',0)$. Indeed, under the uniform law, balls
of any fixed radius are trees except at a vanishing fraction of vertices
by \cref{lem:short-cycles}. Thus $p_H(J',0)$ converges in probability
to the tree value. Call this tree value $p_{\rm tree}$. By \eqref{eq:bethe-sandwich},
$p_{\rm tree}\ge p_B(J',0)$. Conversely, for every $\eta>0$,
\[
 \E_0 Z_H(J',0)\ge e^{M(p_{\rm tree}-\eta)}
 \Pb_0\bigl(p_H(J',0)\ge p_{\rm tree}-\eta\bigr).
\]
The probability tends to one. Taking logarithms, dividing by $M$
and using Vontobel's identity in \cref{sec:setup-covers} gives
$p_B(J',0)\ge p_{\rm tree}-\eta$. Let $\eta\downarrow0$.

\emph{The first differing moments.}
Let $C^{(1)},C^{(2)}$ be the two $g$-cycles in $F$ and $C^{(0)}$
the $(L+1)$-cycle formed by the path and $e$. Apply \cref{lem:first-return} at $g$ to a locally
tree-like sequence: the closing fractions of the two $g$-cycles tend to
zero. On $C_j$ for $j>1$ these two cycles always close, while
$C^{(0)}$ never does. Applying the lemma at $L+1$ and passing to
the limit gives
\[
 \widehat\nu_\infty(g)-\widehat\nu_{\rm ch}(g)
   =\frac gn\bigl(w(C^{(1)})+w(C^{(2)})\bigr),\qquad
 \widehat\nu_{\rm ch}(L+1)-\widehat\nu_G(L+1)
   =\frac{L+1}{n}w(C^{(0)}).
\]
Both differences are positive and $\widehat\nu_{\rm ch}(g)=\widehat\nu_G(g)$.
To see how to recover the weights, write a mixture as
$\nu=\alpha\nu_\infty+\beta\nu_{\rm ch}+(1-\alpha-\beta)\nu_G$
and put $\delta_\bullet(j)=\widehat\nu_\bullet(j)-\widehat\nu_G(j)$,
with $\delta(j)=\widehat\nu(j)-\widehat\nu_G(j)$. Then
\[
 \alpha=\frac{\delta(g)}{\delta_\infty(g)},\qquad
 \beta=\frac{\delta(L+1)-\alpha\delta_\infty(L+1)}{\delta_{\rm ch}(L+1)}.
\]
The two positive differences above are precisely the denominators.

\emph{From permutations to rings.}
Below $\lambda_*$ the result follows from \cref{thm:D}(ii) and local
convergence to the tree: every one-sheet component contains a
$g$-cycle, so $D_M\to0$. Above $\lambda_*$, after aligning $\gamma$, the
total number of points moved by $\alpha,\beta$ is $o_{\Pb}(M)$.
Replacing both permutations by the identity changes $o_{\Pb}(M)$
edges and hence $o_{\Pb}(M)$ balls of any fixed radius, as degrees
are bounded. It changes $c(H)$ by $o_{\Pb}(M)$ as well.
The resulting cover $H^0$ is a union of rings $C_j$, one for each
$j$-cycle of the remaining permutation. In the middle interval
$c(H)/M\to0$ by \cref{thm:A} with $b(\lambda)=2$, and
$c(H)=1$ on connected covers. Therefore the rings of length at most
$K$ contain at most $Kc(H^0)=o_{\Pb}(M)$ sheets for any fixed $K$.
The local limit is the chain. Above $\lambda_{\rm last}$ the full
law puts all but $o_{\Pb}(M)$ sheets in one-sheet components by
\cref{thm:A} with $b(\lambda)=3$.

For the selection couplings, in the normalization of $W$ the tree
pressure equals $2f$. The lower bound is \cref{lem:bethe-lower}.
For the upper bound apply Jensen's inequality at any
$0<\lambda<\lambda_*$ to obtain
$\lambda\E_0[M^{-1}\log W_H]\le(\log M!)^{-1}\log\E_0 W_H^{a_M}$.
The left side tends to $\lambda$ times the tree pressure by boundedness,
and the right side to $2\lambda f$ by \cref{thm:D}(i).
On a ring the even edge sets choose each internal cycle freely
and either take the entire outer cycle or none of it. Thus
$W_{C_j}=(1+p)^{2j}(1+(vw)^j)$, giving chain and base pressures
$2A$ and $2A+B$.
Their differences are unaffected by normalization. This gives the
stated $X$ limits, with $0<\xi<1$.

\emph{The last window.}
Since $1/B>\Lambda$, the large-tilt estimate in the proof of
\cref{thm:D} applies to $q_M=B^{-1}\log M+y+o(1)$: for large $M$ it
exceeds $\Lambda\log(M!)/M$. Thus $H=H^0$ with high probability.
Under the full law, conditional on this event, the remaining
permutation has exactly the law of \cref{lem:cycle-law} with $p=vw$
and $a_M=q_M$. Its fixed points occupy a fraction tending to $x$,
and all other rings of bounded length occupy a vanishing fraction.
Thus $c(H)/M\to x$ and the limiting local law mixes the chain and
the base in proportions $1-x,x$. Affinity and \cref{prop:real-count}
give \eqref{eq:chain-window}. Under connectivity there is a single
ring. Finally $\log(M!)/M=\log M-1+o(1)$ gives $y=-1/B$ for the
tilt at the last breakpoint.
\end{proof}

\paragraph{Why the concentration hypothesis matters.}
In the middle interval $X-D_M\to\xi>0$, so (I1) fails and hence (R)
fails as well. Even the conclusion of \cref{thm:C}(ii) would fail
without a hypothesis on selection. Take the selection couplings for
BP. They satisfy \eqref{eq:sep-range} and give $k=3$ on $G$.
For sufficiently small fixed $\epsilon$, \cref{thm:D}(iii) gives
\[
 \abs{M^{-1}\log\Nsep(H)-X\log 3}\ \Pto\ (1-\xi)\log 3>0.
\]
The zero term fails separately. At any fixed $J'>0$ the $g$-th
moment of the proposed mixture $\nu_\xi$ is too large. Testing
against $\cos(g\theta)/g$ yields
\[
 W_1(\nu_{\rm ch},\nu_\xi)\ge
 \frac{1-\xi}{n}\bigl(w(C^{(1)})+w(C^{(2)})\bigr)>0.
\]
Both measurements detect copies of $F$ even though almost none of
them is a one-sheet component of $G$.

\subsection{Couplings approaching the BP threshold}

If the couplings move with $M$ towards the uniqueness threshold, the total
positive count can be computed for every wiring.

\begin{theorem}\label{thm:critical}
Let $F$ be a finite connected graph with minimum degree at least $2$ and cycle rank
at least $2$, and let $G=F+e$ be simple. Put $t_c=1/\rho(B_F)$ and choose
\[
 \tanh J=t_c(1+\varepsilon_M)\ \text{on }E(F),\qquad J_e=u_M,\qquad
 \varepsilon_M>0,\ M^2\varepsilon_M\to0,\ 0<u_M=o(\varepsilon_M),
\]
at zero field. For all sufficiently large $M$ and every $M$-sheet wiring,
$\Npos(H)=3^{c(H_F)}$, where $H_F$ is $H$ with the lifts of $e$ removed, and
all positive solutions are nondegenerate. For the two-cycle family with cycle
lengths $g_1,g_2\ge3$ (unequal lengths allowed), $L$ large, and these couplings,
put $p_i=t_c^{g_i}$ and $A^{(i)}=\log(1+p_i)$. Then for both laws
\[
 \Phi(\lambda)=\Phi^{\rm con}(\lambda)=\sum_{i=1}^2(\lambda A^{(i)}-1)_+ ,
\]
and if $a_M\ge0$, $a_M/\log M\to\lambda$, and both limits
\[
 x_i=\lim_M\min\bigl(1,e^{a_MA^{(i)}}/M\bigr)
\]
exist, then
$M^{-1}\log\Npos(H)\to x_1x_2\log3$ in probability.
\end{theorem}

Thus the exponent of the total count becomes positive at the \emph{later} of the
two wiring transitions $1/A^{(i)}$; for equal lengths at the unique one. At
$a_M=(\lambda_b+\xi/\log M)\log(M!)/M$ with $\lambda_b=\max_i1/A^{(i)}$ and $m_b$ the number of
cycles attaining it, the limit is $\log3\min(1,e^{A_b\xi-1})^{m_b}$, $A_b=1/\lambda_b$; with
$a_M=(\lambda_b+\xi/\log M)\log M$ replace $A_b\xi-1$ by $A_b\xi$.

The first part of the proof rests on a bound for the inverse of $I-P$ on
covers, where $P$ is the stochastic matrix of \cref{app:expansion} for the graph $F$
(so $K=F$). Since $F$ has minimum degree $2$ and cycle rank $\ge2$, every connected
cover of $F$ has the same properties, its nonbacktracking matrix is irreducible,
and the lift $\widetilde P$ is an irreducible stochastic matrix with stationary law $\mu_\alpha/d$
on a $d$-sheet cover.

\begin{lemma}\label[lemma]{lem:green}
There is $C_F$ such that for every connected $d$-sheet cover of $F$ and every $w$ on its
arcs with $\sum_\alpha\mu_\alpha w_\alpha=0$, the unique $z$ with $\sum_\alpha\mu_\alpha z_\alpha=0$ and $(I-\widetilde P)z=w$
satisfies $\norm z_\infty\le C_Fd^2\norm w_\infty$.
\end{lemma}

\begin{proof}
Write $\tilde\mu_\alpha=\mu_\alpha/d$ and let $(X_k)$ be the chain $\widetilde P$. The kernel of $I-\widetilde P$
consists of the constants, which gives uniqueness. Fix an arc $\alpha_0$, let
$\tau=\inf\{k\ge0:X_k=\alpha_0\}$, $\tau^+=\inf\{k\ge1:X_k=\alpha_0\}$, and $h(\alpha)=\E_\alpha\sum_{k<\tau}w(X_k)$.
Then $h=w+\widetilde Ph$ off $\alpha_0$, $h(\alpha_0)=0$, and
$(\widetilde Ph)(\alpha_0)=\E_{\alpha_0}\sum_{k<\tau^+}w(X_k)-w(\alpha_0)=-w(\alpha_0)$, because the occupation measure
of an excursion from $\alpha_0$ is $\tilde\mu/\tilde\mu(\alpha_0)$ and $\tilde\mu(w)=0$. So $z=h-\tilde\mu(h)$, and
$\norm z_\infty\le2\norm w_\infty\max_\alpha\E_\alpha\tau$.

For arcs $\alpha\ne\beta$ the same occupation argument applied to a cycle from $\alpha$ to $\beta$ and
back gives $\E_\alpha\tau_\beta+\E_\beta\tau_\alpha=1/\mathrm{cap}(\alpha,\beta)$ with
$\mathrm{cap}(\alpha,\beta)=\tilde\mu(\alpha)\Pb_\alpha(\tau_\beta<\tau_\alpha^+)$: the expected number of visits to $\alpha$ during the
cycle is $1/\Pb_\alpha(\tau_\beta<\tau_\alpha^+)$. With $\phi(\gamma)=\Pb_\gamma(\tau_\alpha<\tau_\beta)$, which is $1$ at $\alpha$, $0$ at $\beta$
and $\widetilde P$-harmonic elsewhere, $\mathrm{cap}(\alpha,\beta)=\sum_\gamma\tilde\mu(\gamma)\phi(\gamma)((I-\widetilde P)\phi)(\gamma)$, which by
\eqref{eq:dirichlet} equals $\frac12\sum_{\gamma,\gamma'}\tilde\mu(\gamma)\widetilde P_{\gamma\gamma'}(\phi(\gamma)-\phi(\gamma'))^2$. Take a simple path
$\alpha=\gamma_0,\dots,\gamma_k=\beta$ in the undirected transition graph, $k\le\abs{A(F)}d$; each step carries
weight at least $c_0/(2d)$ in this sum, with $c_0=\min\{\mu_\gamma P_{\gamma\gamma'}:P_{\gamma\gamma'}>0\}$, and by
Cauchy--Schwarz $1\le k\sum_i(\phi(\gamma_{i-1})-\phi(\gamma_i))^2$. Hence $\mathrm{cap}(\alpha,\beta)\ge c_0/(2\abs{A(F)}d^2)$ and
$\E_\alpha\tau\le2\abs{A(F)}d^2/c_0$.
\end{proof}

The chain is not reversible; the proof uses only that the symmetric part of
$I-\widetilde P$ controls the capacity.

\begin{proof}[Proof of \cref{thm:critical}]
\emph{Counting at criticality.} Write $\varepsilon=\varepsilon_M$, $u=u_M$, $t=t_c(1+\varepsilon)$, $B_Fv=\rho_K v$
with $v>0$, $t_c=1/\rho_K$, and let $H$ be any $M$-sheet cover. Real solutions of the
half-log equations \eqref{eq:bp-halflog} are exactly the positive solutions. The
message on a lift $\beta$ of an arc of $e$ is $g_{\tanh u}$ of the sum of the messages on the
arcs of $H_F$ entering its tail, so these messages are explicit functions of the
messages $x$ on $H_F$, of absolute value at most $\tanh u\cdot\Delta\norm x_\infty$, with $\Delta$ the maximum
degree. Substituting them leaves a system for $x\in\R^{A(H_F)}$.

\emph{A priori bound.} Let $\kappa_0>0$ be such that $g_s(y)\le sy-\kappa_0y^3$ for $0\le y\le Y_0$ and
$t_c\le s\le(1+t_c)/2$, where $Y_0$ bounds all input sums and the comparison arguments below.
Such a bound follows from $\abs{x_\alpha}\le\artanh t$ and
$\min v_\alpha>0$. The quotient $(sy-g_s(y))/y^3$ extends continuously
to $y=0$ with positive value $s(1-s^2)/3$. Let $m=\max_\alpha\abs{x_\alpha}/v_\alpha$ over arcs of $H_F$,
attained at $\alpha$. The input sum at $\alpha$ has absolute value at most
$m\rho_K v_\alpha+\Delta\tanh u\cdot v_{\max}m$, and $g_t$ is odd and increasing with $g_t'\le t$, so
$mv_\alpha\le(1+\varepsilon)mv_\alpha+t\Delta uv_{\max}m-\kappa_0(m\rho_K v_\alpha)^3$. Hence $m^2\le C(\varepsilon+u)\le2C\varepsilon$ for
large $M$, and every solution has the form $x=\sqrt\varepsilon\,V\zeta$ with $\norm\zeta_\infty\le C_1$; we take
$C_1\ge d_*^{-1/2}+1$, with $d_*$ the constant defined below (it depends only on $F$).

\emph{Rescaled equations.} Let $\widetilde P$ be the lift of $P=\rho_K^{-1}V^{-1}B_FV$ to $H_F$, so
$(B_{H_F}V\zeta)_\alpha=\rho_K v_\alpha(\widetilde P\zeta)_\alpha$. With $g_t(y)=ty-\frac13t(1-t^2)y^3+O(y^5)$ and $t\rho_K=1+\varepsilon$,
dividing the equation at $\alpha$ by $\sqrt\varepsilon v_\alpha$ gives
\begin{equation}\label{eq:crit-rescaled}
 (I-\widetilde P)\zeta=\varepsilon N(\zeta)+\Xi(\zeta),\qquad
 N(\zeta)=\widetilde P\zeta-\mathcal D(\widetilde P\zeta)^{\circ3},\quad \mathcal D_{\alpha\alpha}=\tfrac{\rho_K^2-1}{3}v_\alpha^2 ,
\end{equation}
where $\Xi$ collects the terms of order $\varepsilon^2$ (the fifth-order remainder and the
$O(\varepsilon)$ change of the cubic coefficient) and of order $u$ (the inputs from $e$).
Each coordinate of $\Xi$ depends on boundedly many coordinates of $\zeta$, so on the box
$\norm\zeta_\infty\le3C_1$
\begin{equation}\label{eq:crit-remainder}
 \norm{\Xi(\zeta)}_\infty\le C_2(\varepsilon^2+u),\qquad \norm{D\Xi(\zeta)}_{\infty\to\infty}\le C_2(\varepsilon^2+u),
\end{equation}
with $C_2$ independent of $M$ and of the wiring; also $\norm{N}_\infty+\norm{DN}_{\infty\to\infty}\le C_3$ on that box.

\emph{Reduction.} Let $H_1,\dots,H_c$ be the components of $H_F$, with $d_j$ sheets, and let
$Q$ replace $\zeta$ on each $H_j$ by its average with respect to $\tilde\mu=\mu/d_j$. Then $Q\widetilde P=\widetilde PQ=Q$,
$\norm Q_{\infty\to\infty}=1$, and by \cref{lem:green} the restriction of $I-\widetilde P$ to $\ker Q$ has an inverse
$\mathcal G$ with $\norm{\mathcal G}_{\infty\to\infty}\le C_FM^2$. Write $\zeta=q+\eta$ with $q\in\operatorname{ran}Q$ (a vector $q\in\R^c$, constant
on components) and $\eta\in\ker Q$. Since $Q(I-\widetilde P)=0$, \eqref{eq:crit-rescaled} is equivalent to
\[
 \eta=\Psi_q(\eta):=\mathcal G(I-Q)\bigl[\varepsilon N(q+\eta)+\Xi(q+\eta)\bigr],\qquad
 Q\bigl[\varepsilon N(q+\eta)+\Xi(q+\eta)\bigr]=0 .
\]
For $\norm q_\infty\le C_1$ and $\norm\eta_\infty\le C_1$, $\Psi_q$ has Lipschitz constant at most
$2C_FM^2(C_3\varepsilon+C_2(\varepsilon^2+u))\le C_4M^2\varepsilon$ and $\norm{\Psi_q(0)}_\infty\le C_4M^2\varepsilon$. Since $M^2\varepsilon\to0$, for large
$M$ the map $\Psi_q$ is a $\frac12$-contraction of the ball $\norm\eta_\infty\le C_1$ into the ball of radius
$2C_4M^2\varepsilon$, so it has a unique fixed point $\eta(q)$ there, which is $C^1$ in $q$ with
$\norm{D\eta(q)}\le4C_4M^2\varepsilon$. Every solution has $\norm\eta_\infty\le2C_1$ and hence, by the same
estimate on the larger ball, $\eta=\eta(q)$. On $H_j$ the $\tilde\mu$-average of $\widetilde P\zeta$ is $q_j$ and
that of $\mathcal D(q_j\ones)^{\circ3}$ is $d_*q_j^3$ with $d_*=\sum_\alpha\mu_\alpha\mathcal D_{\alpha\alpha}>0$, independent of $d_j$. Dividing the
second equation by $\varepsilon$, the solutions correspond bijectively to the zeros of
\[
 F_j(q)=q_j-d_*q_j^3+\rho_j(q),\qquad j=1,\dots,c,
\]
in $\norm q_\infty\le C_1$, where $\norm\rho\le C(\varepsilon+u/\varepsilon+M^2\varepsilon)\to0$ and $\norm{D\rho}_{\infty\to\infty}\to0$ uniformly in the
wiring and in $c$ (the term $u/\varepsilon$ couples different components through $e$).

\emph{Counting.} The unperturbed map $F^0_j(q)=q_j-d_*q_j^3$ has the $3^c$ zeros with
$q_j\in\{0,\pm d_*^{-1/2}\}$, and $DF^0=\diag(1-3d_*q_j^2)$ has entries in $\{1,-2\}$ there. Fix
$s>0$ smaller than a quarter of the distance between these three numbers and so
small that $\norm{DF^0(q)-DF^0(q^0)}\le1/8$ for $\norm{q-q^0}_\infty\le s$, and let
$\kappa(s)=\min\{\abs{y-d_*y^3}:\abs y\le C_1,\ \dist(y,\{0,\pm d_*^{-1/2}\})\ge s\}>0$. For large $M$,
$\norm\rho_\infty<\kappa(s)$, so every zero of $F$ lies within $s$ of a zero $q^0$ of $F^0$ in each
coordinate. Near $q^0$ the map $q\mapsto q-DF^0(q^0)^{-1}F(q)$ has derivative of norm at most
$1/8+\norm{D\rho}\le1/4$ and moves $q^0$ by at most $\norm\rho<s/2$, so it is a contraction of the
$s$-ball into itself and $F$ has exactly one zero there, at which $DF$ is invertible.
Hence $F$ has exactly $3^c$ zeros, and $\Npos(H)=3^{c(H_F)}$.

\emph{Nondegeneracy.} Eliminating the messages on lifts of $e$ and rescaling preserves
invertibility of the Jacobian of the fixed-point equations $x-T(x)=0$.
Indeed, the diagonal block on the eliminated arcs is the identity,
and substitution gives its Schur complement. If $\xi=a+b$ ($a\in\operatorname{ran}Q$,
$b\in\ker Q$) is in the kernel of the linearization of \eqref{eq:crit-rescaled} at a solution,
the $\ker Q$ part gives $b=D\eta(q)a$ by the contraction estimate, and the
$\operatorname{ran}Q$ part gives $DF(q)a=0$, so $a=0$ and $b=0$. All positive solutions are
nondegenerate.

\emph{Wiring.} We use the notation of \eqref{eq:decimation} with cycle weights
$p_1,p_2$ and $w$ the weight of $e$; at $t=t_c$ the decimated weights satisfy
$4v^2p_1p_2=(1-p_1)(1-p_2)$ (the condition that $x_i=p_i(x_i+2vx_{3-i})$, $i=1,2$,
has a positive solution). Write $b_{ij}=(1+p_i^j)^{a_M}$ and, for permutations
$\alpha,\beta$ with $m_j(\cdot)$ cycles of length $j$,
\[
 W_0(\alpha,\beta)=\prod_j(1+p_1^j)^{m_j(\alpha)}(1+p_2^j)^{m_j(\beta)} .
\]
Let $\Pb^{\rm prod}$ be the law under which $\alpha$ and $\beta$ are independent with
$\Pb(\alpha)\propto\prod_jb_{1j}^{m_j(\alpha)}$, $\Pb(\beta)\propto\prod_jb_{2j}^{m_j(\beta)}$, and $\gamma,\pi$ are
independent and uniform. Let $\Lambda_0=4/c_0$ with $c_0=(\log2)/4$ as in the proof of
\cref{thm:D}; it does not depend on $L$. As $L\to\infty$ the critical relation forces
$t_c\to1$, so $p_i\to1$ and $v\to0$; for $L$ large,
$\min_i(A^{(i)}-\log(1+p_i^2)/2)-2\artanh v>c_0$ and $\Lambda_0A^{(i)}>1$. Since $a_M/\log M$ has a finite limit, the replacement in Step~1 is
valid throughout. If $a_M\ge\Lambda_0\log M$, the
large-$\lambda$ argument of the proof of \cref{thm:D}, applied after Step~1 below (so that
$w=0$ and the weight of a cover with $\alpha=\beta=\mathrm{id}$ is the constant
$(1+p_1)^M(1+p_2)^M$, the external edges forming a matching), shows that $\alpha=\beta=\mathrm{id}$
with probability $1-o(1)$ under both laws; here the comparison with the connected
covers with $\alpha=\beta=\mathrm{id}$ needs no merging, since $\pi$ does not enter the weight. So
$c(H_F)=M$ and $x_1=x_2=1$. We assume from now on $a_M\le2\Lambda_0\log M$.

\emph{Step 1: the couplings.} Since $\partial\log W_H/\partial J_f=\avg{\sigma\sigma'}-\tanh J_f\in[-2,2]$
for every edge, replacing $(t_M,u_M)$ by $(t_c,0)$ changes $a_M\log W_H$ by
$O(a_MM(\varepsilon_M+u_M))=o(1)$, uniformly in the wiring. We do this in the selection
weight only (BP is solved at the true couplings). At $w=0$ the permutation $\pi$
no longer enters the weight.

\emph{Step 2: two-sided comparison.} We show that, uniformly in $\alpha,\beta$,
\begin{equation}\label{eq:crit-compare}
 \frac1M\le\E_{\gamma,\pi}\Bigl[\Bigl(\frac{W_H}{W_0}\Bigr)^{a_M}\ones_{\rm con}\Bigr]
 \le\E_{\gamma}\Bigl[\Bigl(\frac{W_H}{W_0}\Bigr)^{2a_M}\Bigr]^{1/2}\le e^{o(M)} .
\end{equation}
Let $\Gamma$ be the decimated multigraph on $\{x_i\},\{y_i\}$ with internal edges
$x_ix_{\alpha i}$ (weight $p_1$), $y_iy_{\beta i}$ (weight $p_2$; loops at fixed points) and
external edges $x_iy_{\gamma i}$ (weight $v$). By the high-temperature expansion of
\eqref{eq:decimation}, $W_H=\sum_Fw(F)$ over even edge sets $F$ of $\Gamma$, with
$w(F)$ the product of the weights. The internal edges form vertex-disjoint
cycles, one for each cycle of $\alpha$ and of $\beta$, so the even sets without
external edges are the unions of whole internal cycles and their total weight
is $W_0$. Hence $W_H\ge W_0$. If $\gamma^{-1}\pi$ is an $M$-cycle, $H$ is connected (the
lifts of the path and of $e$ alone connect all sheets), which has probability
$1/M$ for uniform independent $\gamma,\pi$; this gives the lower bound. The middle inequality is
Cauchy--Schwarz.

For the upper bound let $R=\lfloor a\log M\rfloor$ with $a>0$ fixed below, and let
$k_R$ be the least number of external edges meeting every simple cycle of $\Gamma$ of
length at most $R$ that contains an external edge; let $S$ be such a set and
$\Gamma'=\Gamma-S$. All factors $1+\tau xy$ in \eqref{eq:decimation} are nonnegative and at
most $1+\tau$, so $\log W_H\le\log W_{\Gamma'}+k_R\log(1+v)$. Multiply every weight of $\Gamma'$
by $\varrho=e^{-1/R^2}$; since $(1+\tau)/(1+\varrho\tau)\le e^{(1-\varrho)\tau}$ and $(1-\tau)/(1-\varrho\tau)\le1$,
this decreases $\log W_{\Gamma'}$ by at most $3M/R^2$. Decompose each even set $F$ of
$\Gamma'$, by a fixed rule, into edge-disjoint simple cycles; the cycles containing
external edges have length $>R$, and the others are whole internal cycles.
Since $F$ is recovered from the two parts,
\[
 \log W_H\le\log W_0+k_R\log(1+v)+\frac{3M}{R^2}+\sum_{l>R}\varrho^l\,\Sigma_l,
\]
where $\Sigma_l$ is the total weight of simple cycles of $\Gamma'$ of length $l$ through
an external edge. Two facts bound $\Sigma_l$.

(a) \emph{Nonbacktracking walks.} On the decimated base (two loops and one
edge), the weighted nonbacktracking matrix has the positive eigenvector with
eigenvalue $1$ given by the solution $(x_1,x_2)$ above (value $x_i$ on both
orientations of loop $i$, value $2vx_i$ on the edge leaving the end of loop $i$).
Pulled back to $\Gamma$ it is an eigenvector of the lifted matrix, and deleting edges
decreases the matrix entrywise. Hence the total weight of nonbacktracking walks
in $\Gamma'$ with $k$ edges is at most $C_1M$ for every $k$, with $C_1$ the ratio of
the largest to the smallest entry of the eigenvector times the number of arcs
per sheet.

(b) \emph{Short simple paths.} Let $s=\lfloor R/3\rfloor$ and $z,z'$ vertices of $\Gamma'$. If
$P,P'$ are simple paths from $z$ to $z'$ with $s$ edges, every cycle of $P\cup P'$ has
length $\le2s<R$, hence contains no external edge; so every external edge of
$P\cup P'$ is a bridge of $P\cup P'$, and a simple path from $z$ to $z'$ crosses exactly
the bridges separating $z$ from $z'$, in the same order and direction. Thus all
such paths share the sequence of $h$ external edges, and between consecutive
ones (and at the two ends) they run inside one internal cycle between fixed
vertices, in one of two directions. Their total weight is at most
$2^{h+1}\max(p_1,p_2)^{s-h}v^h\le2\theta^s$ with $\theta=\max(p_1,p_2,2v)<1$.

Cutting each cycle counted in $\Sigma_l$ into its first $l-s$ and last $s$ edges
(from each starting vertex and direction) gives $\Sigma_l\le2C_1M\theta^s$. So, for all
$\alpha,\beta,\gamma$,
\begin{equation}\label{eq:crit-pathwise}
 \log\frac{W_H}{W_0}\le k_R\log(1+v)+\frac{3M}{R^2}+2C_1M(R^2+1)\theta^{\lfloor R/3\rfloor}.
\end{equation}
After multiplication by $2a_M\le4\Lambda_0\log M$ the last two terms are $o(M)$.

\emph{Step 3: hidden inputs.} Given $\alpha,\beta$, with $\gamma$ uniform and $D=3$ the maximum
degree of $\Gamma$,
\begin{equation}\label{eq:hidden-inputs}
 \Pb(k_R=k)\le\binom Mk\frac{D^{Rk}}{k!}\le\Bigl(\frac{e^2MD^R}{k^2}\Bigr)^k .
\end{equation}
Indeed, let $S$ be a minimal hitting set as above with $\abs S=k$. For $f\in S$, the
set $S\setminus\{f\}$ misses some short cycle through an external edge, which therefore
contains $f$; removing $f$ from it leaves a path of length $\le R-1$ in $\Gamma-S$ joining
the ends of $f$. Choose the set $I$ of the $k$ indices $i$ with $x_iy_{\gamma i}\in S$
($\binom Mk$ ways) and condition on $\gamma$ outside $I$, which determines $\Gamma-S$. Each
$y_{\gamma i}$, $i\in I$, must then lie among the at most $D^R$ vertices within
distance $R-1$ of $x_i$ in $\Gamma-S$, and $\gamma|_I$ is a uniform bijection onto the
remaining $k$ targets; the probability is at most $D^{Rk}/k!$.

Choose $a,b>0$ with $a\log D+2b\le1/3$, and then $L$ so large that
$4\Lambda_0\log(1+v)\le1/12$ (possible since $v=t_c^L\to0$; $\Lambda_0$ does not depend on $L$).
By \eqref{eq:crit-pathwise} and \eqref{eq:hidden-inputs}, the terms
$k\le M^{1-b}$ contribute at most $e^{4\Lambda_0vM^{1-b}\log M}=e^{o(M)}$ to
$\E_\gamma[(W_H/W_0)^{2a_M}]e^{-o(M)}$, and the terms $k>M^{1-b}$ at most
$\sum_k(e^2M^{-1+a\log D+2b+1/12})^k=o(1)$. This proves \eqref{eq:crit-compare}.

\emph{Step 4: transfer.} Let $E$ be an event with $\Pb^{\rm prod}(E)\le e^{-cM}$. By
Cauchy--Schwarz in $(\gamma,\pi)$ and then in $(\alpha,\beta)$ with weight $W_0^{a_M}$, using
\eqref{eq:crit-compare},
\[
 \E[\ones_EW_H^{a_M}]\le e^{o(M)}\E[W_0^{a_M}]\,\Pb^{\rm prod}(E)^{1/2},\qquad
 \E[\ones_{\rm con}W_H^{a_M}]\ge\E[W_0^{a_M}]/M ,
\]
so $E$ has probability at most $e^{-cM/2+o(M)}$ under the tilted law and under its
restriction to connected covers. The same two bounds give
$\log\E W_H^{a_M}=\log\E W_0^{a_M}+o(M)$, also with $\ones_{\rm con}$.

\emph{Step 5: cycle counts.} Apply \cref{lem:cycle-law} to $\alpha,\beta$
separately with $p=p_1,p_2$. With $\Pb^{\rm prod}$-probability at
least $1-e^{-\Omega_\eta(M)}$, the two fractions of fixed points
are within $\eta$ of $x_1,x_2$ and there are at most $\eta M$
nontrivial cycles of each permutation. Here $\eta>0$ is fixed.

\emph{Step 6: conclusion.} By Step~4 and the moment formula of
\cref{lem:cycle-law}, the limit of the normalized log moment is
$\sum_i(\lambda A^{(i)}-1)_+$ for both laws when $\lambda<2\Lambda_0$.
For $\lambda\ge2\Lambda_0$ the large-tilt comparison above reduces
the moment to the contribution from $\alpha=\beta=\mathrm{id}$.
Its cost is $2$ for both laws, giving the same formula.
Under $\Pb^{\rm prod}$, $\gamma$ is uniform and independent of $(\alpha,\beta)$, so
$\gamma^{-1}(\mathrm{Fix}\,\beta)$ is a uniform subset of size $\abs{\mathrm{Fix}\,\beta}$ independent of $\mathrm{Fix}\,\alpha$;
revealing it one element at a time, the conditional expectation of
$\abs{\mathrm{Fix}\,\alpha\cap\gamma^{-1}\mathrm{Fix}\,\beta}$ is a martingale with increments bounded in absolute value by $1$.
By convexity each increment has conditional exponential moment at
argument $s$ at most $\cosh s\le e^{s^2/2}$, so a deviation by $\eta M$
from the conditional mean $\abs{\mathrm{Fix}\,\alpha}\abs{\mathrm{Fix}\,\beta}/M$
has probability at most $2e^{-\eta^2 M/2}$. Together with Step~5 this gives
$M^{-1}\abs{\mathrm{Fix}\,\alpha\cap\gamma^{-1}\mathrm{Fix}\,\beta}\to x_1x_2$ with deviations of probability
$e^{-\Omega(M)}$ for each fixed positive tolerance. A component of $H_F$ containing $x_i$ is a one-sheet copy of $F$ exactly
when $i\in\mathrm{Fix}\,\alpha\cap\gamma^{-1}\mathrm{Fix}\,\beta$; every other component contains a cycle of
length $\ge2$ of $\alpha$ or of $\beta$, and distinct components contain distinct cycles. Taking the
intersection error at most $\eta$,
 $\abs{c(H_F)/M-x_1x_2}\le3\eta$ outside an event of $\Pb^{\rm prod}$-probability
$e^{-\Omega(M)}$, and by Step~4 the same holds under both tilted laws. The first
part of the proof gives $M^{-1}\log\Npos(H)=M^{-1}c(H_F)\log3\to x_1x_2\log3$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:fixed-coupling}}{Theorem \ref{thm:fixed-coupling}}}\label{sec:fixed-coupling-proof}

Throughout this subsection $G$, $e=ab$, $F=G-e$, its $2$-core $K$, $\rho_K$, $t$ and $u$ are
as in \cref{thm:fixed-coupling}. Every edge of $F$ outside $K$ is a bridge of $F$, so
we can choose a spanning tree $T_K$ of $K$ and extend it inside $F$ to a spanning tree
$T$ of $G$; the non-tree edges of $G$ are $e$ and the $r-1\ge2$ non-tree edges of $K$.
We fix two of the latter, $e_1,e_2$, and write $\pi_1,\pi_2$ for their permutations in
the tree-aligned description. Let $J_{\max}=\max(\artanh t,u)$ and $\Delta$ the maximum degree
of $G$. We use the normalization
\[
 P_H=\sum_{\sigma}\exp\Bigl(\sum_{\{z,z'\}\in E(H)}J_{\pi(zz')}(\sigma_z\sigma_{z'}-1)\Bigr)=Z_He^{-M\sum_{f\in E}J_f},
\]
which differs from $Z_H$ by a per-sheet constant and gives the same tilted laws.
Each edge factor lies in $[e^{-2J_{\max}},1]$, so removing an edge multiplies $P_H$ by a
factor in $[1,e^{2J_{\max}}]$ and adding one by a factor in $[e^{-2J_{\max}},1]$. By
\cref{lem:three-roots}, the zero-field BP equations on $G$ have exactly three
positive solutions $0,\pm x^+$, all simple, with $x^+\ge0$ (positive on $K$) attracting,
and the weighted nonbacktracking radius of $G$ is at least $t\rho_K>1$.

\subsubsection*{Tree balls and the pressure}

Write $T_h(x)_\alpha=g_{\tau_\alpha}(h+(Bx)_\alpha)$, with $\tau_\alpha=\tanh J_{e(\alpha)}$, for the half-log update
on the arcs of $G$ with field $h\ge0$, and $J=(J_{e(\alpha)})_\alpha$. On the ball of radius $l$ of
the universal cover of $G$ rooted over a vertex $x$, with field $h$ at every vertex,
let $m^{f}_l(x,h)$ and $m^{+}_l(x,h)$ be the root magnetizations with free boundary and
with the spins at distance $l$ fixed to $+1$. The messages towards the root are
iterates of $T_h$ at the base arcs, so
$m^f_l=\tanh(h+\sum_{\alpha\to x}T_h^l(0)_\alpha)$ and $m^+_l=\tanh(h+\sum_{\alpha\to x}T_h^{l-1}(J)_\alpha)$.

\Needspace{5\baselineskip}
\begin{lemma}\label[lemma]{lem:tree-balls}
There are $\alpha_0,\eta,C>0$ and $l_0$ such that $0\le m^+_l(x,h)-m^f_l(x,h)\le Ce^{-\eta l}$ for all $l\ge l_0$,
all $x$ and all $h\ge e^{-\alpha_0l}$.
\end{lemma}

\begin{proof}
$T_h$ is increasing in $x$ and $h$, and $T_h(0)\le J$, so $T_h^l(0)\le T_h^{l-1}(J)$. Let $v\ge0$ be a
Perron vector of $\diag(\tau)B$ restricted to the $2$-core of $G$, extended by $0$, with
eigenvalue $\rho>1$ and $\max v=1$, and fix $1<d<\rho$. Since $g_\tau(y)\ge\tau(y-y^3/3)$ for $y\ge0$,
there is $q_0>0$ with $T_0(qv)\ge dqv$ for $0<q\le q_0$. Also $T_h(0)\ge c_1\min(h,1)\ge c_1\min(h,1)v$.
Hence $T_h^k(0)\ge\min(q_0,d^{k-1}c_1\min(h,1))v$, and for $h\ge e^{-\alpha_0l}$ with $\alpha_0=(\log d)/6$ we get
$T_h^k(0)\ge q_0v$ for $k\ge l/3$ and $l\ge l_0$. The sequence $T_0^i(q_0v)$ increases to a
nonnegative fixed point that is nonzero on the core, which must be $x^+$. As
$\rho(DT_0(x^+))<1$, there is $j$ with $\rho(D_0)<\rho_1<1$ for $D_0=DT_0(y_0)$, $y_0=T_0^j(q_0v)$. For
$k\ge l/3+j$ both $T_h^k(0)$ and $T_h^{k-1}(J)$ are $\ge y_0$. Since $g'_\tau$ is decreasing on $[0,\infty)$,
$0\le T_h(x')-T_h(x)\le D_0(x'-x)$ whenever $x'\ge x\ge y_0$. So
$0\le T_h^{l-1}(J)-T_h^l(0)\le D_0^{l-\lceil l/3\rceil-j}(2J)$, which is at most $C\rho_1^{2l/3}$ in each
coordinate; summing over the at most $\Delta$ arcs entering $x$ gives the claim with
$\eta=\frac23\log(1/\rho_1)$.
\end{proof}

\begin{lemma}\label[lemma]{lem:pressure-local}
There are $p_*\in\R$ and $C',\gamma>0$ such that for every cover $H$ of $G$ and every $R\ge1$,
\[
 \abs{\log P_H-Mp_*}\le2J_{\max}k_R(H)+C'Me^{-\gamma R}.
\]
\end{lemma}

\begin{proof}
\emph{Field integration.} Let $P_H(h)$ be $P_H$ with the extra factor $e^{h(\sigma_z-1)}$ at every
vertex. Then $\partial_h\log P_H(h)=\sum_z(\avg{\sigma_z}_h-1)$ and $P_H(h)\to1$ as $h\to\infty$, so
$\log P_H=\int_0^\infty\sum_z(1-\avg{\sigma_z}_h)\,dh$. The conditional probability of $\sigma_z=-1$ given the
other spins is at most $e^{2\Delta J_{\max}-2h}$, so the integrand of each vertex is at most
$\min(2,C_0e^{-2h})$, $C_0=2e^{2\Delta J_{\max}}$; let $C_1=\int_0^\infty\min(2,C_0e^{-2h})dh$.

\emph{Tree balls.} If the ball of radius $l$ of $z$ is a tree, then
$m^f_l(x,h)\le\avg{\sigma_z}_h\le m^+_l(x,h)$, $x$ the vertex below $z$: the lower bound by the
Griffiths inequality (\cite[Theorems~3.5 and 3.6(a)]{grimmett2016correlation_v2}, applied with $q=2$), removing the edges outside the
ball; the upper bound by conditioning on the spins at distance $\ge l$ and the
monotonicity of the conditional magnetization in the boundary condition, a
consequence of the FKG inequality \cite[Proposition~1]{fortuin1971correlation}. With
$\Psi_l(x)=\int_0^\infty(1-m^f_l(x,h))dh$ and \cref{lem:tree-balls}, such a vertex contributes
$\Psi_l(x)$ up to $\int_0^\infty\min(2\cdot\ones_{h<e^{-\alpha_0l}}+Ce^{-\eta l},C_0e^{-2h})dh\le\epsilon_l:=2e^{-\alpha_0l}+C(1+l)e^{-\eta l}$,
for $l\ge l_0$ and a suitable $C$. The free (plus) magnetizations increase (decrease)
with $l$ by the same inequalities, so $\abs{\Psi_l(x)-\Psi_{l'}(x)}\le\epsilon_l$ for $l'\ge l$, the limit
$p_*=\lim_l\sum_x\Psi_l(x)$ exists, and, since each vertex of $G$ has $M$ lifts,
\begin{equation}\label{eq:pressure-balls}
 \abs{\log P_H-Mp_*}\le2nM\epsilon_l+2C_1N_l(H),
\end{equation}
where $N_l(H)$ is the number of vertices whose ball of radius $l$ is not a tree.

\emph{Rewiring.} Let $S$ be a set of $k=k_R(H)$ edges meeting all cycles of length $\le R$,
$l=\lfloor(R-1)/2\rfloor$, and $L\ge1$. Let $H_L$ consist of $L$ copies of $H$ in which, for each
$f\in S$, the $L$ copies of $f$ are rewired by an independent uniform $\sigma_f\in S_L$ between
the copies of its ends. $H_L$ is an $LM$-sheet cover of $G$, and
$\abs{\log P_{H_L}-L\log P_H}\le2J_{\max}kL$. A cycle of $H_L$ of length $\le R$ projects to a closed
nonbacktracking walk of length $\le R$ in $H$, which must use edges of $S$ (a closed
nonbacktracking walk of positive length in $H-S$ contains a cycle of no larger
length). Reading off the edges of $S$ it crosses gives a word in the $\sigma_f^{\pm1}$; two
consecutive letters are never $f$ and $f^{-1}$, since the walk between them would be
a closed nonbacktracking walk in $H-S$ of length $\le R$. For a fixed such walk with
$j\le R$ letters and a fixed starting copy, the lift closes with probability at most
$j^2/(L-j)$: revealing the images one at a time, as long as no previously visited
copy is hit each new image is uniform among at least $L-j$ unrevealed values (a
revealed value would require a cancelling pair of letters), and closing requires
such a hit. Hence the expected number of cycles of length $\le R$ in $H_L$ is bounded
in $L$, and so is $\E N_l(H_L)$ by \cref{lem:short-cycles}(b). Applying
\eqref{eq:pressure-balls} to $H_L$ for a rewiring with $N_l(H_L)\le\E N_l(H_L)$, dividing by $L$ and
letting $L\to\infty$ gives $\abs{\log P_H-Mp_*}\le2J_{\max}k+2nM\epsilon_l$. For $R\ge2l_0+1$ this is the
claim with $\gamma=\min(\alpha_0,\eta)/3$ and suitable $C'$; for smaller $R$ use
$0\le\log P_H\le nM\log2$ and $0\le p_*\le n\log2$.
\end{proof}

\subsubsection*{Small tilts preserve expansion}

\begin{lemma}\label[lemma]{lem:small-tilt}
Let $\Pb_\lambda\propto\Pb_0P_H^{a_M}$ with $a_M=\lambda\log(M!)/M$, and $\delta=1/100$. There is $\lambda_0>0$ such that for
each fixed $0\le\lambda\le\lambda_0$, with probability tending to one under $\Pb_\lambda$ and under $\Pb_\lambda$
conditioned on connectivity: \textup{(a)} $\sum_{i=1}^2\abs{\pi_iA\setminus A}\ge\delta\abs A$ for all $0<\abs A\le M/2$;
\textup{(b)} for each fixed $l$, the fraction of vertices of $H$ whose ball of radius $l$ is not a
tree tends to zero. In fact, (b) also holds for $l=\lfloor c_*\log M\rfloor$
with some $c_*>0$.
\end{lemma}

\begin{proof}
\emph{Moments.} Let $X_H=\log P_H-Mp_*$, $m=\abs E$, $R=\lfloor c_R\log M\rfloor$ with $c_R\log\Delta\le1/12$, and
$b=1/12$. By \cref{lem:short-cycles}(a), for $k\ge M^{1-b}$,
$\Pb_0(k_R=k)\le(e^2m^2M^{-3/4})^k$. Assume $4\lambda J_{\max}\le1/4$. Since $a_M\le\lambda\log M$,
\cref{lem:pressure-local} gives, with $\xi'=\min(b,\gamma c_R)$,
\[
 \log\E_0e^{2a_MX_H}\le CM^{1-\xi'}\log M+\log\Bigl(M^{4\lambda J_{\max}M^{1-b}}+\sum_{k>M^{1-b}}(e^2m^2M^{-1/2})^k\Bigr)\le C'M^{1-\xi'}\log M,
\]
and similarly $\log\E_0e^{a_MX_H}\ge-C'M^{1-\xi'}\log M+\log\Pb_0(k_R\le M^{1-b})\ge-2C'M^{1-\xi'}\log M$. Fix
$0<\xi<\xi'$. By Cauchy--Schwarz, for every event $E$ and large $M$,
\begin{equation}\label{eq:small-tilt-transfer}
 \Pb_\lambda(E)\le\Pb_0(E)^{1/2}\,\frac{(\E_0e^{2a_MX_H})^{1/2}}{\E_0e^{a_MX_H}}\le\Pb_0(E)^{1/2}e^{M^{1-\xi}} .
\end{equation}

\emph{Large sets.} By \cref{lem:expansion}, the probability under $\Pb_0$ that some $A$ with
$M^{1-\xi/2}\le\abs A\le M/2$ violates (a) is at most $\sum_{k\ge M^{1-\xi/2}}(k+1)^22^{-k/2}\le e^{-cM^{1-\xi/2}}$, and
\eqref{eq:small-tilt-transfer} makes it $o(1)$ under $\Pb_\lambda$.

\emph{Small sets.} Condition on all permutations other than $\pi_1$ and on the values of
$\pi_1$ at $j$ given points. For two admissible values $y,y'$ of $\pi_1$ at a further
point, composing with the transposition of $y,y'$ is a bijection between the
completions; it changes two edges of $H$, so $P_H$ changes by a factor in
$[e^{-4J_{\max}},e^{4J_{\max}}]$. Hence each value has conditional probability at most
$M^{4\lambda J_{\max}}/(M-j)$; the same holds for $\pi_2$. If $\abs A=k\le M^{1-\xi/2}$ violates (a), there
are $B_i\subseteq A$ with $\abs{B_i}=\lceil(1-\delta)k\rceil$ and $\pi_i(B_i)\subseteq A$ for $i=1,2$; revealing $\pi_1$ on $B_1$
and then $\pi_2$ on $B_2$ one point at a time, the probability is at most
$\binom Mk4^k(kM^{4\lambda J_{\max}}/(M-k))^{2(1-\delta)k}\le[16e(k/M)^{1-2\delta}M^{8\lambda J_{\max}}]^k$. If $8\lambda_0J_{\max}\le(1-2\delta)\xi/4$,
the bracket is at most $16eM^{-(1-2\delta)\xi/4}$, and the sum over $1\le k\le M^{1-\xi/2}$ is $o(1)$.

\emph{Local tree-likeness.} With $b'=\xi/2$, $\Pb_0(k_R>M^{1-b'})\le2(e^2m^2M^{-3/4})^{M^{1-b'}}$, which
\eqref{eq:small-tilt-transfer} turns into $o(1)$. On the complement, for $2l+1\le R$,
\cref{lem:short-cycles}(b) bounds the fraction in (b) by $2\Delta^{l+1}M^{-\xi/2}/n$.
Choose $0<c_*<\min(c_R/2,\xi/(2\log\Delta))$ so that this bound
vanishes also at $l=\lfloor c_*\log M\rfloor$.

\emph{Connectivity.} Property (a) implies that $\langle\pi_1,\pi_2\rangle$ is transitive (an invariant set
$A$ with $0<\abs A\le M/2$ violates it, and the complement of an invariant set is
invariant), hence that $H$ is connected. So $\Pb_\lambda(\text{connected})\to1$ and the
conditioned law satisfies $\Pb_\lambda(E\mid\text{con})\le\Pb_\lambda(E)/\Pb_\lambda(\text{con})$.
\end{proof}

\subsubsection*{Weakly coupled copies}

\begin{lemma}\label[lemma]{lem:weak-copies}
There is $u_1>0$ (depending on $F,e,t$) such that for $0<u\le u_1$, every $M$ and every
cover $H$ consisting of $M$ copies of $F$ joined by the lifts of $e$, $H$ has exactly
$3^M$ positive solutions, all nondegenerate, of which exactly $2^M$ are attracting.
\end{lemma}

\begin{proof}
Use half-log messages and the maximum norm. Let $T_u$ be the BP map of $H$ and
$\Phi_u(x)=x-T_u(x)$. At $u=0$ the messages on lifts of $e$ are $0$, and each copy of $F$
receives no input from them; so the zeros of $\Phi_0$ are the $3^M$ products $x^0$ of the
solutions $0,\pm x^+_F$ of $F$ (with $0$ on lifts of $e$), and $D\Phi_0(x^0)$ is block upper
triangular with blocks $I-DT_F$ at the chosen solutions of $F$ and the identity on
lifts of $e$, the off-diagonal block having row sums at most $1$. These blocks are
three fixed invertible matrices, so $\norm{D\Phi_0(x^0)^{-1}}_{\infty\to\infty}\le C_A$ for all $M$ and all $x^0$.
Every row of $DT_u$ involves at most $\Delta$ entries, $g'$ is Lipschitz on bounded sets,
and the rows on lifts of $e$ have entries at most $\tanh u$; hence
$\norm{DT_u(x)-DT_0(x^0)}_{\infty\to\infty}\le C(s+u)$ for $\norm{x-x^0}_\infty\le s$, and
$\norm{\Phi_u(x^0)}_\infty\le u$. Choose $s$ smaller than a third of the minimal distance between
the three solutions of $F$ and with $C_ACs\le1/4$, then $u_1\le s/(2C_A)$ with $C_AC u_1\le1/4$.
Then $x\mapsto x-D\Phi_0(x^0)^{-1}\Phi_u(x)$ is a $\frac12$-contraction of the closed $s$-ball around $x^0$ into
itself, so there is exactly one solution in it, and $D\Phi_u$ is invertible there.
Conversely, for any real solution the messages on lifts of $e$ are at most $u$ in
absolute value, so on each copy of $F$ the residual of the equations of $F$ (without
inputs from $e$) is at most $u$; with $\kappa(s)>0$ the minimum of that residual over the
box $\abs{x_\alpha}\le J_{e(\alpha)}$ outside the $s$-neighbourhoods of the three solutions of $F$, and
$u_1<\kappa(s)$, every solution lies in one of the $3^M$ balls. If $x^0$ uses only $\pm x^+_F$,
then $DT_0(x^0)\ge0$ has spectral radius $<1$, $w=D\Phi_0(x^0)^{-1}\ones=\sum_kDT_0(x^0)^k\ones$ satisfies
$\ones\le w\le C_A\ones$ and $DT_0(x^0)w=w-\ones$, so at the solution $x$ near $x^0$,
$DT_u(x)w\le w-\ones+C(s+u)C_A\ones\le w-\frac12\ones\le(1-\frac1{2C_A})w$, and $\rho(DT_u(x))<1$ because $w>0$. If some copy uses the
zero solution, the principal submatrix of $DT_u(x)\ge0$ on the core arcs of that copy
is at least $(t-Cs)B_K$ entrywise, with spectral radius $(t-Cs)\rho_K>1$ for small $s$.
\end{proof}

\subsubsection*{A linear deficit for covers of \texorpdfstring{$F$}{F}}

The following inequality is the analogue, for a general $F$, of the explicit
computation $A-A_2/2$ in the proof of \cref{thm:D}. A positive function $\phi$ on
$\{\pm1\}^N$ is called \emph{log-supermodular} here if for any two coordinates $i\ne j$
and any values of the others, $\phi_{++}\phi_{--}\ge\phi_{+-}\phi_{-+}$ (the subscripts are the values
of the coordinates $i,j$); the quotient of the left side by the right side is the \emph{cross-ratio} of the
pair. We use three elementary facts. (L1) Products of log-supermodular functions
are log-supermodular, and multiplying by a function of a single coordinate
changes no cross-ratio. (L2) Summing out one coordinate preserves
log-supermodularity. Indeed, let $y$ be the coordinate summed out, fix all
coordinates except $i,j,y$, and write $a_{\cdot\cdot}$, $b_{\cdot\cdot}$ for the values at $y=-$ and
$y=+$. Then $a_{++}a_{--}\ge a_{+-}a_{-+}$ and $b_{++}b_{--}\ge b_{+-}b_{-+}$; moreover the increment
$\phi(+,j,+)/\phi(-,j,-)=[\phi(+,j,+)/\phi(-,j,+)]\,[\phi(-,j,+)/\phi(-,j,-)]$ is nondecreasing in
$j$, i.e.\ $b_{++}a_{--}\ge b_{+-}a_{-+}$, and likewise $b_{++}a_{--}\ge a_{+-}b_{-+}$. Put
$U=a_{++}b_{--}$, $W=b_{++}a_{--}$, $S=a_{+-}b_{-+}$, $T=b_{+-}a_{-+}$. Then $W\ge\max(S,T)$ and
$UW\ge ST$, so $U+W\ge ST/W+W\ge S+T$ (because $(W-S)(W-T)\ge0$), and adding the two
inequalities for $a$ and $b$ gives
$(a_{++}+b_{++})(a_{--}+b_{--})\ge(a_{+-}+b_{+-})(a_{-+}+b_{-+})$. (L3) For every graph, the
ferromagnetic weight $\prod_{zz'}e^{J_{zz'}(\sigma_z\sigma_{z'}-1)}$, with any spins held fixed, is
log-supermodular in the remaining spins, and it also satisfies the lattice
condition $\phi(\sigma)\phi(\sigma')\le\phi(\sigma\wedge\sigma')\phi(\sigma\vee\sigma')$, since each factor does.

\begin{lemma}\label[lemma]{lem:linear-deficit}
Let $F$ be a finite connected simple graph with cycle rank $\varrho\ge1$, with couplings
$J_f>0$ and zero field, and fix a spanning tree of $F$. There is $c>0$, depending only
on $F$ and $J$, such that for every $d\ge1$ and every $d$-sheet cover $H'$ of $F$ in
tree-aligned form,
\begin{equation}\label{eq:linear-deficit}
 \log P_{F}^{\,d}-\log P_{H'}\ge c\,D(H'),
\end{equation}
where $D(H')$ is the sum over the $\varrho$ non-tree permutations of their numbers of
moved points.
\end{lemma}

\begin{proof}
Write $w_K(\sigma)=\prod_{zz'\in E(K)}e^{J_{zz'}(\sigma_z\sigma_{z'}-1)}$
for the weight on $K=F$ or $H'$, using the coupling of the projected edge on $H'$. Thus
$P_K=\sum_\sigma w_K(\sigma)$, and let $n=\abs{V(F)}$, $\Delta$ the maximum degree and
$J_{\max}=\max_fJ_f$.

\emph{Choice of a cycle.} Let $\sigma_1,\dots,\sigma_\varrho$ be the non-tree permutations and choose $k$
such that $\sigma_k$ moves $d_k\ge D(H')/\varrho$ points. Let $e_k=vv'$ and let $C$ be the fundamental
cycle of $e_k$. Since the tree permutations are the identity, the lift of $C$ that
starts at $(v,s)$ along the lift of $e_k$ ends at $(v,\sigma_ks)$ (after replacing $\sigma_k$ by
its inverse if necessary), and its interior vertices lie over the vertices of $C$
other than $v$.

\emph{One fibre fixed.} For $\xi\in\{\pm1\}^d$ let $g(\xi)$ be the sum of $w_{H'}(\sigma)$ over the
configurations with $\sigma_{(v,s)}=\xi_s$ for all $s$, and let $g_\pm$ be the sum of $w_F(\tau)$ over
$\tau_v=\pm1$; at zero field $g_+=g_-=P_F/2$. We claim
\begin{equation}\label{eq:one-fibre}
 g(\xi)\le\prod_{s=1}^dg_{\xi_s}.
\end{equation}
Write a configuration with fibre $\xi$ over $v$ as $(\xi,\eta^1,\dots,\eta^d)$, $\eta^s\in\{\pm1\}^{V(F)\setminus\{v\}}$
the spins of sheet $s$, and let $z^i(\eta)$ be the configuration whose value at $u$ is
the $i$-th largest of $\eta^1_u,\dots,\eta^d_u$, and $\xi^{\downarrow}$ the decreasing rearrangement of $\xi$.
The lifts of a base edge $uu'$ match the fibre of $u$ bijectively with the fibre of
$u'$, so the number of lifts with unequal ends is at least the absolute difference of the
numbers of $+$ spins in the two fibres, which is the number of $i$ with
$z^i_u\ne z^i_{u'}$ (with $\xi^{\downarrow}_i$ in place of $z^i_v$). Hence
$w_{H'}(\xi,\eta)\le\prod_{i=1}^dw_F(\xi^{\downarrow}_i,z^i(\eta))$. By (L3), $\eta\mapsto w_{H'}(\xi,\eta)$ satisfies the lattice
condition, so Ruozzi's inequality \cite[Theorem~3.8]{ruozzi2012bethe}, which allows
a different function $f_i=w_F(\xi^{\downarrow}_i,\cdot)$ for each $i$, gives
$g(\xi)=\sum_\eta w_{H'}(\xi,\eta)\le\prod_i\sum_\tau w_F(\xi^{\downarrow}_i,\tau)=\prod_ig_{\xi^{\downarrow}_i}$, which is \eqref{eq:one-fibre}.

Put $\Theta(\xi)=g(\xi)/\prod_sg_{\xi_s}\le1$. Then
\begin{equation}\label{eq:deficit-average}
 \frac{P_{H'}}{P_F^{\,d}}=\sum_\xi\frac{g(\xi)}{(g_++g_-)^d}=\E\,\Theta(\xi),
\end{equation}
the expectation over independent $\xi_s$ with $\Pb(\xi_s=\pm1)=\pi_\pm=g_\pm/(g_++g_-)$. By (L3),
(L2) and (L1), $g$ and $\Theta$ are log-supermodular on $\{\pm1\}^d$, with the same
cross-ratios.

\emph{A strict cross-ratio.} There is $\eta_0>0$, depending only on $F$ and $J$, such that
for every $s$ with $s'=\sigma_ks\ne s$ and all values of the other coordinates,
\begin{equation}\label{eq:strict-cross}
 \Theta_{++}\Theta_{--}\ge e^{\eta_0}\,\Theta_{+-}\Theta_{-+}\qquad\text{in the coordinates }(\xi_s,\xi_{s'}).
\end{equation}
Let $a=(v,s)$, $b=(v,s')$. In the subgraph of $H'$ induced by the vertices of the lifted
path from $a$ to $b$, take a shortest path $a=z_0,z_1,\dots,z_m=b$. It has no chords in
$H'$, its interior avoids the fibre of $v$, and $2\le m\le n$ ($a$ and $b$ are not adjacent,
as $F$ has no loops). Fix the spins of the fibre of $v$ other than $\xi_s,\xi_{s'}$, let $y$ be
the spins outside the fibre of $v$ and outside $\{z_1,\dots,z_{m-1}\}$, and let
$\phi(\xi_s,\xi_{s'},y)$ be the sum of $w_{H'}$ over the spins of $z_1,\dots,z_{m-1}$. For fixed $y$, since
the only edges among $z_0,\dots,z_m$ are those of the path,
\[
 \phi(\xi_s,\xi_{s'},y)=c(y)\,\alpha_y(\xi_s)\,\beta_y(\xi_{s'})\,\bigl(A_1D_1A_2D_2\cdots D_{m-1}A_m\bigr)_{\xi_s\xi_{s'}},
\]
with $A_i=\bigl(\begin{smallmatrix}1&e^{-2J_i}\\e^{-2J_i}&1\end{smallmatrix}\bigr)$ for the $i$-th edge of the
path and $D_i=\diag(e^{h_i},e^{-h_i})$, where $h_i$ is the field on $z_i$ produced by its
neighbours off the path, $\abs{h_i}\le\Delta J_{\max}$. The matrix product has positive
entries and positive determinant, so its cross-ratio exceeds $1$; as $(m,(J_i),(h_i))$
ranges over a compact set, it is at least $e^{\eta_0}$ for some $\eta_0>0$. Let
$\chi(\xi_s,\xi_{s'})=\eta_0$ if $\xi_s=\xi_{s'}=+1$ and $0$ otherwise. By (L3) and (L2), $\phi$ is
log-supermodular in $(\xi_s,\xi_{s'},y)$; the factor $e^{-\chi}$ multiplies the cross-ratio of the
pair $(\xi_s,\xi_{s'})$ by $e^{-\eta_0}$, leaving it $\ge1$ for every $y$, and changes no other
cross-ratio (with $\xi_{s'}$ fixed it is a function of $\xi_s$ alone). So $\phi e^{-\chi}$ is
log-supermodular, and by (L2) so is $\sum_y\phi e^{-\chi}=g\,e^{-\chi}$ as a function of $(\xi_s,\xi_{s'})$.
This is \eqref{eq:strict-cross} for $g$, hence for $\Theta$.

\emph{Averaging over pairs.} From each cycle of $\sigma_k$ of length $\ell\ge2$ choose
$\lfloor\ell/2\rfloor\ge\ell/3$ disjoint pairs $\{s,\sigma_ks\}$; this gives $m_0\ge d_k/3$ disjoint pairs, with
functions $\chi_1,\dots,\chi_{m_0}$ as above. Let $\Theta_j$ be the average of $\Theta$ over the coordinates of
the first $j$ pairs, a function of the remaining coordinates. We show by induction
that (a) $\Theta_j\le(1-\kappa)^j$ with $\kappa=\pi_+\pi_-(1-e^{-\eta_0/2})$, and (b)
$\Theta_j\exp(-\sum_{l>j}\chi_l)$ is log-supermodular. For $j=0$, (a) is $\Theta\le1$ and (b) holds
because the cross-ratio of a chosen pair is at least $e^{\eta_0}e^{-\eta_0}$ by
\eqref{eq:strict-cross}, while for any other two coordinates (the rest being fixed)
$\exp(-\sum_l\chi_l)$ is a product of functions of one coordinate. Assume (a), (b) for
$j-1$. Multiplying the function in (b) by $e^{\chi_j}$, which is log-supermodular, and by
the weights $\pi_{\xi}$ of the two coordinates of the $j$-th pair, and summing these two
coordinates out, gives (b) for $j$ by (L1), (L2). Also (b) for $j-1$ gives
\eqref{eq:strict-cross} for $\Theta_{j-1}$ in the $j$-th pair, for all values of the other
coordinates. With $\Lambda=(1-\kappa)^{j-1}\ge\sup\Theta_{j-1}$ this yields
$\Theta_{j-1,+-}\Theta_{j-1,-+}\le e^{-\eta_0}\Lambda^2$, so one of the two is at most $e^{-\eta_0/2}\Lambda$, and
the average over the pair is at most $\Lambda-\pi_+\pi_-(1-e^{-\eta_0/2})\Lambda=(1-\kappa)\Lambda$. This is (a).

By \eqref{eq:deficit-average}, $P_{H'}/P_F^{\,d}=\E\,\Theta_{m_0}\le(1-\kappa)^{d_k/3}\le\exp(-\kappa D(H')/(3\varrho))$, which is
\eqref{eq:linear-deficit} with $c=\kappa/(3\varrho)$.
\end{proof}

\begin{proof}[Proof of \cref{thm:fixed-coupling}]
Let $\lambda_0$ be as in \cref{lem:small-tilt}, decreased if necessary.

\emph{Small tilts: all solutions descend.} Fix $0\le\lambda\le\lambda_0$; by \cref{lem:small-tilt} we may
assume that $\pi_1,\pi_2$ satisfy (a). Let $x$ be a positive solution on $H$ and, for each
base arc $\alpha$, let $x_\alpha=(x_{(\alpha,s)})_s$ be its fibre and $Q$ the subtraction of the fibre
mean, with $\norm{y}^2=M^{-1}\sum_sy_s^2$ on fibres. The input sum $w_\alpha$ of a fibre is a sum of
fibres of the feeding arcs composed with permutations, which commute with $Q$.
Since $g_\tau$ is increasing with $g'_\tau\le\tau$, $(g_\tau(a)-g_\tau(a'))^2\le\tau(g_\tau(a)-g_\tau(a'))(a-a')$, and
averaging over pairs of sheets,
\begin{equation}\label{eq:fibre-variance}
 \norm{Qx_\alpha}^2\le\tau_\alpha\avg{Qx_\alpha,Qw_\alpha},\qquad\text{hence}\qquad\norm{Qx_\alpha}\le\tau_\alpha\sum_{\beta\to\alpha}\norm{Qx_\beta}.
\end{equation}
Let $X=\max_{\alpha\in A(K)}\norm{Qx_\alpha}$. Arcs of $F$ outside $K$ lie on trees attached to $K$, where
nonbacktracking dependence is nilpotent; arcs on these trees pointing towards $K$
depend only on arcs deeper in the trees and on lifts of $e$, and the others also on
arcs of $K$. Iterating the second inequality of \eqref{eq:fibre-variance}, the norms on
arcs of $F$ outside $K$ are at most $C(X+X_e)$, with $X_e$ the maximum over the two arcs
of $e$, those pointing towards $K$ at most $CX_e$, and $X_e\le\tanh u\,\Delta C(X+X_e)$; so
$X_e\le C_eu X$ for small $u$. Let $y_\alpha=Qx_\alpha/v_\alpha$ on arcs of $K$, which has weighted mean zero.
Multiplying the first inequality of \eqref{eq:fibre-variance} by $\mu_\alpha/v_\alpha^2$ and summing over $A(K)$,
the inputs from $K$ give $t\rho_K\avg{y,\widetilde Py}_\mu$ in the notation of \cref{app:expansion} (the
input fibre from an arc $\beta$ of $K$ feeding $\alpha$ is a permuted copy of the fibre of $\beta$, and
$\sum_\beta(B_K)_{\alpha\beta}v_\beta/v_\alpha=\rho_K\sum_\beta P_{\alpha\beta}$), and the other inputs at most $C''u\norm y_\mu^2$, since
$X\le\max_\alpha v_\alpha\,\mu_\alpha^{-1/2}\norm y_\mu$. By
\cref{lem:poincare} applied to the preimage of $K$, a tree-aligned cover of $K$,
\[
 \norm y_\mu^2\le\bigl[t\rho_K(1-c_K\delta^2)+C''u\bigr]\norm y_\mu^2 .
\]
Here $c_K\delta^2$ depends only on $K$, so we may choose $t$ with $t\rho_K(1-c_K\delta^2)<1$ (in addition
to the requirements of \cref{lem:three-roots}) and then $u$ small. Then $y=0$, hence
$X=X_e=0$ and $Qx=0$: every positive solution is the pull-back of a base solution, and
there are exactly three. At a pull-back the derivative of the update is the lift
of the base derivative, a nonnegative matrix whose powers have the same row sums
as on the base, so the spectral radius is the base value: $<1$ at $\pm x^+$, and at
least $t\rho_K>1$ at $0$. This gives $\Npos=3$ and $\Natt=2$ for both laws.

\emph{Large tilts.} Let $D$ be the number of points moved by the $r-1$ non-tree
permutations of $F$ (counted with multiplicity), and $H^0$ the
cover with these permutations replaced by the identity. Assume $D>0$ and let $S$
be the union of the supports. Each permutation preserves $S$ and fixes its
complement pointwise, with $\abs S\le D$. In both covers delete the same
at most $2\abs S$ lifts of $e$ incident to sheets in $S$. The restrictions
outside $S$ agree, and on $S$ we compare an $\abs S$-sheet cover of $F$
with total movement $D$ to $\abs S$ copies of $F$. By \cref{lem:linear-deficit}, applied to
the cover of $F$ on the moved sheets (with the spanning tree $T$ of $F$ and the constant
$c>0$ of \eqref{eq:linear-deficit}, which depends only on $F$ and $t$), and restoring the
removed edges (factors in $[e^{-2u},1]$),
we get $\log P_{H^0}-\log P_H\ge(c-4u)D$. Under connectivity, as in the proof
of \cref{thm:D}, each cycle of the permutation of $e$ in $H^0$ meets a moved point,
and at most $D-1$ transpositions, each removing and adding two lifts of $e$, make it a single
$M$-cycle; the resulting cover $H^{\circ}$ is unique up to isomorphism, so
$\log P_{H^\circ}-\log P_H\ge(c-12u)D$ with $\log P_{H^\circ}$ independent of $H$. There are at most
$(D+1)^{r-1}M^D$ tuples of the $r-1$ permutations with total movement $D$,
by fixing the support size of each permutation. For the full law, sum the
comparison with $H^0$ over the same permutation of $e$ on both sides.
For the connected law there are at most $M!$ choices of that permutation
in the numerator and $(M-1)!$ choices of a single cycle in the denominator. For $u<c/24$ and $\lambda\ge\lambda_1=8/c$ the relative
weight of $D>0$ is at most $M\sum_{D\ge1}(D+1)^{r-1}M^De^{-a_McD/2}=o(1)$, as in the proof of
\cref{thm:D}. So $D=0$ with probability $1-o(1)$: $H$ consists of $M$ copies of $F$ joined
by lifts of $e$, forming one $M$-cycle under connectivity, and
\cref{lem:weak-copies} gives $\Npos=3^M$ and $\Natt=2^M$ (decrease $u$ to $u\le u_1$).

\emph{First zero at small tilts.} Write $N=nM$ and
$\zeta_j=e^{\mathrm i\theta_j}$, $-\pi<\theta_j\le\pi$, for the activity
zeros, counted with multiplicity \cite{leeYang1952lattice}. The zero-field
susceptibility per vertex satisfies
\begin{equation}\label{eq:fixed-susceptibility}
 \frac1N\sum_{v,w\in V(H)}\avg{\sigma_v\sigma_w}_{H,0}
 =\left.\frac1N\frac{d^2}{dh^2}\log Z_H(J,h)\right|_{h=0}
 =\frac1N\sum_{j=1}^N\frac1{\sin^2(\theta_j/2)}
 \le\frac1{\sin^2(\varphi_1(H)/2)} .
\end{equation}
Indeed spin reversal gives zero mean, and each factor $e^{2h}-\zeta_j$
contributes $-4\zeta_j/(1-\zeta_j)^2$ to the second derivative.

Take $l=\lfloor c_*\log M\rfloor$ as in \cref{lem:small-tilt}(b).
With high probability at least $\abs{V(K)}M/2$ vertices over $K$ have
tree balls of radius $l$. From each such vertex the nonbacktracking
walks of length $l$ in the lift of $K$ have distinct endpoints.
There are at least $c \rho_K^{l-1}$ such walks for a constant $c>0$:
fix a first edge and compare the vector of ones with a positive Perron
vector of the forward nonbacktracking matrix on $K$. By the Griffiths
inequality \cite[Theorems~3.5 and 3.6(a)]{grimmett2016correlation_v2} the correlation
to each endpoint is at least $t^l$, its value on the path alone.
All other correlations are nonnegative. Hence the left side of
\eqref{eq:fixed-susceptibility} is at least $c'(t\rho_K)^l$. Since
$\sin(\varphi_1/2)\ge\varphi_1/\pi$, this gives the first row with
$\alpha=c_*\log(t\rho_K)/2>0$.

\emph{Zeros and the last breakpoint at large tilts.} In the large-tilt regime let $L(z)$ be the transfer matrix of
one copy of $F$ along a cycle of lifts of $e$. Put
\[
 w_F(\sigma;z)=w_F(\sigma)z^{\#\{i:\sigma_i=+1\}},\qquad
 L(z)_{xy}=\sum_{\sigma:\sigma_a=x}w_F(\sigma;z)e^{u(\sigma_by-1)},
\]
where $w_F(\sigma)$ is the weight in \cref{lem:linear-deficit}.
A $j$-cycle contributes $\tr[L(z)^j]$. Spin reversal gives equal
diagonal entries and equal off-diagonal entries at $z=1$. The row sum
and the diagonal minus the off-diagonal entry give the eigenvalues
$g_0=P_F e^{-u}\cosh u$ and $g_0\theta$, respectively, with
$\theta=\tanh u\avg{\sigma_a\sigma_b}_{F,0}\in(0,1)$ (the correlation is positive by the Griffiths
inequality, keeping only a path from $a$ to $b$). Their moduli stay distinct and
nonzero in a fixed neighbourhood of $z=1$, so no trace $\tr[L(z)^j]$ vanishes there, for
any $j$: $\varphi_1(H)\ge\epsilon_*$. For the full law the permutation of $e$ remains, its $j$-cycles carry
weight $g_0^j(1+\theta^j)$, and \cref{lem:cycle-law} gives the last breakpoint $1/\log(1+\theta)$, which exceeds $\lambda_1$
once $u$ is small; under connectivity the permutation is a single cycle and there
is no such breakpoint.
\end{proof}

\subsection{The last transition on a general base}\label{sec:last-general}

The last window in \cref{thm:E} persists on every base of cycle
rank at least two when one non-bridge edge is sufficiently weak.
The other couplings may be unequal.

\Needspace{5\baselineskip}
\begin{corollary}\label[corollary]{cor:last-general}
Let $r\ge2$, let $e=ab$ be a non-bridge, and write $F=G-e$.
At zero field fix any finite positive couplings on $F$ and put
$J_e=u>0$ sufficiently small. Let
\[
 B_e=\log(1+\tanh u\,\avg{\sigma_a\sigma_b}_{F,0}),\qquad
 k_e=1+\dist_F(a,b).
\]
Denote by $\nu_{\rm ch}$ the zero law of the infinite chain obtained
by joining copies of $F$ as in \cref{fig:chain}. The last breakpoint
of the full-cover selection exponent is $1/B_e$. In the window
$q_M=B_e^{-1}\log M+y+o(1)$, $y\in\R$, let $x=\min(1,e^{B_e y})$.
Under the full law, for any separate measurement satisfying (W) or (S),
\[
 \Bigl(D_M,\ \frac{\log Z_H}M,\ \nu_H(J'),\ \frac{\log_2 R(H)}M\Bigr)
 \ \Pto\
 \bigl(x,\ p_G-(1-x)B_e,\ (1-x)\nu_{\rm ch}(J')+x\nu_G(J'),\ r-1+x\bigr).
\]
Under connectivity the same holds with $x=0$, with no breakpoint
there. The measure limit is uniform over $J'>0$ in $W_1$. The chain
and base measures first differ at Fourier index $k_e$ for each such
$J'$. Under the additional selection assumptions of
\cref{thm:fixed-coupling}, $\Npos=3^M$ and $\Natt=2^M$ at the
selection couplings with high probability for each fixed $y$.
\end{corollary}

\begin{proof}
Since $F$ has cycle rank $r-1\ge1$, \cref{lem:linear-deficit}
applies. The large-tilt comparison above uses only its constant $c$
and $u<c/24$. Hence for $q_M\ge(8/c)\log(M!)/M$ the tilted mass is
concentrated on copies of $F$ linked by a permutation of $e$.
Decrease $u$ so that $1/B_e>8/c$. On this event a ring of $j$
copies has partition function
\[
 (Z_F\cosh u)^j(1+\theta^j),\qquad
 \theta=\tanh u\,\avg{\sigma_a\sigma_b}_{F,0},
\]
by the transfer matrix above, restoring the common edge factors.
The event has uniform probability $(M!)^{-(r-1)}$ on full covers.
Consequently for $\lambda\ge8/c$, \cref{lem:cycle-law} gives
\[
 U(\lambda)=\lambda\log(Z_F\cosh u)-(r-1)+(\lambda B_e-1)_+ .
\]
The limit exists there. Under connectivity the remaining permutation
is a single cycle. The factor $1/M$ for this event and the
normalization by $\Pb_0(\text{connected})\ge 1/M$ are both
negligible on the scale $M\log M$. The positive-part term disappears.

In the window, \cref{lem:cycle-law} gives fixed-point fraction $x$
and $o_{\Pb}(M)$ other cycles. The argument of \cref{thm:E}
therefore gives the stated limits, since $p_G=\log(Z_F\cosh u)+B_e$.
In every ring with at least two blocks, precisely the base simple
cycles containing $e$ fail to close. The shortest such cycles have
length $k_e$, so \cref{lem:first-return} gives the claimed distinction.
Finally \cref{lem:weak-copies} gives both positive counts under the
additional hypotheses.
\end{proof}

\section{Open problems}\label{sec:open}

\begin{problem}[Nearby solutions]\label[problem]{prob:nearby}
Outside the finite-type regime $b>r-1$ of \cref{thm:B}, can positive solutions
at vanishing mutual distance change the exponent of $\Npos$? Concretely, for the
two-cycle family of \cref{thm:D} at fixed couplings: is $M^{-1}\log\Npos\to0$
before $\lambda_*$, and is $M^{-1}\log\Npos\to\log3$ between $\lambda_*$ and $\lambda_{\rm last}$?
\Cref{cor:before-transition} and \cref{thm:D}\,(iii) control only separated
solutions. A sufficient condition would be a uniform bound on
$\|(I-DT)^{-1}\|_{\infty\to\infty}$ at every solution with high
probability. Indeed, the BP update has uniformly bounded second
derivative in the maximum norm, so Taylor's formula would force
a fixed minimum distance between distinct solutions.
\end{problem}

\begin{problem}[Intermediate boundaries]
In \cref{thm:fixed-coupling}, where between $\lambda_0$ and $\lambda_1$ does the positive
count change from $3$ to $3^M$, and is the change located at a breakpoint of the
selection exponent? Does the first Lee--Yang gap open at the same place?
\end{problem}

\begin{problem}[The first breakpoint of the two-cycle family]
At $\lambda_*$ the two internal permutations start to acquire fixed
points. What is the joint limit of their fixed-point fractions, the
$g$-th Fourier coefficient of the zero measure and the separated count
in the transition window? At the second breakpoint \cref{thm:E}
reduces the problem to one permutation. At the first, the two internal
permutations interact through the path and the extra edge.
\end{problem}

\begin{problem}[Breakpoints]
At a breakpoint of the selection exponent, \eqref{eq:band} confines the
component density to a band. Determining the law inside the band requires the
second-order term of the wiring count; when the left cost is at most $r-1$ this
term is not known.
\end{problem}

\begin{problem}[Signed and general bases]
Extend the fixed-coupling comparison of \cref{thm:fixed-coupling} to signed
couplings and to $r=2$, where removing a non-bridge leaves a single cycle as
$2$-core and the mechanism used here is unavailable.
\end{problem}

\appendix
\section{Local laws of permutation tuples and the wiring entropy}\label{app:local-laws}

This appendix collects, in the form needed for \cref{thm:A,thm:B}, the facts
about local laws of permutation tuples that we use. They are proved here so
that the paper does not depend on companion papers.

\subsection{Local laws and the upper and lower exponents}

Fix $r\ge1$ and the free group $F_r$ on $\sigma_1,\dots,\sigma_r$. An $r$-tuple
$\sigma\in S_M^r$ defines an action of $F_r$ on $[M]$ and a Schreier graph with
labelled, oriented edges $k\to\sigma_j(k)$. A \emph{rooted $r$-graph} is a
connected such graph (finite or countable, every vertex having exactly one
outgoing and one incoming edge of each label) with a root; rooted $r$-graphs
carry the usual local topology, in which two graphs are close when their balls
of a large radius agree. The empirical local law $\nu_\sigma$ is the law of the
rooted component of a uniformly chosen root. Let $\cX_r$ be the closure of the
set of all $\nu_\sigma$ ($M\ge1$) in the weak topology; it is compact by the bounded degree and the finite set of
labels. It is convex since disjoint unions approximate any mixture
of two empirical laws, and these laws are dense. Every
$\nu\in\cX_r$ is invariant under moving the root along the generators.

\begin{lemma}\label[lemma]{lem:all-M}
For every $\nu\in\cX_r$ and every neighbourhood $O$ of $\nu$ there is $M_0$ such
that for every $M\ge M_0$ some $\sigma\in S_M^r$ has $\nu_\sigma\in O$.
\end{lemma}

\begin{proof}
Take $\tau\in S_{m}^r$ with $\nu_\tau$ in a smaller neighbourhood. For
$M=qm+s$, $0\le s<m$, take $q$ disjoint copies of $\tau$ and $s$ common fixed
points; the local law moves by at most $s/M\le m/M$ in total variation.
\end{proof}

Put $s_M=\log M!$. For $\nu\in\cX_r$,
\[
 h^{+}(\nu)=\inf_{O\ni\nu}\limsup_{M}\frac{\log\#\{\sigma\in S_M^r:\nu_\sigma\in O\}}{s_M},\qquad
 h^{-}(\nu)=\inf_{O\ni\nu}\liminf_{M}\frac{\log\#\{\sigma\in S_M^r:\nu_\sigma\in O\}}{s_M},
\]
the infima over open neighbourhoods. Then $0\le h^-\le h^+\le r$, and $h^{+}$ is
upper semicontinuous: if $h^+(\nu)<c$, some $O\ni\nu$ has $\limsup<c$, and
$h^{+}<c$ on $O$. Under $\Pb_0$ (independent uniform $\sigma_j$),
$\Pb_0(\nu_\sigma\in O)=\#\{\cdots\}/(M!)^r$, so $r-h^{\pm}$ are the upper and
lower large-deviation costs at speed $s_M\sim M\log M$.

\subsection{The pressure as a function of the local law}

Let a tree-aligned cover $H$ of $G$ correspond to $\sigma\in S_M^r$. Each step in $H$ either preserves the sheet or follows a generator
or its inverse. Thus the labelled ball of radius $R$ about $(v,k)$ is
determined by $v$ and the ball of radius $R+1$ about $k$ in the
Schreier graph, including the edges between boundary vertices.
Write $\mathcal L_H=\nu_\sigma$ in this appendix.

\begin{lemma}\label[lemma]{lem:pressure-continuous}
Fix finite couplings $J_e>0$ and a common real field $h$. There is a continuous
affine function $p$ on $\cX_r$ with $p(\mathcal L_H)=p_H=M^{-1}\log Z_H(J,h)$ for every
finite cover.
\end{lemma}

\begin{proof}
First let $h>0$ and $z=e^{-2h}\in(0,1)$. With $N=nM$ and $A$ the set of minus
spins,
\[
 Z_H=e^{Nh+M\sum_eJ_e}P_H(z),\qquad
 P_H(z)=\sum_{A\subseteq V(H)}z^{\abs A}\prod_{f\in\partial A}e^{-2J_f}.
\]
By the Lee--Yang theorem \cite{leeYang1952lattice}, the zeros $\zeta_1,\dots,\zeta_N$
of $P_H$ lie on the unit circle, and $P_H(0)=1$. Hence
$\log P_H(z)=\sum_{j\ge1}c_j(H)z^j$ on $\abs z<1$ with
$c_j(H)=-j^{-1}\sum_k\zeta_k^{-j}$, so $\abs{c_j(H)}\le N/j$. On the other hand,
$P_H(z)$ is the partition function of a polymer system whose polymers are the
connected vertex sets $\gamma$ of $H$, with activity
$z^{\abs\gamma}\prod_{f\in\partial\gamma}e^{-2J_f}$, two polymers being compatible when
they are disjoint and non-adjacent (the edge boundary of a union of
non-adjacent sets is the union of the boundaries). In the terminology of
\cite[\S2]{koteckyPreiss1986cluster} incompatibility is reflexive.
For clarity, sum over ordered $m$-tuples of polymers, allowing repeats,
with the product of activities divided by $m!$. To obtain $P_H$, include
the empty tuple and multiply each summand by the product over $i<j$ of
one minus the indicator of incompatibility. Expanding this product gives
all subgraphs of the incompatibility graph on the $m$ indices, weighted
by $(-1)$ to the number of chosen edges. Factoring over components and
using the exponential formula leaves precisely the connected spanning
subgraphs in $\log P_H$. This argument is formal since every activity has
positive degree. The coefficient of $z^j$ involves only clusters of total size $j$,
whose union is a connected set of at most $j$ vertices. Distributing each
cluster's contribution equally among the vertices of its union shows
$c_j(H)=\sum_{v\in V(H)}\phi_j(B_j(v))$ for a function $\phi_j$ of the rooted
ball of radius $j$, independent of $H$. Hence $N^{-1}c_j(H)=\int\Phi_j\,d\mathcal L_H$
for a bounded local function $\Phi_j$ on rooted $r$-graphs, and
$\abs{\int\Phi_jd\nu}\le1/j$ for all $\nu\in\cX_r$ by density. Define
\[
 p(\nu)=n\Bigl(h+\tfrac1n\textstyle\sum_eJ_e+\sum_{j\ge1}z^j\int\Phi_j\,d\nu\Bigr).
\]
The series converges uniformly on $\cX_r$, each term is continuous and affine,
and $p(\mathcal L_H)=p_H$. The case $h<0$ follows by the global spin flip. Finally,
$\abs{\partial_hp_H}=M^{-1}\abs{\avg{\sum_v\sigma_v}}\le n$ for every cover, so
the functions just constructed are $n$-Lipschitz in $h$ on the dense set
$\{\mathcal L_H\}$, hence on $\cX_r$, and their limit as $h\to0$ exists uniformly and is
continuous and affine.
\end{proof}

\subsection{The variational formula}

\begin{proposition}\label[proposition]{prop:variational}
Let $\lambda>0$ and let $p$ be as in \cref{lem:pressure-continuous}. For every
closed $\mathcal F\subseteq\cX_r$,
\[
 \limsup_M\frac{\log\E_0\bigl[\ones_{\{\mathcal L_H\in\mathcal F\}}Z_H^{\lambda\log M}\bigr]}{M\log M}
 \le\max_{\nu\in\mathcal F}\{\lambda p(\nu)+h^+(\nu)-r\},
\]
and $U=\limsup_MU_M$ satisfies \eqref{eq:variational}. The maximum is attained.
\end{proposition}

\begin{proof}
The function $\lambda p+h^{+}-r$ is upper semicontinuous, so it attains its
maximum on compact sets. Given $\epsilon>0$, each $\nu\in\mathcal F$ has an open
neighbourhood on which $\abs{p-p(\nu)}<\epsilon$ and the count of tuples is at
most $e^{(h^+(\nu)+\epsilon)s_M}$ for large $M$. Finitely many of these cover $\mathcal F$,
and $Z_H^{\lambda\log M}=e^{\lambda M\log M\,p_H}$; since $s_M/(M\log M)\to1$, the
expectation restricted to each piece is at most
$\exp(M\log M(\lambda p(\nu)+h^{+}(\nu)-r+(\lambda+1)\epsilon+o(1)))$. Letting $\epsilon\to0$ gives
the upper bound, and with $\mathcal F=\cX_r$ the inequality $U\le\max$. For the
reverse inequality fix $\nu$ and a neighbourhood $O$ on which $p>p(\nu)-\epsilon$;
along a subsequence the count in $O$ is at least $e^{(h^+(\nu)-\epsilon)s_M}$, so
$U(\lambda)\ge\lambda p(\nu)+h^+(\nu)-r-(\lambda+1)\epsilon$.
\end{proof}

\subsection{Splitting along invariant events}

\begin{lemma}\label[lemma]{lem:splitting}
Let $\nu\in\cX_r$ and let $I$ be an event invariant under moving the root, with
$w=\nu(I)\in(0,1)$. Then $\nu'=\nu(\cdot\mid I)$ and $\nu''=\nu(\cdot\mid I^c)$ belong
to $\cX_r$, and
\[
 h^{+}(\nu)\le wh^{+}(\nu')+(1-w)h^{+}(\nu'').
\]
\end{lemma}

\begin{proof}
Cylinder events generate the Borel $\sigma$-algebra, so for $\delta>0$ there is an
event $I_\delta$ determined by the ball of some radius $R_0$ with
$\nu(I\triangle I_\delta)<\delta$. Since $I$ is invariant, for each generator $s$
the probability that $I_\delta$ holds at the root and fails at the image of the
root under $s^{\pm1}$ is at most $2\delta$. Let $\sigma$ be a tuple whose local
law is close to $\nu$. Colour the points of $[M]$ by whether $I_\delta$ holds
there. Then at most $O_r(\delta M)$ arrows join the two colours. Delete these arrows
and complete the partial permutations inside each colour class arbitrarily to
permutations. This gives two tuples $\sigma',\sigma''$ on sets of sizes
$(w+O(\delta))M$ and $(1-w+O(\delta))M$, whose local laws are within $O_{r,R,w}(\delta)$ of
$\nu'$ and $\nu''$ on balls of any fixed radius $R$ (the edited arrows and the
error of $I_\delta$ affect an $O(\delta)$ fraction of roots within distance $R$). Taking
$\delta\to0$ along a sequence of tuples shows $\nu',\nu''\in\cX_r$ (using
\cref{lem:all-M} to adjust sizes).

For the entropy bound fix $\epsilon>0$ and choose cylinder
neighbourhoods $O',O''$ of the two conditional laws on which the
counts in size $m$ are bounded by
$\exp((h^+(\nu')+\epsilon)s_m)$ and
$\exp((h^+(\nu'')+\epsilon)s_m)$, respectively, for all sufficiently
large $m$. First choose $\delta$ small enough for these neighbourhoods,
then a neighbourhood $O$ of $\nu$ so that each split from $O$ lands in
$O',O''$ and has $|m'/M-w|\le 2\delta$.
For each of at most $2^M$ colourings the labels within each class
are fixed. Given the two completed tuples, recording at most
$C_r\delta M$ deleted arrows by label, tail and head recovers the
original tuple. Thus, with $m''=M-m'$,
\[
 \#\{\sigma:\nu_\sigma\in O\}\le
 2^M M^{O_r(\delta M)}
 \max_{|m'/M-w|\le2\delta}
 \exp\bigl((h^+(\nu')+\epsilon)s_{m'}+
           (h^+(\nu'')+\epsilon)s_{m''}\bigr).
\]
Both sizes tend to infinity for small fixed $\delta$. Uniformly here,
$s_{m'}/s_M=m'/M+O(1/\log M)$ and likewise for $m''$.
Taking logarithms, dividing by $s_M$ and taking an upper limit gives
the desired upper bound with error $O_r(\delta)+\epsilon$. Let
$\delta$ and then $\epsilon$ decrease to zero.
\end{proof}

\subsection{Values of the exponents}

\begin{lemma}\label[lemma]{lem:entropy-values}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item If $\nu$ is the uniformly rooted law of a finite connected $r$-graph
 with $d$ vertices (equivalently, of a connected $d$-sheet cover of $G$), then
 $h^{+}(\nu)=h^-(\nu)=1-1/d$.
\item If $\nu$ is concentrated on infinite orbits, then $h^{-}(\nu)\ge1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $a$ be the number of automorphisms of the type. For $M=dl$ the tuples
consisting of $l$ components of this type number $M!/(l!\,a^l)$, and
$\log(M!/(l!a^l))/s_M\to1-1/d$; for $M=dl+s$, $0\le s<d$, append $s$ common fixed points on
prescribed labels. This changes the empirical law by at most $s/M$
and retains at least $(dl)!/(l!\,a^l)$ tuples. Hence $h^-(\nu)\ge1-1/d$. Conversely, ``the root lies in a component of this type''
is determined by the ball of radius $d$, so tuples in a small neighbourhood of
$\nu$ have at least $(1-\delta)M$ points in such components. Their number is at
most
\[
 \sum_{l\ge(1-\delta)M/d}\binom{M}{dl}\frac{(dl)!}{l!\,a^l}\,\bigl((M-dl)!\bigr)^r
 =\exp\bigl(s_M(1-1/d+O(r\delta))+O(M)\bigr),
\]
so $h^+(\nu)\le1-1/d$.

(b) Tuples close to $\nu$ have at most $(\delta+1/K)M$ orbits for any fixed $K$
and small enough neighbourhoods, since the fraction of points in orbits of size
$\le K$ is a continuous function that vanishes at $\nu$. Simultaneous
conjugation $\sigma\mapsto\tau\sigma\tau^{-1}$ preserves the local law; the centralizer of
$\sigma$ has at most $M^{\#\text{orbits}}$ elements (an element is determined by the
images of one point per orbit). Hence the number of tuples in the
neighbourhood is at least $M!/M^{(\delta+1/K)M}$ whenever one tuple exists, which by
\cref{lem:all-M} holds for all large $M$. So $h^-(\nu)\ge1-\delta-1/K$ for all
$\delta,K$.
\end{proof}

\begin{lemma}\label[lemma]{lem:finite-type-lower}
For every connected finite cover type $i$ with $d_i$ sheets and per-sheet
pressure $p_i$, and every $\lambda>0$,
$\liminf_MU_M(\lambda)\ge\lambda p_i-(r-1+1/d_i)$.
\end{lemma}

\begin{proof}
Write $M=d_il+s$ with $0\le s<d_i$ and consider tree-aligned tuples consisting of
$l$ components of type $i$ and $s$ common fixed points (one-sheet copies of
$G$). There are $M!/(l!\,a_i^l\,s!)$ of them, so their probability is
$\exp(-(r-1+1/d_i)M\log M+O(M))$, and on them $p_H=(d_ilp_i+sp_G)/M=p_i+O(1/M)$.
\end{proof}

\subsection{Short cycles, expansion, and a Poincar\'e inequality on covers}\label{app:expansion}

The following three facts about covers are used in \cref{sec:joint,sec:two-cycles}.
For a graph $H$ and $l\ge0$, the \emph{ball} $B_l(z)$ is the subgraph induced by
the vertices at distance at most $l$ from $z$. If $H$ is a cover of $G$ and
$B_l(z)$ is a tree, the universal covering map restricts to an isomorphism from
the ball of radius $l$ of the universal cover onto $B_l(z)$; we then call the
ball a \emph{tree ball}. For $R\ge1$ let $k_R(H)$ be the least number of edges of
$H$ meeting every simple cycle of $H$ of length at most $R$.

\begin{lemma}\label[lemma]{lem:short-cycles}
Let $G$ be a finite connected simple graph with $m$ edges and maximum degree
$D\ge2$, and $\Pb_0$ the uniform law of $M$-sheet covers.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item For all $R,k\ge1$,
 $\Pb_0(k_R=k)\le\binom{mM}{k}\dfrac{m^kD^{Rk}}{k!}\le\Bigl(\dfrac{e^2m^2MD^R}{k^2}\Bigr)^k$.
\item For every cover $H$ and $l\ge0$, the number of vertices of $H$ whose ball of
 radius $l$ is not a tree is at most $2D^{l+1}k_{2l+1}(H)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $k_R=k$, a hitting set $S$ of size $k$ is inclusion-minimal. For $f\in S$ the
set $S\setminus\{f\}$ misses some cycle of length $\le R$, which therefore contains $f$
and no other edge of $S$; removing $f$ from it leaves a path of length $\le R-1$ in
$H-S$ joining the ends of $f$. Here we use all $m$ permutations $\pi_e$, without tree
alignment. Choose, for each base edge $e$, the set $I_e$ of sheets $s$ such that the
lift $\{(x_e,s),(y_e,\pi_e(s))\}$ of $e=x_ey_e$ belongs to $S$; the families $(I_e)$
with $\sum_e\abs{I_e}=k$ number $\binom{mM}{k}$. Condition on the values of every $\pi_e$
outside $I_e$; this determines $H-S$. Given this, $\pi_e|_{I_e}$ is a uniform bijection
onto the $k_e=\abs{I_e}$ remaining images, and each $(y_e,\pi_e(s))$, $s\in I_e$, must lie
among the at most $D^R$ vertices within distance $R-1$ of $(x_e,s)$ in $H-S$.
Hence the conditional probability is at most $\prod_eD^{Rk_e}/k_e!\le m^kD^{Rk}/k!$,
using $k!/\prod_ek_e!\le m^k$. The second inequality follows from
$\binom{mM}{k}\le(emM/k)^k$ and $k!\ge(k/e)^k$.

(b) If $B_l(z)$ is not a tree, a breadth-first spanning tree of $B_l(z)$ rooted at $z$
and one further edge of $B_l(z)$ give a simple cycle of length at most $2l+1$
inside $B_l(z)$. It contains an edge of a minimum hitting set for $R=2l+1$, so $z$ lies
within distance $l$ of one of the $2k_{2l+1}$ ends of these edges, and at most
$1+D+\dots+D^l\le D^{l+1}$ vertices lie within distance $l$ of a given vertex.
\end{proof}

\begin{lemma}\label[lemma]{lem:expansion}
Let $\delta=1/100$ and let $\pi_1,\pi_2\in S_M$ be independent and uniform. For
$1\le k\le M/2$,
\[
 \Pb\Bigl(\exists A\subseteq[M]:\ \abs A=k,\ \sum_{i=1}^2\abs{\pi_iA\setminus A}<\delta k\Bigr)
 \le(\delta k+1)^2\Bigl(\frac kM\Bigr)^{k/2}.
\]
In particular, with probability $1-O(M^{-1/4})$,
$\sum_i\abs{\pi_iA\setminus A}\ge\delta\abs A$ for all $A$ with $0<\abs A\le M/2$.
\end{lemma}

\begin{proof}
For a fixed $A$ with $\abs A=k$, $\pi_iA$ is a uniform $k$-subset, and the number of
$k$-subsets $B$ with $\abs{B\setminus A}=j$ is $\binom kj\binom{M-k}j$. The event requires
$\abs{\pi_iA\setminus A}<\delta k$ for both $i$. For $j\le\delta k$ both binomial coefficients
are increasing in $j$, and $\binom kj\binom{M-k}j\le(e^2kM/j^2)^j$, which is increasing in
$j\le\sqrt{kM}$; so the sum over $j\le\delta k$ is at most
$(\delta k+1)(e^2M/(\delta^2k))^{\delta k}$ (and at most $1$ if $\delta k<1$). The union bound
over $A$ gives
\[
 \binom Mk^{-1}(\delta k+1)^2\Bigl(\frac{e^2M}{\delta^2k}\Bigr)^{2\delta k}
 \le(\delta k+1)^2\Bigl[\Bigl(\frac kM\Bigr)^{1-2\delta}\Bigl(\frac e\delta\Bigr)^{4\delta}\Bigr]^k .
\]
Since $k/M\le1/2$, the bracket is at most
$(k/M)^{1/2}\cdot2^{-(1/2-2\delta)}(e/\delta)^{4\delta}$, and
$2^{-0.48}(100e)^{0.04}<0.9$. For the last statement, sum the bound over
$k\le M^{1/2}$, where $(k/M)^{k/2}\le M^{-k/4}$, and over $k>M^{1/2}$, where
$(k/M)^{k/2}\le2^{-k/2}$.
\end{proof}

Let $K$ be a finite connected graph of minimum degree at least $2$ that is not a
cycle, $B_K$ its nonbacktracking matrix (row = output arc, column = input arc),
$B_Kv=\rho_K v$ with $v>0$, $P=\rho_K^{-1}V^{-1}B_KV$ with $V=\diag(v)$, and $\mu$ the
stationary distribution of $P$ ($B_K$ is irreducible, as recalled in
\cref{sec:joint}). On a cover $H$ of $K$, $\widetilde P$ denotes the lift of $P$ (the
transition from a lifted arc $\alpha$ to the lifted arc $\beta$ feeding it has
probability $P$ of the base arcs), $\mu$ also denotes the lifted weights $\mu_\alpha/M$,
and $\avg{y,z}_\mu=\sum_\alpha\mu_\alpha y_\alpha z_\alpha$. For every real $y$,
\begin{equation}\label{eq:dirichlet}
 \norm y_\mu^2-\avg{y,\widetilde Py}_\mu=\frac12\sum_{\alpha,\beta}\mu_\alpha\widetilde P_{\alpha\beta}(y_\alpha-y_\beta)^2 ,
\end{equation}
since $\mu\widetilde P=\mu$; this holds without reversibility.

\begin{lemma}\label[lemma]{lem:poincare}
Fix a spanning tree $T_K$ of $K$ and two distinct edges $e_1,e_2\notin T_K$. There is
$c_K>0$, depending only on $K$, $T_K$, $e_1,e_2$, with the following property. Let $H$
be an $M$-sheet cover of $K$ in tree-aligned form whose permutations $\pi_1,\pi_2$ of
$e_1,e_2$ satisfy $\sum_i\abs{\pi_iA\setminus A}\ge\delta\abs A$ for $0<\abs A\le M/2$, with
$0<\delta\le1$. Then $\avg{y,\widetilde Py}_\mu\le(1-c_K\delta^2)\norm y_\mu^2$ for every real $y$ on
the arcs of $H$ with $\sum_\alpha\mu_\alpha y_\alpha=0$.
\end{lemma}

\begin{proof}
Let $\mathcal G$ be the graph on the arcs of $H$ in which $\alpha\sim\beta$ if one of them feeds
the other, and write $\mathcal E(y)=\sum_{\{\alpha,\beta\}\in\mathcal G}(y_\alpha-y_\beta)^2$. By \eqref{eq:dirichlet},
$\norm y_\mu^2-\avg{y,\widetilde Py}_\mu\ge(c_0/2M)\,\mathcal E(y)$ with
$c_0=\min\{\mu_\alpha P_{\alpha\beta}:P_{\alpha\beta}>0\}$. All constants $\ell_i,C_i$ below depend
only on $K$, $T_K$, $e_1,e_2$.

\emph{Local paths.} Let $z$ be a vertex of $H$ and $\alpha,\alpha'$ two arcs with tail $z$.
If $\deg z\ge3$, choose an arc $\rho$ with head $z$ different from the reverses of
$\alpha$ and $\alpha'$; it feeds both, so $\alpha\sim\rho\sim\alpha'$. If $\deg z=2$, $z$ lies on a
maximal path of degree-two vertices whose end $w$ in the direction of $\alpha$ has
degree $\ge3$ (such an end exists since $K$ is not a cycle; the path has fewer
than $\abs{V(K)}$ vertices). Follow the arcs from $z$ to $w$; each feeds the next. At $w$,
pass from the arc $\gamma$ entering $w$ to its reverse $\bar\gamma$ by
$\gamma\sim\beta\sim\rho\sim\bar\gamma$, with $\beta$ an arc leaving $w$ other than $\bar\gamma$ and $\rho$ an
arc entering $w$ other than $\gamma$ and $\bar\beta$ (it exists since $\deg w\ge3$). Then
follow the reverse arcs back to $z$; the last of them feeds $\alpha'$. This path has
length at most $\ell_0=2\abs{V(K)}+3$, and since it retraces the same lifted vertices it
lies within distance $\abs{V(K)}$ of $z$. An arc $\alpha$ with head $z'$ feeds every arc with
tail $z'$ except $\bar\alpha$.

\emph{Canonical paths.} Fix a vertex $x_0$ of $K$ and an arc $\alpha_0$ with tail $x_0$; for
a sheet $s$ write $f_s=y_{(\alpha_0,s)}$, where $(\alpha,s)$ denotes the lift of $\alpha$ with
tail in sheet $s$. In tree-aligned form the lift of $T_K$ in sheet $s$ is a copy of
$T_K$. Joining the steps above along the path of $T_K$ from the tail of $\alpha$ to
$x_0$ gives a path $\Gamma_{\alpha,s}$ in $\mathcal G$ from $(\alpha,s)$ to $(\alpha_0,s)$ of length at most
$\ell_1=\abs{V(K)}(\ell_0+1)+\ell_0$. For $j=1,2$ let $e_j=x_jy_j$ be oriented so that its
lifts are $\{(x_j,s),(y_j,\pi_j(s))\}$; going in sheet $s$ from $(\alpha_0,s)$ to the arc of
$e_j$ at $(x_j,s)$, one step to a non-reversing arc leaving $(y_j,\pi_js)$, and in sheet $\pi_js$ to
$(\alpha_0,\pi_js)$ gives a path $\Gamma'_{s,j}$ of length at most $\ell_2=2\ell_1+1$. Every
canonical path stays within distance $\ell_3=\ell_2+\abs{V(K)}$ of its starting vertex,
so a given edge of $\mathcal G$ lies on at most $C_1=(\abs{A(K)}+2)D^{\ell_3+2}$ canonical
paths, $D$ the maximum degree. By Cauchy--Schwarz along the paths,
\[
 \sum_{(\alpha,s)}(y_{(\alpha,s)}-f_s)^2\le\ell_1^2C_1\,\mathcal E(y),\qquad
 \sum_{s}\sum_{j=1,2}(f_s-f_{\pi_js})^2\le\ell_2^2C_1\,\mathcal E(y).
\]

\emph{Expansion.} Let $\Gamma_S$ be the multigraph on $[M]$ with the $2M$ edges $\{s,\pi_js\}$;
each vertex has degree four (a loop contributes two), and the edge boundary of
$A$ has $2\sum_j\abs{\pi_jA\setminus A}\ge2\delta\abs A$ edges for $\abs A\le M/2$. Let $m_*$ be a
median of $f$ and $g=(f-m_*)_+$; each level set $\{g^2>\theta\}$, $\theta>0$, has at most $M/2$
elements. Summing the boundary bound over level sets,
\[
 2\delta\sum_sg_s^2\le\sum_{\{s,s'\}\in\Gamma_S}\abs{g_s^2-g_{s'}^2}
 \le\Bigl(\sum_{\Gamma_S}(g_s-g_{s'})^2\Bigr)^{1/2}\Bigl(8\sum_sg_s^2\Bigr)^{1/2},
\]
so $\sum_sg_s^2\le2\delta^{-2}\sum_{\Gamma_S}(g_s-g_{s'})^2$, and the same for $(m_*-f)_+$. Adding,
and using that for each edge the two squared differences add up to at most
$(f_s-f_{s'})^2$,
$\sum_s(f_s-\bar f)^2\le\sum_s(f_s-m_*)^2\le2\delta^{-2}\sum_{s,j}(f_s-f_{\pi_js})^2$, with $\bar f$
the mean of $f$.

\emph{Conclusion.} Combining the three displays,
$\sum_{(\alpha,s)}(y_{(\alpha,s)}-\bar f)^2\le C_2\delta^{-2}\mathcal E(y)$. Since $y$ has weighted mean
zero, $\norm y_\mu^2\le\norm{y-\bar f}_\mu^2\le(\max_\alpha\mu_\alpha/M)\,C_2\delta^{-2}\mathcal E(y)$, and the
first paragraph gives the claim with $c_K=c_0/(2C_2\max_\alpha\mu_\alpha)$.
\end{proof}

\section{One real solution per sector, uniformly on covers}\label{app:sectors}

Let $K$ be a finite loopless multigraph with real couplings $\hJ_e\ne0$ and real
fields $\hh_v$, and $a_e=e^{2\hJ_e}$, $b_v=e^{2\hh_v}$. We use two results of the
preprint \cite{watanabe2026binaryfixedpoints}.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item \cite[Proposition~5.1]{watanabe2026binaryfixedpoints}: at every admissible
 real solution $F_v>0$ for all $v$, the two messages on an edge have the same
 sign, and the set $S$ of edges with negative messages is Eulerian (every
 vertex has even $S$-degree $k_v$).
\item \cite[Lemma~5.2, Proposition~5.3]{watanabe2026binaryfixedpoints}: for
 prescribed $F_i,F_j>0$ an edge $e=ij$ has exactly one positive and one
 negative admissible branch, depending real analytically on $(u_i,u_j)$, where
 $F_v=e^{2u_v}$. Writing $z^{+}_{e,i}(u)=\tfrac12\log y^{+}_{j\to i,e}$ for the
 incoming half-log message on the positive branch, the admissible real
 solutions with negative set $S$ correspond bijectively, preserving local
 analytic structure and nondegeneracy, to the solutions $u\in\R^{V}$ of
 \begin{equation}\label{eq:vertex-map}
  (1-k_v)u_v-\sum_{e\ni v}\varepsilon_ez^{+}_{e,v}(u)=\hh_v\qquad(v\in V),
 \end{equation}
 where $\varepsilon_e=-1$ on $S$ and $+1$ off $S$. Moreover the positive branch
 satisfies $z^{+}_{e,i}=g_{\tanh\hJ_e}(u_j-z^{+}_{e,j})$,
 $z^{+}_{e,j}=g_{\tanh\hJ_e}(u_i-z^{+}_{e,i})$, and $\abs{z^{+}_{e,i}}<\abs{\hJ_e}$.
\end{enumerate}

Write $D_S=\diag(1-k_v)$; every diagonal entry is odd, hence $\abs{1-k_v}\ge1$, and
\eqref{eq:vertex-map} is the fixed-point equation of
\[
 \Phi_{S,\hh}(u)_v=\frac{\hh_v+\sum_{e\ni v}\varepsilon_ez^{+}_{e,v}(u)}{1-k_v}.
\]

\begin{lemma}\label[lemma]{lem:edge-derivative}
For an edge $e=ij$ put $\alpha=g'_{\tanh\hJ_e}(u_j-z^+_{e,j})$, $\beta=g'_{\tanh\hJ_e}(u_i-z^+_{e,i})$.
Then $\alpha\beta\ge0$ and
\[
 \frac{\partial z^+_{e,i}}{\partial u_j}=\frac{\alpha}{1-\alpha\beta},\qquad
 \frac{\partial z^+_{e,i}}{\partial u_i}=-\frac{\alpha\beta}{1-\alpha\beta}.
\]
If $\abs\alpha,\abs\beta\le\tau<1$, the absolute values are at most $\tau/(1-\tau^2)$ and
$\tau^2/(1-\tau^2)$, and their sum at most $\tau/(1-\tau)$.
\end{lemma}

\begin{proof}
Differentiate the two branch equations: $dz_i=\alpha(du_j-dz_j)$ and
$dz_j=\beta(du_i-dz_i)$, and solve. Both $\alpha,\beta$ have the sign of $\hJ_e$, and
$\abs{g'_{\tanh J}}\le\abs{\tanh J}<1$.
\end{proof}

\begin{proposition}[Weak coupling]\label[proposition]{prop:sector-unique-weak}
Let $t_e=\abs{\tanh\hJ_e}$ and let $\cA_K$ be the matrix of condition
\textup{(W)} for $K$. If $\rho(\cA_K)<1$, then for every field and every Eulerian
$S$ there is exactly one admissible real solution with negative set $S$, and it
is nondegenerate. If $K=H$ is a finite cover of $G$ with pulled-back couplings,
then $\rho(\cA_H)=\rho(\cA_G)$; hence condition \textup{(W)} on $G$ gives the
conclusion on every finite cover and for all fields on it.
\end{proposition}

\begin{proof}
By \cref{lem:edge-derivative} with $\tau=t_e$, entrywise
$\abs{D\Phi_{S,\hh}}\le\abs{D_S}^{-1}\cA_K\le\cA_K$ on all of $\R^V$. If
$\rho(\cA_K)<1$, then $p=(I-\cA_K)^{-1}\ones$ has positive entries and
$\cA_Kp=p-\ones$, so $\Phi_{S,\hh}$ is a strict contraction for the weighted norm
$\max_v\abs{u_v}/p_v$. Banach's theorem gives exactly one fixed point, and
$I-D\Phi$ is invertible there. The Jacobian of the left side of
\eqref{eq:vertex-map} is $D_S(I-D\Phi)$ with $D_S$ invertible, so
the solution is nondegenerate by (ii).

For a cover $\pi:H\to G$, the pull-back $\pi^*$ of vertex functions satisfies
$\cA_H\pi^*=\pi^*\cA_G$, because $\pi$ is a bijection on the edges at each
vertex; hence $\cA_H^q\ones=\pi^*\cA_G^q\ones$ and, the matrices being
nonnegative, $\norm{\cA_H^q}_\infty=\norm{\cA_G^q}_\infty$ for all $q$. Gelfand's formula
gives $\rho(\cA_H)=\rho(\cA_G)$. If $\max_et_e<1/(D+1)$ then every row sum of $\cA_G$,
namely $\sum_{e\ni v}t_e/(1-t_e)$, is less than $D\cdot\frac{1/(D+1)}{D/(D+1)}=1$.
\end{proof}

\begin{proposition}[Strong field]\label[proposition]{prop:sector-unique-strong}
Let $\Delta$ be the maximum degree of $K$ and suppose that for some
$L>\max_e\abs{\hJ_e}$ the quantity $\delta$ of condition \textup{(S)} satisfies
$\Delta\delta/(1-\delta)<1$ and every vertex satisfies
$\abs{\hh_v}>\bar J_v+\max(1,d_v-1)L$ with $\bar J_v=\sum_{e\ni v}\abs{\hJ_e}$. Then every
Eulerian sector contains exactly one admissible real solution, which is
nondegenerate. The hypotheses are local; for a cover $H$ of $G$ with
pulled-back couplings they hold as soon as they hold vertex by vertex on $H$
with $\Delta,\delta$ computed on $G$.
\end{proposition}

\begin{proof}
All solutions of \eqref{eq:vertex-map} lie in the box
$B_S=\{u:\abs{(1-k_v)u_v-\hh_v}\le\bar J_v\}$, and $\Phi_{S,\hh}$ maps $\R^V$ into
$B_S$ because $\abs{z^+}<\abs{\hJ}$. On $B_S$,
$\abs{u_v}\ge(\abs{\hh_v}-\bar J_v)/\abs{1-k_v}>L$, since $\abs{1-k_v}\le\max(1,d_v-1)$.
Then every argument of $g'$ in \cref{lem:edge-derivative} has absolute value
$>L-\abs{\hJ_e}$, and
$\abs{g'_{\tanh J}(x)}=\sinh(2\abs J)/(\cosh(2\abs J)+\cosh(2x))\le\delta$. By the lemma each
row of $D\Phi_{S,\hh}$ has absolute sum at most
$\frac{d_v}{\abs{1-k_v}}\frac{\delta}{1-\delta}\le\frac{\Delta\delta}{1-\delta}<1$ on the convex set $B_S$.
The box is closed and invariant. The contraction has a unique fixed
point there, and the derivative bound gives invertibility of
$D_S(I-D\Phi)$ there as in the weak-coupling case. Apply (ii). Every quantity in the hypotheses is
read off from the edges at one vertex, and these are the same on $H$ and $G$.
\end{proof}

\begin{remark}
For fixed nonzero couplings, every field orthant contains fields strong
enough that the conclusion holds on $K$ itself
\cite[Proposition~5.6]{watanabe2026binaryfixedpoints}; the point of
\cref{prop:sector-unique-strong} is an explicit threshold that does not depend
on the number of sheets. Neither proposition says anything about the
simplicity of all complex solutions or about convergence of BP at nonpositive
solutions.
\end{remark}


\begin{thebibliography}{99}
\raggedright

\bibitem{asano1970leeYang}
T.~Asano, \emph{Lee--Yang theorem and the Griffiths inequality for the anisotropic
Heisenberg ferromagnet}, Phys.\ Rev.\ Lett.\ 24 (1970), 1409--1411.

\bibitem{fortuin1971correlation} C.~M.~Fortuin, P.~W.~Kasteleyn and J.~Ginibre, \emph{Correlation inequalities on some partially ordered sets}, Comm.\ Math.\ Phys.\ 22 (1971), 89--103.

\bibitem{fulton1998intersection} W.~Fulton, \emph{Intersection Theory}, 2nd ed., Springer, 1998.

\bibitem{gaboriau2002invariants} D.~Gaboriau, \emph{Invariants $\ell^2$ de relations d'\'equivalence et de groupes}, Publ.\ Math.\ IH\'ES 95 (2002), 93--150.

\bibitem{grimmett2016correlation_v2} G.~R.~Grimmett, \emph{Correlation inequalities for the Potts model}, arXiv:0901.1625v2, 2016.

\bibitem{heskes2002StableFixedPoints} T.~Heskes, \emph{Stable fixed points of loopy belief propagation are local minima of the Bethe free energy}, Advances in Neural Information Processing Systems 15 (2002).

\bibitem{heskes2004uniqueness} T.~Heskes, \emph{On the uniqueness of loopy belief propagation fixed points}, Neural Computation 16 (2004), 2379--2413.

\bibitem{knoll2018bp} C.~Knoll, D.~Mehta, T.~Chen and F.~Pernkopf, \emph{Fixed points of belief propagation---an analysis via polynomial homotopy continuation}, IEEE Trans.\ Pattern Anal.\ Mach.\ Intell.\ 40 (2018), 2124--2136.

\bibitem{koehler2019fast} F.~Koehler, \emph{Fast convergence of belief propagation to global optima: beyond correlation decay}, Advances in Neural Information Processing Systems 32 (2019).

\bibitem{koteckyPreiss1986cluster} R.~Koteck\'y and D.~Preiss, \emph{Cluster expansion for abstract polymer models}, Comm.\ Math.\ Phys.\ 103 (1986), 491--498.

\bibitem{kschischangFreyLoeliger2001sumproduct} F.~R.~Kschischang, B.~J.~Frey and H.-A.~Loeliger, \emph{Factor graphs and the sum-product algorithm}, IEEE Trans.\ Inform.\ Theory 47 (2001), 498--519.

\bibitem{leeYang1952lattice} T.~D.~Lee and C.~N.~Yang, \emph{Statistical theory of equations of state and phase transitions. II. Lattice gas and Ising model}, Phys.\ Rev.\ 87 (1952), 410--419.

\bibitem{mezardMontanari2009cavity} M.~M\'ezard and A.~Montanari, \emph{The 1RSB cavity method}, Chapter~19 of \emph{Information, Physics, and Computation}, Oxford University Press, 2009.

\bibitem{mezardParisi2000bethe} M.~M\'ezard and G.~Parisi, \emph{The Bethe lattice spin glass revisited}, Eur.\ Phys.\ J.\ B 20 (2001), 217--233; arXiv:cond-mat/0009418v1.

\bibitem{mooijKappen2005properties} J.~M.~Mooij and H.~J.~Kappen, \emph{On the properties of the Bethe approximation and loopy belief propagation on binary networks}, J.\ Stat.\ Mech.\ (2005), P11012.

\bibitem{mooijKappen2007sufficient} J.~M.~Mooij and H.~J.~Kappen, \emph{Sufficient conditions for convergence of the sum-product algorithm}, IEEE Trans.\ Inform.\ Theory 53 (2007), 4422--4437; arXiv:cs/0504030v2.

\bibitem{peruginiRicci2018bethe} G.~Perugini and F.~Ricci-Tersenghi, \emph{Improved belief propagation algorithm finds many Bethe states in the random-field Ising model on random graphs}, Phys.\ Rev.\ E 97 (2018), 012152.

\bibitem{ruozzi2012bethe} N.~Ruozzi, \emph{The Bethe partition function of log-supermodular graphical models}, arXiv:1202.6035v2, 2012; Advances in Neural Information Processing Systems 25 (2012).

\bibitem{tatikondaJordan2002gibbs} S.~Tatikonda and M.~I.~Jordan, \emph{Loopy belief propagation and Gibbs measures}, in Proc.\ 18th Conference on Uncertainty in Artificial Intelligence (UAI 2002), 493--500.

\bibitem{vontobel2012countingv2} P.~O. Vontobel, \emph{Counting in graph covers: a combinatorial characterization of the Bethe entropy function}, IEEE Trans.\ Inform.\ Theory 59 (2013), 6018--6048; arXiv:1012.0065v2.

\bibitem{watanabe2011signed} Y.~Watanabe, \emph{Uniqueness of belief propagation on signed graphs}, Advances in Neural Information Processing Systems 24 (2011).

\bibitem{watanabe2026binaryfixedpoints} Y.~Watanabe, \emph{Counting the fixed points of binary belief propagation: generic degree, syzygies, and real solutions}, arXiv:2610.36964v1, 2026 (preprint).

\bibitem{watanabe2026rigidity} Y.~Watanabe, \emph{Binary belief propagation fixed points: finiteness, rigidity, and topological complexity}, arXiv:2611.11713v1, 2026 (preprint).

\bibitem{watanabe2026partI}
Y.~Watanabe, \emph{Two Entropy Scales and Phase Coexistence in Ising-Weighted Graph Covers}
(Statistical Mechanics on the Space of Graph Covers, I), Hexagon preprint (2026),
\href{https://hexagonmath.org/2612.06217v1}{\texttt{hexagon:2612.06217v1}}.

\bibitem{coversII}
Y.~Watanabe, \emph{Cycles, Surfaces, and Phase Diagrams of Ising-Weighted Graph Covers}
(Statistical Mechanics on the Space of Graph Covers, II), Hexagon preprint (2026),
\href{https://hexagonmath.org/2612.06248v1}{\texttt{hexagon:2612.06248v1}}.

\bibitem{coversIII}
Y.~Watanabe, \emph{Equivalent Large Deviation Problems for Lee--Yang Zeros and Local Statistics of Random Cubic Graphs}
(Statistical Mechanics on the Space of Graph Covers, III), Hexagon preprint (2026),
\href{https://hexagonmath.org/2612.06346v1}{\texttt{hexagon:2612.06346v1}}.

\bibitem{coversIV}
Y.~Watanabe, \emph{Structural Transitions and Slow Rewiring in Ising-Weighted Graph Covers}
(Statistical Mechanics on the Space of Graph Covers, IV), Hexagon preprint (2026),
\href{https://hexagonmath.org/2612.06440v1}{\texttt{hexagon:2612.06440v1}}.

\bibitem{coversV}
Y.~Watanabe, \emph{Critical Zeros of Ising Antiferromagnets on Random Lifts with the Same Limiting Pressure}
(Statistical Mechanics on the Space of Graph Covers, V), Hexagon preprint (2026),
\href{https://hexagonmath.org/2612.06472v1}{\texttt{hexagon:2612.06472v1}}.

\bibitem{coversVI}
Y.~Watanabe, \emph{How Lee--Yang Zeros Fluctuate and Respond to a Single Switch in Random Lifts}
(Statistical Mechanics on the Space of Graph Covers, VI), Hexagon preprint (2026),
\href{https://hexagonmath.org/2612.06519v1}{\texttt{hexagon:2612.06519v1}}.

\bibitem{weiss2000localPropagation} Y.~Weiss, \emph{Correctness of local probability propagation in graphical models with loops}, Neural Computation 12 (2000), 1--41.

\bibitem{yedidia2005merlrevision} J.~S. Yedidia, W.~T. Freeman, and Y.~Weiss, \emph{Constructing free energy approximations and generalized belief propagation algorithms}, Technical Report TR2004-040, Mitsubishi Electric Research Laboratories, revised March 2005; published in IEEE Trans.\ Inform.\ Theory 51 (2005), 2282--2312.

\bibitem{yuPolyanskiy2023cavity} Q.~Yu and Y.~Polyanskiy, \emph{Ising model on locally tree-like graphs: uniqueness of solutions to cavity equations}, arXiv:2211.15242v2, 2023.

\end{thebibliography}
\end{document}